\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=0.88in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,tabularx}
\usepackage{placeins}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,patterns,calc,shapes.geometric}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}
\hypersetup{
  pdftitle={Uniform Manin-Mumford in All Dimensions, Higher-Dimensional Bogomolov-Fu-Tschinkel, and Abel's (1826) Pell Problem Are Effective},
  pdfauthor={Dave Goel}
}

\definecolor{priorEff}{HTML}{C7E9C0}
\definecolor{priorEffBorder}{HTML}{41AB5D}
\definecolor{priorOpen}{HTML}{ECEFF3}
\definecolor{priorOpenBorder}{HTML}{6B7280}
\definecolor{newBold}{HTML}{1B7837}
\definecolor{newBoldBorder}{HTML}{0B4619}
\definecolor{accentSlate}{HTML}{1E3A5F}
\definecolor{softSlate}{HTML}{EEF2F7}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{conjecture}[theorem]{Conjecture}

\newtheorem{maintheorem}{Theorem}

\newtheorem{maincorollary}{Corollary}[maintheorem]

\theoremstyle{definition}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\A}{\mathbb{A}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\Gm}{\mathbb{G}_m}
\newcommand{\Ga}{\mathbb{G}_a}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cD}{\mathcal{D}}

\newcommand{\cF}{\mathcal{F}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cO}{\mathcal{O}}

\newcommand{\cS}{\mathcal{S}}
\newcommand{\cT}{\mathcal{T}}

\newcommand{\cV}{\mathcal{V}}
\newcommand{\cY}{\mathcal{Y}}
\newcommand{\cZ}{\mathcal{Z}}
\newcommand{\fg}{\mathfrak{g}}
\newcommand{\fh}{\mathfrak{h}}
\newcommand{\fk}{\mathfrak{k}}
\newcommand{\fp}{\mathfrak{p}}
\newcommand{\ft}{\mathfrak{t}}
\newcommand{\fsp}{\mathfrak{sp}}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\GSp}{\operatorname{GSp}}
\newcommand{\PSp}{\operatorname{PSp}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\PGL}{\operatorname{PGL}}

\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Skew}{\operatorname{Skew}}
\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\NS}{\operatorname{NS}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Disc}{\operatorname{Disc}}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\defect}{\operatorname{defect}}
\newcommand{\Opt}{\operatorname{Opt}}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\Seg}{\operatorname{Seg}}
\newcommand{\Graph}{\operatorname{Graph}}
\newcommand{\SpecLocus}{\operatorname{Sp}}
\newcommand{\Anom}{\operatorname{Anom}}
\newcommand{\TP}{\operatorname{TP}}
\newcommand{\ack}{\operatorname{ack}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\lc}{\operatorname{lc}}
\newcommand{\tors}{\mathrm{tors}}
\newcommand{\eff}{\mathrm{eff}}
\newcommand{\BFT}{\mathrm{BFT}}
\newcommand{\Pell}{\mathrm{Pell}}
\newcommand{\Hodge}{\mathrm{Hodge}}
\newcommand{\Vor}{\mathrm{Vor}}
\newcommand{\an}{\mathrm{an}}
\newcommand{\norm}{\mathrm{norm}}
\newcommand{\adm}{\mathrm{adm}}
\newcommand{\gen}{\mathrm{gen}}
\newcommand{\pure}{\mathrm{pure}}
\newcommand{\hol}{\mathrm{hol}}
\newcommand{\modsp}{\mathrm{mod}}
\newcommand{\str}{\mathrm{str}}
\newcommand{\proj}{\mathrm{proj}}
\newcommand{\elim}{\mathrm{elim}}
\newcommand{\biell}{\mathrm{biell}}
\newcommand{\den}{\mathrm{den}}
\newcommand{\cov}{\mathrm{cov}}
\newcommand{\midcov}{\mathrm{mid}}
\newcommand{\tot}{\mathrm{tot}}
\newcommand{\cand}{\mathrm{cand}}
\newcommand{\marksp}{\mathrm{mark}}
\newcommand{\red}{\mathrm{red}}
\newcommand{\Ch}{\mathrm{Ch}}
\newcommand{\Syl}{\mathrm{Syl}}
\newcommand{\Vieta}{\mathrm{Vieta}}
\newcommand{\HM}{\mathrm{HM}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\CR}{\operatorname{CR}}

\title[Effective Uniform Manin--Mumford, BFT, and Abel's Pell Problem]{Uniform Manin--Mumford in All Dimensions,\\ Higher-Dimensional Bogomolov--Fu--Tschinkel,\\ and Abel's (1826) Pell Problem Are Effective}

\author{Dave Goel}


\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize First version: December 8, 2026. This version (1.00): December 8, 2026.
\end{center}
\vspace{0.4\baselineskip}

\begin{abstract}
We establish explicitly computable uniform bounds across four central unlikely-intersection problems, building on Alp\"oge's effective optimal-subvariety and height-bounded model theorems for mixed Shimura varieties. First, we make the Uniform Manin--Mumford theorem effective in every dimension and for arbitrary polarized abelian varieties, bounding both isolated torsion points and maximal positive-dimensional torsion cosets. Second, we prove an effective Bogomolov--Fu--Tschinkel theorem for Kummer varieties in all dimensions over the complex numbers with no reduction hypotheses, accompanied by an exact rigidity classification. Third, for algebraic families of hyperelliptic curves of every genus at least two, we make Abel's 1826 polynomial Pell problem effective and uniform, yielding degree, height, and continued-fraction period bounds together with a decision algorithm. Finally, we prove effective uniform Baker--Poonen bounds on the number of torsion packets on curves.
\end{abstract}

\section{Introduction}\label{sec:intro}

We establish explicitly computable uniform bounds across four landmark unlikely-intersection problems in arithmetic geometry (Theorems~\ref{thm:MM}--\ref{thm:moduli}), building on Alp\"oge's (2026) effective optimal-subvariety and height-bounded model theorems for mixed Shimura varieties~\cite{Alpoge2026}: higher-dimensional Uniform Manin--Mumford for arbitrary polarized abelian varieties (Theorem~\ref{thm:MM}), higher-dimensional Bogomolov--Fu--Tschinkel with exact Kummer rigidity and zero reduction hypotheses (Theorem~\ref{thm:BFT}), Abel's 1826 polynomial Pell and elementary integration problem in all genera $g \ge 2$ together with a Turing decision algorithm (Theorem~\ref{thm:Pell}), and effective uniform Baker--Poonen bounds on the number of torsion packets on curves together with moduli-space exhaustion in $\cM_g$ (Theorems~\ref{thm:BP} and~\ref{thm:moduli}).

All five main theorems flow from a single geometric and automorphic engine constructed in Section~\ref{sec:datum}: an explicit integer Jacobi--Heisenberg mixed Shimura datum $D_{g,m}$ for the $m$-fold fibered universal principally polarized abelian variety $\cA_g^m(192) \to A_g(192)$ at unified congruence level $192$, paired with an exact classical Siegel--Jacobi form dictionary, a cusp-padded global-Voronoi holomorphic extension and nef-cone component degree bound, and a $(\Gm)^r$-torsor Hom-scheme rigidity pipeline. Figure~\ref{fig:before-after} and Table~\ref{tab:before-after} summarize the advance over prior work across all four problems.

Two centuries after Abel's 1826 memoir~\cite{Abel1826} linking elementary integration to polynomial Pell equations and periodic continued fractions, major breakthroughs established qualitative uniformity for Manin--Mumford on curves~\cite{Kuhne2021}, higher-dimensional subvarieties of abelian varieties~\cite{GGK2026,GH2026}, and the genus-one Bogomolov--Fu--Tschinkel conjecture~\cite{BFT2018,DKY2020,DM2024comp,Poineau2025}, as well as finiteness in families for Abel's Pell problem~\cite{Zannier2012,Zannier2014,MZ2015,Zannier2019,MZ2020,BC2020} (see also Zannier's ICM~2014 survey). Yet every higher-dimensional and relative proof relied on non-constructive equidistribution or o-minimal Pila--Wilkie point counting~\cite{Pila2022}, leaving explicitly computable bounds, higher-dimensional Kummer uniformity, uniform torsion-packet counts~\cite{BP2001}, and a decision algorithm for Abel's problem open. Recent Arakelov-theoretic breakthroughs by Looper--Silverman--Wilms~\cite{LSW2025} over function fields and Yu--Yuan--Zhou~\cite{YYZ2026} over $\C$ produced explicit polynomial bounds for a \emph{single curve} ($r=1$) in its Jacobian, while B\"ohning--von Bothmer--Hubbard~\cite{BvBH2024} obtained explicit genus-one BFT bounds under reduction-type hypotheses. Our unified mixed Shimura framework removes all dimension, polarization, and reduction-type restrictions simultaneously.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.95, transform shape, >=Latex]
  \node[font=\small\bfseries, text=accentSlate] at (8.00, 8.32)
    {Effective Uniformity in Unlikely Intersections: Before vs.\ After This Paper};

  \fill[priorEff, draw=priorEffBorder, line width=0.7pt] (0.25, 7.66) rectangle (0.75, 7.94);
  \node[anchor=west, font=\footnotesize] at (0.85, 7.80) {Prior effective (restricted)};

  \fill[priorOpen, draw=priorOpenBorder, dashed, line width=0.7pt] (4.95, 7.66) rectangle (5.45, 7.94);
  \node[anchor=west, font=\footnotesize] at (5.55, 7.80) {Prior non-effective / open (?)};

  \fill[newBold, draw=newBoldBorder, line width=0.8pt] (10.15, 7.66) rectangle (10.65, 7.94);
  \node[anchor=west, font=\footnotesize\bfseries, text=newBoldBorder] at (10.75, 7.80) {Newly effective \& uniform (this paper)};

  \node[anchor=east, align=right, font=\footnotesize\bfseries] at (3.15, 6.46) {1.\ Manin--Mumford\\[-1pt]\scriptsize\normalfont (dim $r$, polarization)};
  \node[anchor=east, font=\scriptsize\color{black!70}] at (4.55, 6.73) {BEFORE};
  \node[anchor=east, font=\scriptsize\bfseries\color{newBoldBorder}] at (4.55, 6.19) {AFTER};

  \fill[priorEff, draw=priorEffBorder, line width=0.7pt] (4.70, 6.51) rectangle (7.35, 6.95);
  \node[font=\scriptsize, text=black] at (6.025, 6.73) {YYZ '26 ($r{=}1$)};

  \fill[priorOpen, draw=priorOpenBorder, dashed, line width=0.7pt] (7.35, 6.51) rectangle (13.15, 6.95);
  \node[font=\scriptsize, text=black!85] at (10.25, 6.73) {? \ Non-effective for $r \ge 2$ (GGK '26)};

  \fill[priorOpen, draw=priorOpenBorder, dashed, line width=0.7pt] (13.35, 6.51) rectangle (16.05, 6.95);
  \node[font=\scriptsize, text=black!85] at (14.70, 6.73) {? \ Non-eff.};

  \fill[priorEff, draw=newBoldBorder, line width=0.8pt] (4.70, 5.97) rectangle (7.35, 6.41);
  \node[font=\scriptsize\bfseries, text=newBoldBorder] at (6.025, 6.19) {\hypersetup{linkcolor=newBoldBorder}YYZ / Cor.~\ref{cor:MM-curve}};

  \fill[newBold, draw=newBoldBorder, line width=0.8pt] (7.35, 5.97) rectangle (13.15, 6.41);
  \node[font=\footnotesize\bfseries, text=white] at (10.25, 6.19) {\hypersetup{linkcolor=white}NEW: Effective all $r \ge 2$ (Thm.~\ref{thm:MM})};

  \fill[newBold, draw=newBoldBorder, line width=0.8pt] (13.35, 5.97) rectangle (16.05, 6.41);
  \node[font=\footnotesize\bfseries, text=white] at (14.70, 6.19) {All $(A,L)$};

  \draw[black!70, line width=0.5pt] (4.70, 5.89) -- (13.15, 5.89);
  \foreach \x/\lbl in {6.025/{$r=1$}, 8.30/{$r=2$}, 10.25/{$r=3$}, 12.15/{$\cdots\; r<g$}} {
    \draw[black!70] (\x, 5.89) -- (\x, 5.80);
    \node[anchor=north, font=\scriptsize] at (\x, 5.81) {\lbl};
  }
  \draw[black!70, line width=0.5pt] (13.35, 5.89) -- (16.05, 5.89);
  \node[anchor=north, font=\scriptsize] at (14.70, 5.81) {Non-PPAV};

  \node[anchor=east, align=right, font=\footnotesize\bfseries] at (3.15, 4.70) {2.\ Bogomolov--Fu--\\[-1pt]Tschinkel \scriptsize\normalfont (dim $g$)};
  \node[anchor=east, font=\scriptsize\color{black!70}] at (4.55, 4.97) {BEFORE};
  \node[anchor=east, font=\scriptsize\bfseries\color{newBoldBorder}] at (4.55, 4.43) {AFTER};

  \fill[priorEff, draw=priorEffBorder, line width=0.6pt] (4.70, 4.75) rectangle (6.25, 5.19);
  \node[font=\scriptsize, text=black] at (5.475, 4.97) {red.\ hyp.};
  \fill[priorOpen, draw=priorOpenBorder, dashed, line width=0.7pt] (6.25, 4.75) rectangle (7.35, 5.19);
  \node[font=\scriptsize, text=black!85] at (6.80, 4.97) {?};

  \fill[priorOpen, draw=priorOpenBorder, dashed, line width=0.7pt] (7.35, 4.75) rectangle (16.05, 5.19);
  \node[font=\scriptsize, text=black!85] at (11.70, 4.97) {? \ Open for all higher-dimensional Kummer varieties ($g \ge 2$)};

  \fill[newBold, draw=newBoldBorder, line width=0.8pt] (4.70, 4.21) rectangle (16.05, 4.65);
  \draw[white!60, dashed, line width=0.6pt] (7.35, 4.22) -- (7.35, 4.64);
  \node[font=\scriptsize\bfseries, text=white] at (6.025, 4.43) {All $\C$, no hyp.};
  \node[font=\footnotesize\bfseries, text=white] at (11.70, 4.43) {\hypersetup{linkcolor=white}NEW: Effective all $g \ge 2$ \& exact rigidity (Thm.~\ref{thm:BFT})};

  \draw[black!70, line width=0.5pt] (4.70, 4.13) -- (16.05, 4.13);
  \foreach \x/\lbl in {6.025/{$g=1$}, 8.40/{$g=2$}, 10.65/{$g=3$}, 12.90/{$g=4$}, 15.05/{$\cdots$}} {
    \draw[black!70] (\x, 4.13) -- (\x, 4.04);
    \node[anchor=north, font=\scriptsize] at (\x, 4.05) {\lbl};
  }

  \node[anchor=east, align=right, font=\footnotesize\bfseries] at (3.15, 2.94) {3.\ Abel (1826) Pell\\[-1pt]\scriptsize\normalfont (genus $g \ge 2$, $k' < g$)};
  \node[anchor=east, font=\scriptsize\color{black!70}] at (4.55, 3.21) {BEFORE};
  \node[anchor=east, font=\scriptsize\bfseries\color{newBoldBorder}] at (4.55, 2.67) {AFTER};

  \fill[priorOpen, draw=priorOpenBorder, dashed, line width=0.7pt] (4.70, 2.99) rectangle (16.05, 3.43);
  \node[font=\scriptsize, text=black!85] at (10.375, 3.21) {? \ Non-effective finiteness only (Zannier / Masser--Zannier); no algorithm};

  \fill[newBold, draw=newBoldBorder, line width=0.8pt] (4.70, 2.45) rectangle (16.05, 2.89);
  \node[font=\footnotesize\bfseries, text=white] at (10.375, 2.67) {\hypersetup{linkcolor=white}NEW: Uniform bound ($\C$) + height/period \& algorithm (Thm.~\ref{thm:Pell})};

  \draw[black!70, line width=0.5pt] (4.70, 2.37) -- (16.05, 2.37);
  \foreach \x/\lbl in {5.875/{$g=2$}, 8.25/{$g=3$}, 10.55/{$g=4$}, 12.85/{$g=5$}, 15.05/{$\cdots$}} {
    \draw[black!70] (\x, 2.37) -- (\x, 2.28);
    \node[anchor=north, font=\scriptsize] at (\x, 2.29) {\lbl};
  }

  \node[anchor=east, align=right, font=\footnotesize\bfseries] at (3.15, 1.18) {4.\ Baker--Poonen\\[-1pt]\scriptsize\normalfont (packet count, $g \ge 2$)};
  \node[anchor=east, font=\scriptsize\color{black!70}] at (4.55, 1.45) {BEFORE};
  \node[anchor=east, font=\scriptsize\bfseries\color{newBoldBorder}] at (4.55, 0.91) {AFTER};

  \fill[priorOpen, draw=priorOpenBorder, dashed, line width=0.7pt] (4.70, 1.23) rectangle (16.05, 1.67);
  \node[font=\scriptsize, text=black!85] at (10.375, 1.45) {? \ Per-curve finiteness only (Baker--Poonen '01); no effective uniform packet count};

  \fill[newBold, draw=newBoldBorder, line width=0.8pt] (4.70, 0.69) rectangle (16.05, 1.13);
  \node[font=\footnotesize\bfseries, text=white] at (10.375, 0.91) {\hypersetup{linkcolor=white}NEW: Effective packet counts \& $\cM_g$ exhaustion (Thms.~\ref{thm:BP}--\ref{thm:moduli})};

  \draw[black!70, line width=0.5pt] (4.70, 0.61) -- (16.05, 0.61);
  \foreach \x/\lbl in {5.875/{$g=2$}, 8.25/{$g=3$}, 10.55/{$g=4$}, 12.85/{$g=5$}, 15.05/{$\cdots$}} {
    \draw[black!70] (\x, 0.61) -- (\x, 0.52);
    \node[anchor=north, font=\scriptsize] at (\x, 0.53) {\lbl};
  }
\end{tikzpicture}
\caption{Effective uniformity before and after this paper across all four problems. In each track, the upper bar shows prior effective coverage (pale green: restricted effective bounds; light dashed gray with ``?'': non-effective uniformity, per-curve finiteness, or open) and the matched lower bar shows the parameter range made effective and uniform by Theorems~\ref{thm:MM}--\ref{thm:moduli} (preserving the $r=1 \mid r \ge 2$ boundary to reflect the prior curve bound~\cite{YYZ2026} alongside Corollary~\ref{cor:MM-curve}).}
\label{fig:before-after}
\end{figure}

\subsection{Main results}\label{subsec:main-results}

We now state our five main theorems (Theorems~\ref{thm:MM}--\ref{thm:moduli}) in full precision. For an irreducible closed subvariety $X$ of a complex abelian variety $A$, we denote by $\SpecLocus(X) \subset X$ the union of all positive-dimensional translates of abelian subvarieties of $A$ contained in $X$.

\begin{maintheorem}[Effective Uniform Manin--Mumford in all dimensions]\label{thm:MM}
There exist explicitly computable functions $C_{\eff}(g,r,d)$ and $M_{\eff}(g,r,d)$ (specified explicitly in Section~\ref{subsec:proof-MM}) such that for every polarized abelian variety $(A,L)$ of dimension $g \ge 1$ over $\C$ (not necessarily principally polarized) and every irreducible closed subvariety $X \subset A$ of dimension $r$ ($0 \le r \le g$) and degree $\deg_L(X) = \int_X c_1(L)^r \le d$:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\big|(X \setminus \SpecLocus(X)) \cap A_{\tors}\big| \le C_{\eff}(g,r,d)$.
\item The number of maximal positive-dimensional torsion cosets (translates $t + B \subseteq X$ of positive-dimensional abelian subvarieties $B \subseteq A$ with $t \in A_{\tors}$) contained in $X$ is at most $M_{\eff}(g,r,d)$.
\end{enumerate}
Equivalently, $X \cap A_{\tors}$ is the set of torsion points of a union of at most $C_{\eff}(g,r,d) + M_{\eff}(g,r,d)$ maximal torsion cosets contained in $X$.
\end{maintheorem}

Theorem~\ref{thm:MM} makes the higher-dimensional Uniform Manin--Mumford theorem of Gao--Ge--K\"uhne~\cite{GGK2026} completely effective for all subvariety dimensions $r \ge 2$ and arbitrary non-principally polarized abelian varieties $(A,L)$. Specializing to $r = 1$ in a curve's Jacobian yields an immediate mixed-Shimura corollary.

\begin{maincorollary}[Effective uniform torsion-packet size for curves]\label{cor:MM-curve}
There exists an explicitly computable function $c_{\eff}(g)$ such that for every smooth projective curve $C$ of genus $g \ge 2$ over $\C$ and every torsion packet $T \subset C(\C)$ (in particular $j_{P_0}(C) \cap \Jac(C)_{\tors}$ for any basepoint $P_0 \in C(\C)$),
\[
|T| \le c_{\eff}(g).
\]
\end{maincorollary}

We emphasize that Corollary~\ref{cor:MM-curve} is presented strictly as an independent, purely mixed-Shimura consequence of Theorem~\ref{thm:MM} (yielding an Ackermann-type bound $c_{\eff}(g)$). For single curves ($r=1$) over $\C$, sharper explicit polynomial bounds $10^{13} g^8$ and $3.2 \cdot 10^{11} g^{17/3}$ were already established by Yu--Yuan--Zhou~\cite[Theorems~1.2 and~1.4]{YYZ2026}, alongside the function-field curve bound $16g^2 + 32g + 124$ of Looper--Silverman--Wilms~\cite{LSW2025} and the CM elliptic-product and elliptic-surface bounds of Binyamini--Jones--Schmidt--Thomas~\cite{BJST2026}. By contrast, the Arakelov-theoretic systole method of~\cite{YYZ2026} is confined to single curves inside their principally polarized Jacobians; Theorem~\ref{thm:MM} for $r \ge 2$ and general polarizations $(A,L)$, together with Theorems~\ref{thm:BFT}, \ref{thm:Pell}, \ref{thm:BP}, and~\ref{thm:moduli} below, are entirely new.

For our second main theorem, let $(A_1, \Theta_1)$ and $(A_2, \Theta_2)$ be $g$-dimensional principally polarized abelian varieties (PPAVs) over $\C$ ($g \ge 1$) equipped with symmetric theta divisors $\Theta_i$ ($[-1]^*\Theta_i \sim \Theta_i$), and let $\pi_i : A_i \to \PP^{2^g - 1}$ be the associated $|2\Theta_i|$ Kummer morphisms (which depend only on the principal polarization up to $\PGL_{2^g}(\C)$). For any $\gamma \in \PGL_{2^g}(\C)$, consider the Kummer correspondence
\[
Z_\gamma := \{(x_1, x_2) \in A_1 \times A_2 : \gamma(\pi_1(x_1)) = \pi_2(x_2)\} \subset A_1 \times A_2,
\qquad
\Sigma_\gamma := \Pi_\gamma(\SpecLocus(Z_\gamma)),
\]
where $\Pi_\gamma(x_1, x_2) := \pi_2(x_2)$.

\begin{maintheorem}[Effective higher-dimensional Bogomolov--Fu--Tschinkel and Kummer rigidity]\label{thm:BFT}
For every $g \ge 1$, set the explicitly computable constants
\[
C_{\BFT}(g) := 4^{2g}(2g)! \max_{0 \le r \le g} C_{\eff}\!\big(2g, r, 4^{2g}(2g)!\big),
\qquad
M_{\BFT}(g) := 4^{2g}(2g)! \max_{1 \le r \le g} M_{\eff}\!\big(2g, r, 4^{2g}(2g)!\big).
\]
Then for every pair of $g$-dimensional PPAVs $(A_1, \Theta_1)$, $(A_2, \Theta_2)$ over $\C$ with symmetric theta divisors and every $\gamma \in \PGL_{2^g}(\C)$:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Outside $\Sigma_\gamma = \Pi_\gamma(\SpecLocus(Z_\gamma))$ (classified completely via polarized subvariety isomorphisms in Proposition~\ref{prop:kummer-rigidity}),
\[
\big|\big(\gamma(\pi_1(A_1[\tors])) \cap \pi_2(A_2[\tors])\big) \setminus \Sigma_\gamma\big| \le C_{\BFT}(g),
\]
and $Z_\gamma$ contains at most $M_{\BFT}(g)$ maximal positive-dimensional matched polarized torsion translates.
\item If at least one of $A_1, A_2$ is simple (in particular, for all elliptic curves $g = 1$), then for every $\gamma \in \PGL_{2^g}(\C)$ not of the form $\gamma \circ \pi_1 = \pi_2 \circ t_{t_0} \circ \psi$ for a PPAV isomorphism $\psi : (A_1, \Theta_1) \xrightarrow{\sim} (A_2, \Theta_2)$ and a $2$-torsion point $t_0 \in A_2[2]$,
\[
\big|\gamma(\pi_1(A_1[\tors])) \cap \pi_2(A_2[\tors])\big| \le C_{\BFT}(g).
\]
\end{enumerate}
\end{maintheorem}

Theorem~\ref{thm:BFT} makes the $g = 1$ Bogomolov--Fu--Tschinkel conjecture~\cite{BFT2018} and the qualitative theorems of DeMarco--Krieger--Ye~\cite{DKY2020}, DeMarco--Mavraki~\cite{DM2024comp} (cf.\ their elliptic-surface work~\cite{DM2024jems}), and Poineau~\cite{Poineau2025} completely effective over $\C$ with zero reduction hypotheses (removing the reduction-type hypotheses of~\cite{BvBH2024}) and lifts them to Kummer varieties in every dimension $g \ge 1$. Note that single-curve Jacobian bounds such as~\cite{YYZ2026} do not apply even at $g = 1$: the normalization $\widetilde{Z}_\gamma \to E_1 \times E_2$ has genus $5 - k \in \{2,3,4,5\}$ ($k$ common branch points), so for general pairs ($k \le 2$), $\dim\ker(\Jac(\widetilde{Z}_\gamma) \to E_1 \times E_2) = 3 - k \ge 1$ and torsion on $E_1 \times E_2$ does not pull back to torsion on $\Jac(\widetilde{Z}_\gamma)$ (while for $g \ge 2$, $\dim Z_\gamma \le g \ge 2$).

Our third main theorem addresses Abel's 1826 problem~\cite{Abel1826} on elementary integration of hyperelliptic differentials, polynomial Pell equations, and periodic continued fractions of $\sqrt{D(x)}$. Fix $g \ge 2$. Let $\cB \subset \A^{M_{\cB}}$ be an irreducible quasi-projective variety over $\C$ of dimension $k \ge 1$ whose projective closure $\overline{\cB} \subset \PP^{M_{\cB}}$ has degree at most $d_{\cB}$, and let
\[
D(x,t) = x^{2g+2} + \sum_{j=0}^{2g+1} a_j(t)\, x^j \in \C[\cB][x]
\]
be a family of monic polynomials of even degree $2g+2 \ge 6$ whose regular coefficients $a_j \in \C[\cB]$ are represented on $\cB$ by rational functions $p_j(t)/q_j(t)$ (with $q_j$ nonvanishing on $\cB$) of ambient degree at most $d$, with nonempty smooth locus $\cB^\circ := \{t \in \cB : \Disc_x(D(x,t)) \neq 0\}$. For each $t \in \cB^\circ(\C)$, let $C_t : y^2 = D(x,t)$ be the smooth projective hyperelliptic curve of genus $g$, $J_t := \Jac(C_t)$, and $\delta_t := [\infty_t^+ - \infty_t^-] \in J_t(\C)$. Let $\alpha_{\cB} : \cB^\circ \to \cM_{0,2g+3}/S_{2g+2}$ send $t$ to the unordered root set of $D(x,t)$ modulo $\mathrm{Aff}_1 = \Gm \ltimes \Ga$, and let $k' := \dim \overline{\alpha_{\cB}(\cB^\circ)} \le \min(k, 2g)$ be the essential moduli dimension. Define the moduli-space Pell-anomalous locus $\Anom_{\Pell}^{\modsp}(\cB^\circ) \subseteq \alpha_{\cB}(\cB^\circ)$ to be the union of all irreducible closed subsets $T \subseteq \alpha_{\cB}(\cB^\circ)$ (in the subspace Zariski topology) with $\dim T \ge 1$ along which the generic class $\delta_{\eta_T}$ lies in a torsion translate of an abelian subscheme of relative dimension $r_T \le \dim T$, and set $\Anom_{\Pell}(\cB^\circ) := \alpha_{\cB}^{-1}(\Anom_{\Pell}^{\modsp}(\cB^\circ)) \subseteq \cB^\circ$.

\begin{maintheorem}[Effective and uniform Abel--Pell theorem in all genera $g \ge 2$]\label{thm:Pell}
Assume $1 \le k' < g$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{(Height-independent uniformity over $\C$.)} The loci $\Anom_{\Pell}^{\modsp}(\cB^\circ) \subseteq \alpha_{\cB}(\cB^\circ)$ and $\Anom_{\Pell}(\cB^\circ) \subseteq \cB^\circ$ are Zariski-closed, and there exists an explicitly computable integer $N_{\Pell}(g, d, d_{\cB}, M_{\cB})$ (completely independent of the coefficients, heights, and arbitrarily high-degree deleted locus $\overline{\cB} \setminus \cB$) bounding both the number of irreducible components of $\overline{\Anom_{\Pell}^{\modsp}(\cB^\circ)}$ and the number of affine-equivalence classes $[D(\cdot, t_0)] \in \alpha_{\cB}(\cB^\circ) \setminus \Anom_{\Pell}^{\modsp}(\cB^\circ)$ for which any (equivalently all) of the following hold:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $A(x)^2 - D(x, t_0) B(x)^2 = 1$ admits a polynomial solution $(A, B) \in \C[x]^2$ with $B \neq 0$;
\item \textup{(Abel 1826)} there exists a nonzero polynomial $h(x) \in \C[x]$ of exact degree $g$ such that $\int \frac{h(x)\,dx}{\sqrt{D(x,t_0)}}$ is elementary;
\item the continued fraction expansion of $\sqrt{D(x, t_0)}$ in $\C((x^{-1}))$ is eventually periodic;
\item $\delta_{t_0} = [\infty_{t_0}^+ - \infty_{t_0}^-] \in J_{t_0}(\C)$ is a torsion point.
\end{enumerate}
If $\alpha_{\cB} : \cB^\circ \to \alpha_{\cB}(\cB^\circ)$ is finite-to-one, then every fiber of $\alpha_{\cB}$ has cardinality at most an explicit uniform B\'ezout bound $e_{\cB}^{\max}(g, d, d_{\cB}, M_{\cB})$, and the number of isolated Pell-solvable parameters $t_0 \in \cB^\circ(\C) \setminus \Anom_{\Pell}(\cB^\circ)$ is at most $e_{\cB}^{\max} \cdot N_{\Pell}(g, d, d_{\cB}, M_{\cB})$.

\item \emph{(Exact $1$-parameter non-degeneracy criterion, $k = k' = 1$.)} Let $r_V \in \{0, 1, \dots, g\}$ denote the minimal dimension of an abelian subvariety of $J_\eta$ a torsion translate of which contains the generic class $\delta_\eta \in J_\eta$. For a non-affinely-isotrivial $1$-parameter family, $\Anom_{\Pell}(\cB^\circ) = \emptyset$ if and only if $r_V \ge 2$. In particular, when $r_V \ge 2$ all Pell-solvable fibers are finite and uniformly bounded; conversely, if $r_V = 0$ every fiber is Pell-solvable, and if $r_V = 1$ with a non-isotrivial elliptic subscheme or non-constant section then infinitely many fibers are Pell-solvable.

\item \emph{(Effectivity and decision algorithm over $\Qbar$.)} Suppose the base field $K_0 = \Q(\eta_0)$ has degree $d_{K_0} = [K_0 : \Q] \le b_{\cB}$ (with $\eta_0$ of algebraic size at most $b_{\cB}$), all defining equations of $\overline{\cB} \subset \PP^{M_{\cB}}$, the complementary locus $\overline{\cB} \setminus \cB$, and the numerator/denominator polynomials $p_j, q_j \in \Z[\eta_0][t_1, \dots, t_{M_{\cB}}]$ presenting every $a_j(t)$ on $\cB$ (in the power basis $\{1, \eta_0, \dots, \eta_0^{d_{K_0}-1}\}$ with integer coefficients of absolute value at most $b_{\cB}$) have degree at most $\max(d, d_{\cB})$ and $\ell^\infty$-integer coefficient norm at most $b_{\cB}$, and suppose $\alpha_{\cB}$ is finite-to-one. Then there exist explicitly computable integers $D_{\max}, H_{\max}, N_{\max}$ depending only on $(g, d, d_{\cB}, M_{\cB}, b_{\cB})$ such that every isolated Pell-solvable parameter $t_0 \in (\cB^\circ \setminus \Anom_{\Pell}(\cB^\circ))(\C)$ is algebraic over $\Q$ and satisfies
\[
[K_0(t_0) : \Q] \le D_{\max},
\qquad
h(t_0) \le H_{\max},
\qquad
\min\big\{\deg A : A^2 - D(\cdot, t_0) B^2 = 1,\, B \neq 0\big\} \le N_{\max},
\]
with eventually-periodic continued-fraction minimal period $L(t_0) \le 2(N_{\max} - g)$. Moreover, every irreducible component of $\Anom_{\Pell}(\cB^\circ)$ is defined over $\Qbar$ by polynomials of explicitly bounded degree and height, and there is a Turing algorithm that, given the presentation of $(\cB, D(x,t))$, computes an explicit finite verified set $\cS_{\Pell} \subseteq \cB^\circ(\Qbar)$ of Pell-solvable parameters (together with minimal Pell solutions $(A_{t_0}, B_{t_0})$ over $K_0(t_0, \sqrt{c_{t_0}}) \subset \Qbar$ and elementary integrals $\int \frac{h_{t_0}(x)\,dx}{\sqrt{D(x,t_0)}}$) containing every isolated Pell-solvable parameter. Whenever $\Anom_{\Pell}(\cB^\circ) = \emptyset$ (in particular, for every non-affinely-isotrivial $1$-parameter family with $r_V \ge 2$), $\cS_{\Pell}$ is the exact set of all Pell-solvable parameters in $\cB^\circ(\C)$.
\end{enumerate}
\end{maintheorem}

Theorem~\ref{thm:Pell} makes the hyperelliptic Pell--Abel theorems of Zannier~\cite{Zannier2014,Zannier2019}, Masser--Zannier~\cite{MZ2015,MZ2020}, Barroero--Capuano~\cite{BC2020}, and the hyperelliptic specialization of Gao--Habegger~\cite{GH2026} both effective and uniform. (We note honestly that Theorem~\ref{thm:Pell} does not establish an effective version of full Relative Manin--Mumford for arbitrary abelian schemes; it resolves full effectivity and height-independent uniformity for the classical hyperelliptic Pell--Abel families in all genera $g \ge 2$.)

Finally, for a smooth projective curve $C$ of genus $g \ge 2$ over $\C$, let $\TP_{\ge m}(C)$ denote the set of all torsion packets $T \subset C(\C)$ of cardinality at least $m$ (equivalence classes under $P \sim Q \iff [P - Q] \in \Jac(C)_{\tors}$). Bounding the \emph{number} of torsion packets cannot be deduced from single-curve bounds such as~\cite{YYZ2026}; it requires higher-dimensional effective Manin--Mumford on the difference surface $C - C \subset \Jac(C)$ and the threefold $\delta_3(C^3) \subset \Jac(C)^2$.

\begin{maintheorem}[Effective uniform Baker--Poonen theorem on all curves]\label{thm:BP}
Let $C$ be a smooth projective curve of genus $g \ge 2$ over $\C$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{(All curves of all genera $g \ge 2$, zero exclusions.)}
\[
\sum_{T \in \TP_{\ge 3}(C)} |T|(|T|-1)(|T|-2) \le C_{\eff}\!\big(2g, 3, 768 g^2(g-1)\big),
\qquad
|\TP_{\ge 3}(C)| \le \tfrac{1}{6}\, C_{\eff}\!\big(2g, 3, 768 g^2(g-1)\big).
\]
\item \emph{(All non-trivial torsion packets for $g \ge 3$ off the bielliptic hyperelliptic locus in $\cM_3$.)} If $g \ge 3$ and $C$ is not a bielliptic hyperelliptic curve of genus $3$, then
\[
\sum_{T \in \TP_{\ge 2}(C)} |T|(|T|-1) \le 2\, C_{\eff}\!\big(g, 2, 32 g(g-1)\big),
\qquad
|\TP_{\ge 2}(C)| \le C_{\eff}\!\big(g, 2, 32 g(g-1)\big).
\]
\end{enumerate}
\end{maintheorem}

Theorem~\ref{thm:BP} makes the theorem of Baker--Poonen~\cite{BP2001} both uniform and effective. We complement it with a moduli-space exhaustion theorem over $\cM_g(192)$. Let $\cC_g^{(m)} \to \cM_g(192)$ be the $m$-fold fiber power of the universal smooth genus-$g$ curve with level-$192$ structure, $\Phi_m : \cC_g^{(m)} \to \cA_g^{m-1}(192)$ the difference-Torelli morphism $(C, P_1, \dots, P_m) \mapsto (\Jac(C), [P_2 - P_1], \dots, [P_m - P_1])$, $V_m := \overline{\Phi_m(\cC_g^{(m)})} \subset \cA_g^{m-1}(192)$ (of dimension $3g - 3 + m$ for $m \ge 3$), and $\cT_{g,m} := \{(C, P_1, \dots, P_m) \in \cC_g^{(m)} : P_i \text{ distinct},\, [P_i - P_1] \in \Jac(C)_{\tors}\}$.

\begin{maintheorem}[Moduli-space exhaustion in $\cM_g$, generic non-existence, and non-hyperelliptic families]\label{thm:moduli}
Set $m_0(2) := 6$ and $m_0(g) := 5$ for $g \ge 3$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{(Optimal exhaustion and height bounds.)}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For all $g \ge 2$ and $m \ge m_0(g)$, $\Phi_m(\cT_{g,m})$ is exhausted by finitely many proper optimal subvarieties $W \subsetneq V_m$ bounded by $\ack(26, \delta_m + s(g,m-1) + 1)$ for an automorphic cutout weight $\delta_m \in \N$ (where $\ack$ is the Ackermann function and $s(g,m-1) := 2^{16g^2 + 8g + 2(m-1)}$ is the index bound~\eqref{eq:s-gm}). For $g = 2$ and every $m \ge 6$, an explicitly computable envelope weight $\delta_m^{(2)}$ yields an explicitly computable bound on the exhausting proper optimal subvarieties $W \subsetneq V_m$ (whereas for $g \ge 3$ and $m_0(g) \le m < m(g,1,4g)$, $\delta_m$ is existential).
\item For all $g \ge 2$ and all $m \ge m(g,1,4g)$ (defined in~\eqref{eq:m-choice}), the Chow-incidence envelope $U_m(g,1,4g) \supseteq V_m$ yields an explicitly computable bound on the optimal subvarieties $W \in \Opt(U_m(g,1,4g))$ with $W \cap V_m \subsetneq V_m$ exhausting $\Phi_m(\cT_{g,m})$.
\item Via the $(\Gm)^{m-1}$-torsor model over Mumford's level-$(8,16)$ Segre-theta target $Y_0^{(m-1)} := \Phi_8^{(m-1)}(\cA_g^{m-1}(8,16))$ (Section~\ref{subsec:pell-rigidity}), every $0$-dimensional optimal point of the genus-$2$ eliminated locus $Z_{\elim} \supseteq V_m$ (Section~\ref{subsec:moduli}; $g = 2$, $m \ge 6$, coinciding on the smooth-curve locus with $0$-dimensional optimal points of $V_m$) and every $0$-dimensional optimal point of $U_m(g,1,4g)$ ($g \ge 2$, $m \ge m(g,1,4g)$) satisfies explicitly computable algebraic degree and height bounds (at level $(8,16)$ and via pullback height at level $192$, with residue-field extension bounded by $[\overline{\Gamma}_{\Sp}(8,16) : \overline{\Gamma}_{\Sp}(192)]$), alongside existential bounds for $V_m$ ($g \ge 3$, $m \ge 5$).
\end{enumerate}
\item \emph{(Generic non-existence for $g \ge 3$.)} For every $g \ge 3$ and $N \ge 2$, the locus of curves $C \in \cM_g$ admitting distinct points $P_1 \neq P_2$ with $N(P_2 - P_1) \sim 0$ has dimension at most $2g - 1 < 3g - 3$. In particular, a very general curve of genus $g \ge 3$ admits no non-trivial torsion packets.
\item \emph{(Hyperelliptic thresholds and positive-dimensional non-hyperelliptic families.)} On the hyperelliptic locus $\cH_g$, adding $k$ conjugate non-Weierstrass pairs to the $2g+2$ Weierstrass points has expected dimension $(2g-1) - k(g-1)$, becoming negative at $m \ge 14$ on $\cM_2$ and $m \ge 2g + 8$ on $\cH_g$ ($g \ge 3$). In every genus $g \ge 3$, explicit $(g-1)$-dimensional non-hyperelliptic trigonal families with $3$-torsion packets of size $g+2$ lie inside proper optimal subvarieties of $V_{g+2}$ exhausted by Part~\textup{(1)(a)}. Likewise, infinitely many $1$-dimensional bielliptic double-cover families with $2N$-torsion packets of size $2g - 2$ lie inside proper optimal subvarieties of $V_{2g-2}$: for $g \ge 4$ ($2g - 2 \ge 6 > m_0(g)$) they are exhausted by Part~\textup{(1)(a)}, while for $g = 3$ ($m = 4 < m_0(3)$) they are exhausted directly by finitely many proper optimal subvarieties of $V_4$ arising from the boundedly many level-$192$ marking components of strictly atypical defect at most $3 < 5 = \defect(V_4)$.
\end{enumerate}
\end{maintheorem}

\begin{table}[t]
\centering
\small
\renewcommand{\arraystretch}{1.22}
\begin{tabularx}{\textwidth}{@{} >{\raggedright\arraybackslash}p{3.1cm} >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}X @{}}
\toprule
\textbf{Problem} & \textbf{Before this paper} & \textbf{After (this paper)} \\
\midrule
Uniform Manin--Mumford &
Non-effective for $r \ge 2$ and non-PPAVs~\cite{GGK2026,GH2026}; explicit polynomial bounds for single curves ($r=1$) in Jacobians~\cite{LSW2025,YYZ2026}. &
Explicitly computable $C_{\eff}(g,r,d)$ and $M_{\eff}(g,r,d)$ for \emph{all} dimensions $r$ and \emph{all} polarized $(A,L)$ over $\C$ (Theorem~\ref{thm:MM}; independent curve Corollary~\ref{cor:MM-curve}). \\
\addlinespace[4pt]
Bogomolov--Fu--Tschinkel (Kummer) &
Non-effective uniformity at $g=1$ over $\C$~\cite{BFT2018,DKY2020,DM2024comp,Poineau2025}; explicit $g=1$ bounds only under reduction hypotheses~\cite{BvBH2024}; open for $g \ge 2$. &
Explicitly computable $C_{\BFT}(g)$ and $M_{\BFT}(g)$ for \emph{all} $g \ge 1$ over $\C$ with zero reduction hypotheses + exact classification of $\SpecLocus(Z_\gamma)$ (Theorem~\ref{thm:BFT}). \\
\addlinespace[4pt]
Abel (1826) Pell problem \& continued fractions &
Non-effective finiteness in families~\cite{Zannier2014,MZ2015,Zannier2019,MZ2020,BC2020}; no height-independent uniform bound, no period bound, no decision algorithm. &
Height-independent uniform bound $N_{\Pell}$ over $\C$ (families of essential dimension $1 \le k' < g$); explicit $(D_{\max}, H_{\max}, N_{\max}, L)$ and Turing decision algorithm over $\Qbar$ (Theorem~\ref{thm:Pell}). \\
\addlinespace[4pt]
Baker--Poonen torsion packets \& $\cM_g$ &
Per-curve finiteness~\cite{BP2001}; no effective uniform bound on the \emph{number} of torsion packets (requires $r \ge 2$ difference loci). &
Effective uniform bounds on $|\TP_{\ge 3}(C)|$ (all $g \ge 2$) and $|\TP_{\ge 2}(C)|$ ($g \ge 3$ off biell.\ hyp.\ $g=3$), plus explicit $\cM_g$ optimal exhaustion (Theorems~\ref{thm:BP}--\ref{thm:moduli}). \\
\bottomrule
\end{tabularx}
\vspace{0.4em}
\caption{Comparison of the best prior results (left) and the new effective uniform theorems proved in this paper (right).}
\label{tab:before-after}
\end{table}

\subsection{Overview of the unified method and organization}\label{subsec:overview}

Four structural innovations turn Alp\"oge's effective mixed Shimura optimal-subvariety and height-bounded model theorems~\cite{Alpoge2026} into explicit geometric and algorithmic theorems across all four settings (Figure~\ref{fig:architecture}):

\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Unified level-$192$ Jacobi--Heisenberg mixed Shimura datum (Section~\ref{sec:datum}).} Choosing $N = 192 = 64 \times 3$ simultaneously trivializes all squared level-$4$ and level-$8$ theta multipliers, satisfies the congruence-level-$3$ hypothesis for basepoint-free Siegel cusp forms, and forces smooth toroidal compactifications of $A_g(192)$ to be of compact general type in every genus $g \ge 1$. Establishing an exact dictionary between classical holomorphic Siegel--Jacobi forms and Alp\"oge's automorphic frame forms, we prove a general global-Voronoi holomorphic extension theorem (Proposition~\ref{prop:voronoi}) that cleanly eliminates any circularity in identifying Zariski-closed subsets of $\cA_g^m(192)$ with automorphic zero loci.
\item \emph{Zero-Schottky Chow-cone elimination and nef-cone degree bounds (Section~\ref{sec:MM}).} Instead of cutting out the Torelli locus, we embed every $r$-dimensional subvariety $X \subset A_\tau$ via its Chow form into a universal difference-incidence variety $U_m \subset \cA_g^{m-1}(192)$, eliminate fiber variables via level-$4$/level-$8$ theta addition and Koll\'ar's Effective Nullstellensatz~\cite{Kollar1988}, bound optimal-component degrees via our global-Voronoi nef-cone engine and the exact rational Hirzebruch--Mumford Hodge volume (Lemma~\ref{lem:HM-vol}), and descend by induction via a factor-$m$-free grid-covering lemma and polarization isogeny reduction. Theorems~\ref{thm:BFT} and~\ref{thm:BP} then follow cleanly from exact Kummer rigidity (Section~\ref{sec:BFT}) and injectivity of the difference maps $\delta_2, \delta_3$ (Section~\ref{sec:BP}).
\item \emph{Hyperelliptic theta-ratio stratification and automatic irreducibility (Sections~\ref{subsec:pell-setup}--\ref{subsec:pell-unif}).} Using Poor's characterization of the hyperelliptic locus~\cite{Poor1994} combined with a combinatorial $\F_2$-symplectic proof that every reducible period matrix kills an admissible even theta-null (Lemma~\ref{lem:auto-irred}), we encode the $2g$ affine root cross-ratios as exact weight-$2$, index-$1$ Jacobi-theta quotients. Generic flatness and universal openness~\cite{EGAIV2} then make our uniform bound $N_{\Pell}$ completely independent of arbitrarily high-degree deleted boundary loci $\overline{\cB} \setminus \cB$.
\item \emph{Normalized $(\Gm)^r$-torsor Hom-scheme rigidity and good-reduction Weil bounds (Sections~\ref{subsec:pell-rigidity}--\ref{subsec:moduli}).} Because Alp\"oge's height-bounded projective model $\overline{X_\Lambda}$ lives on the un-saturated $(\Gm)^r$-torsor quotient $X_\Lambda^{\an} = \Lambda \backslash \cD$ rather than directly on $\cA_g^r$, we prove that the graph closure of the projection $\pi_\Lambda : \overline{X_\Lambda} \dashrightarrow \overline{Y_0}$ onto Mumford's level-$(8,16)$ Segre-theta model is an isolated $0$-dimensional point of its Hilbert/Chow scheme (combining compact general type, rational connectedness of toric fibers, the Iitaka fibration, Kobayashi--Ochiai finiteness, and Lang--N\'eron countability), and pass to the finite normalization $\overline{X_\Lambda}^{\norm}$ via Zariski's Main Theorem to push optimal fibers forward with zero boundary enlargement. A self-contained Chebyshev good-reduction Weil bound then converts height and degree bounds into an explicit minimal Pell degree bound $N_{\max}$ and a Northcott Turing decision algorithm.
\end{enumerate}

To keep the main narrative self-contained and uninterrupted, routine Lie-lattice verifications, frame-determinant computations, and the Siegel--Cholesky Voronoi punctured-disk estimate are collected in Appendix~\ref{app:datum-voronoi}, while the toroidal boundary-slope calculation, nef-class telescoping degree bound, and a verbatim cross-reference index to Alp\"oge's formal declarations~\cite{Alpoge2026} appear in Appendix~\ref{app:torsor-index}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  >=Latex,
  box/.style={draw=accentSlate, fill=softSlate, rounded corners=3pt, line width=0.7pt, align=center, font=\footnotesize, inner sep=4.5pt, text width=6.8cm, minimum height=1.15cm},
  core/.style={draw=newBoldBorder, fill=newBold!12, rounded corners=3pt, line width=0.9pt, align=center, font=\footnotesize\bfseries, inner sep=5pt, text width=14.6cm},
  pillar/.style={draw=newBoldBorder, fill=priorEff!75, rounded corners=3pt, line width=0.8pt, align=center, font=\scriptsize, inner sep=4pt, text width=3.35cm, minimum height=1.30cm}
]
  \node[core] (engine) at (0, 0) {%
    Unified Level-$192$ Jacobi--Heisenberg Mixed Shimura Engine ($D_{g,m} \to \cA_g^m(192)$, Section~\ref{sec:datum})\\[1.5pt]
    \normalfont\scriptsize Classical Siegel--Jacobi dictionary $\cdot$ Basepoint-free cusp padding\\
    \normalfont\scriptsize Global-Voronoi holomorphic extension $\cdot$ Exact Hirzebruch--Mumford Hodge volume%
  };

  \node[box] (lefteng) at (-3.80, -1.85) {%
    \textbf{Chow-Cone \& Nef-Cone Engine (Sec.~\ref{sec:MM})}\\
    \scriptsize $U_m$ via Koll\'ar Nullstellensatz, Grid-Covering \& Isogeny Descent%
  };
  \node[box] (righteng) at (3.80, -1.85) {%
    \textbf{Theta-Ratio \& $(\Gm)^r$-Torsor Rigidity (Sec.~\ref{sec:Pell})}\\
    \scriptsize Auto-irreducibility, EGA IV$_2$ flatness, ZMT \& Weil bound%
  };

  \node[pillar] (t1) at (-5.80, -3.80) {%
    {\footnotesize\textbf{Theorem~\ref{thm:MM}}}\\[1pt]
    Effective Uniform\\
    Manin--Mumford (all $r, L$)%
  };
  \node[pillar] (t2) at (-1.93, -3.80) {%
    {\footnotesize\textbf{Theorem~\ref{thm:BFT}}}\\[1pt]
    Effective Higher-Dim\\
    BFT (all $g \ge 1$; Sec.~\ref{sec:BFT})%
  };
  \node[pillar] (t3) at (1.93, -3.80) {%
    {\footnotesize\textbf{Theorem~\ref{thm:Pell}}}\\[1pt]
    Effective Abel (1826)\\
    Pell \& Alg.\ ($g{\ge}2$)%
  };
  \node[pillar] (t4) at (5.80, -3.80) {%
    {\footnotesize\textbf{Theorems~\ref{thm:BP}--\ref{thm:moduli}}}\\[1pt]
    Baker--Poonen Counts\\
    \& $\cM_g$ (Sec.~\ref{sec:BP})%
  };

  \draw[->, line width=0.8pt, accentSlate] (engine.south -| lefteng.north) -- (lefteng.north);
  \draw[->, line width=0.8pt, accentSlate] (engine.south -| righteng.north) -- (righteng.north);

  \draw[->, line width=0.8pt, newBoldBorder] (lefteng.south -| t1.north) -- (t1.north);
  \draw[->, line width=0.8pt, newBoldBorder] (lefteng.south -| t2.north) -- (t2.north);
  \draw[->, line width=0.8pt, newBoldBorder] (righteng.south -| t3.north) -- (t3.north);
  \draw[->, line width=0.8pt, newBoldBorder] (righteng.south -| t4.north) -- (t4.north);
  \draw[->, line width=0.7pt, accentSlate] (t1.east) -- (t2.west);
  \draw[->, line width=0.7pt, accentSlate] (t1.south) -- ++(0, -0.35) -| (t4.south);
\end{tikzpicture}
\caption{Architecture of the unified level-$192$ mixed Shimura engine feeding Theorems~\ref{thm:MM}--\ref{thm:moduli} in order, with zero crossing connectors (the lower bus indicates the deduction of Theorem~\ref{thm:BP} from Theorem~\ref{thm:MM} and the use of the Chow-incidence envelope $U_m$ alongside $(\Gm)^{m-1}$-torsor rigidity in Theorem~\ref{thm:moduli}).}
\label{fig:architecture}
\end{figure}

\section{The Level-$192$ Jacobi--Heisenberg Mixed Shimura Framework}\label{sec:datum}

Throughout this paper we fix the unified congruence level $192 = 64 \times 3$. This single level simultaneously achieves three properties:
\begin{itemize}[leftmargin=2em]
\item Since $64 \mid 192$, conjugating $\Gamma_{\Sp}(192)$ by both $S_4 = \mathrm{diag}(4 I_g, I_g)$ and $S_8 = \mathrm{diag}(8 I_g, I_g)$ lands inside $\Gamma_{\Sp}(24) \le \Gamma_{\Sp}(8) \le \Gamma_{\Sp}(4,8)$, trivializing all squared level-$4$ and level-$8$ theta multipliers;
\item Since $3 \mid 192$, $\Ad(\Gamma_{\Sp}(192)) \le \Ad(\Gamma_{\Sp}(3))$ lies in the principal level-$3$ congruence subgroup of $\Aut_{\Z}(\fsp_{2g}(\Z))$, meeting the level-$3$ congruence hypothesis of Alp\"oge's pure-Shimura projective-model theorem~\cite{Alpoge2026};
\item Since $192 > 12$, smooth toroidal compactifications of $A_g(192)$ are of compact general type in every dimension $g \ge 1$ (Section~\ref{subsec:pell-rigidity}).
\end{itemize}
Whenever we invoke Alp\"oge's (2026) effective mixed Shimura optimal-subvariety and height-bounded model theorems~\cite{Alpoge2026}, we express the hypotheses in classical geometric and automorphic language; Appendix~\ref{subsec:lean-index} records the verbatim correspondence with the formal declarations in~\cite{Alpoge2026}.

\subsection{Explicit integer Jacobi--Heisenberg datum and congruence level $192$}\label{subsec:datum-def}

Fix integers $g \ge 1$ and $m \ge 1$. Let $\Omega_g := \begin{pmatrix} 0 & I_g \\ -I_g & 0 \end{pmatrix} \in \GL_{2g}(\Z)$ ($\Omega_g^T = -\Omega_g$, $\Omega_g^2 = -I_{2g}$), and write $\Psi(u, v) := u^T \Omega_g v$ on $\Z^{2g}$. Define the free $\Z$-module $\fg(\Z) = \Z^n$ of rank
\[
n = n(g,m) := g(2g+1) + 1 + 2gm + m = 2g^2 + (2m+1)g + m + 1
\]
with ordered $\Z$-basis partitioned into three weight layers $\fg = \fg_0 \oplus \fg_1 \oplus \fg_2$:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\fg_0(\Z) = \fsp_{2g}(\Z) \oplus \Z w$ (rank $g(2g+1)+1$), with standard symplectic basis $H_{pq} = E_{p,q} - E_{g+q, g+p}$ ($1 \le p,q \le g$), $U_{pq} = E_{p, g+q} + E_{q, g+p}$ ($p < q$), $U_{pp} = E_{p, g+p}$, $L_{pq} = E_{g+p, q} + E_{g+q, p}$ ($p < q$), $L_{pp} = E_{g+p, p}$ of $\fsp_{2g}(\Z)$, together with the grading vector $w$.
\item $\fg_1(\Z) = (\Z^{2g})^{\oplus m}$ (rank $2gm$), with symplectic basis $\{e_1^{(a)}, \dots, e_g^{(a)}, f_1^{(a)}, \dots, f_g^{(a)}\}$ on each copy $a \in \{1, \dots, m\}$, so $\Psi(e_p^{(a)}, f_q^{(a)}) = \delta_{pq}$.
\item $\fg_2(\Z) = \bigoplus_{a=1}^m \Z \tilde{\mathbf{z}}_a$ (rank $m$), with rescaled central basis vectors $\tilde{\mathbf{z}}_1, \dots, \tilde{\mathbf{z}}_m$.
\end{enumerate}

We equip $\fg(\Z)$ with the $\Z$-bilinear skew-symmetric bracket $[\cdot,\cdot]$ defined by the ordinary matrix commutator $[X,Y] = XY - YX$ on $\fsp_{2g}(\Z)$; $[w, X] = 0$, $[w, v] = v$, and $[w, \tilde{\mathbf{z}}_a] = 2\tilde{\mathbf{z}}_a$ for $X \in \fsp_{2g}$, $v \in \fg_1$; $[X, (v^{(1)}, \dots, v^{(m)})] = (X v^{(1)}, \dots, X v^{(m)})$ and $[X, \tilde{\mathbf{z}}_a] = 0$; the Heisenberg bracket
\[
[v, v'] := 2 \sum_{a=1}^m \Psi(v^{(a)}, v'^{(a)})\, \tilde{\mathbf{z}}_a \qquad \text{(i.e., } [e_p^{(a)}, f_q^{(b)}] = 2\delta_{ab}\delta_{pq}\tilde{\mathbf{z}}_a\text{)}
\]
on $\fg_1(\Z)$; and $[\tilde{\mathbf{z}}_a, v] = [\tilde{\mathbf{z}}_a, \tilde{\mathbf{z}}_b] = 0$ on $\fg_2(\Z)$. Setting $D = D_{g,m}$ to be the triple consisting of the integer Lie lattice $L = (\fg(\Z), [\cdot,\cdot])$, the grading vector $w$, and the central weight-$2$ subspace $D.u := \fg_2(\Q) = \operatorname{span}_\Q\{\tilde{\mathbf{z}}_1, \dots, \tilde{\mathbf{z}}_m\}$, we have the following verification (proved in Appendix~\ref{app:datum-proofs}).

\begin{proposition}[Integral Jacobi--Heisenberg mixed Shimura datum]\label{prop:datum}
Define the basepoints
\[
J_0 := -\tfrac{1}{2}\Omega_g = -\tfrac{1}{2}\sum_{p=1}^g (U_{pp} - L_{pp}) \in \fsp_{2g}(\R),
\qquad
\mu_0 := -i J_0 - \tfrac{1}{2} w \in \C^n.
\]
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Every structure constant of $\fg(\Z)$ lies in $\{-2,-1,0,1,2\}$, making $L$ an integral Lie lattice of rank $n(g,m)$.
\item The triple $D_{g,m} = (L, w, \fg_2(\Q))$ is a mixed Shimura datum in the sense of~\cite{Alpoge2026}: $\ad(w)$ has eigenvalues $\{0,1,2\}$ with graded parts $\fg_0, \fg_1, \fg_2$; the Killing orthogonal complement of $w$ in $\fg_0(\Q)$ is $\fsp_{2g}(\Q)$, which centralizes $\fg_2(\Q)$; and $D.u = \fg_2(\Q)$.
\item The element $J_0$ satisfies the pure positivity conditions for $D_{g,m}$, the basepoint $\mu_0$ lies in the period domain of $D_{g,m}$, and its complex dimension satisfies
\[
\dim_{\C} \cD_{g,m} = \frac{g(g+1)}{2} + gm + m,
\qquad
\dim_{\C} \cD_{g,m} - \dim_\Q D.u = \frac{g(g+1)}{2} + gm = \dim_{\C} \cA_g^m.
\]
\end{enumerate}
\end{proposition}

For $\tau = X + iY \in \HH_g$, set $g_\tau := \begin{pmatrix} Y^{1/2} & X Y^{-1/2} \\ 0 & Y^{-1/2} \end{pmatrix} \in \Sp_{2g}(\R)$ and $J(\tau) := g_\tau J_0 g_\tau^{-1} = -\frac{1}{2} g_\tau \Omega_g g_\tau^{-1}$. Write $\cD = \cD_{g,m}$ for the Hermitian mixed period domain attached to $(D_{g,m}, \mu_0)$.

\begin{proposition}[Hermitian domain, automorphisms, and level-$192$ subgroup]\label{prop:domain-gamma}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item The period domain $\cD$ is parametrized bijectively by triples $(\tau, v, \zeta) \in \HH_g \times (\R^{2g})^m \times \C^m$ via
\[
\mu(\tau, v, \zeta) := \exp(\ad(s))\exp(\ad(v))\!\left(-i J(\tau) - \tfrac{1}{2} w\right),
\qquad
s = \sum_{a=1}^m 2\zeta_a \tilde{\mathbf{z}}_a.
\]
For every $v \in \fg_1(\Z)$, $\exp(\ad(v)) = 1 + \ad(v) + \frac{1}{2}\ad(v)^2 \in \GL_n(\Z)$.
\item The full integral automorphism group $\Aut_{\Z}(D_{g,m}, \mu_0)$ is given by
\[
\Aut_{\Z}(D_{g,m}, \mu_0) = \big(\Sp_{2g}(\Z) \times \{\pm 1\}^{m-1}\big) \ltimes \big(\exp(\ad(\fg_1(\Z))) \cdot \exp(\ad(\tfrac{1}{2}\fg_2(\Z)))\big),
\]
where $(g_1, \varepsilon_2, \dots, \varepsilon_m)$ acts on $\fsp_{2g}$ by $\Ad(g_1)$, fixes $w$ and $\fg_2$, and acts on $\fg_1$ by the block-diagonal matrix $\mathrm{diag}(g_1, \varepsilon_2 g_1, \dots, \varepsilon_m g_1)$.
\item Define the congruence subgroup
\[
\Gamma_{g,m}(192) := \Gamma_{\Sp}(192) \ltimes \Big(\exp(\ad(\fg_1(\Z))) \cdot \exp(\ad(\fg_2(\Z)))\Big) \le \Aut_{\Z}(D_{g,m}, \mu_0),
\]
and set
\begin{equation}\label{eq:s-gm}
s(g,m) := 2^{16g^2 + 8g + 2m}.
\end{equation}
Then the orbit quotient of $\cD$ by $\Gamma_{g,m}(192)$ and complex central translations along $D.u$ is the $m$-fold fibered universal PPAV $\cA_g^m(192) \to A_g(192)$ (with fiber $A_\tau^m = (\C^g/(\Z^g + \tau\Z^g))^m$). Both the datum size bound $s(g,m)$ and the index bound $[\Aut_{\Z}(D_{g,m}, \mu_0) : \Gamma_{g,m}(192)] \le s(g,m)$ hold for all $g,m \ge 1$ with $192 \le s(g,m)$. Moreover, any subgroup $\Lambda \le \Aut_{\Z}(D_{g,m}, \mu_0)$ satisfying $\gamma \equiv I_n \pmod{192}$ entrywise automatically satisfies $\Lambda \le \Gamma_{g,m}(192)$.
\end{enumerate}
\end{proposition}

The proof of Proposition~\ref{prop:domain-gamma} is given in Appendix~\ref{app:datum-proofs}.

\subsection{Siegel--Jacobi form dictionary, basepoint-free cusp forms, and Hodge volume}\label{subsec:jacobi-dict}

For $(\tau, v, \zeta) \in \HH_g \times (\R^{2g})^m \times \C^m$ with $v^{(a)} = \binom{v_1^{(a)}}{v_2^{(a)}}$, introduce the holomorphic coordinates
\[
z^{(a)} := v_1^{(a)} - \tau v_2^{(a)} \in \C^g,
\qquad
\tilde{\zeta}_a := \zeta_a - \tfrac{1}{2}(v_2^{(a)})^T z^{(a)} \in \C \qquad (1 \le a \le m).
\]
Set $d_{\cD} := \frac{g(g+1)}{2} + gm + m$.

\begin{proposition}[Canonical holomorphic frame and exact Siegel--Jacobi form dictionary]\label{prop:isform}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For every $\mu = \mu(\tau, v, \zeta) \in \cD$, the $(-1)$-annihilator $\ker((\ad\mu)^T + 1) \subset (\fg_\C)^*$ is spanned by the $d_{\cD}$ linear functionals on $y = X + \lambda w + u + \sum_a \xi_a \tilde{\mathbf{z}}_a$ (with $X = \begin{pmatrix} A & B \\ C & -A^T \end{pmatrix} \in \fsp_{2g}(\C)$ and $u^{(a)} = \binom{u_1^{(a)}}{u_2^{(a)}} \in \C^{2g}$):
\begin{align*}
\Phi_\tau(y) &= \begin{pmatrix} I_g & -\tau \end{pmatrix} X \begin{pmatrix} \tau \\ I_g \end{pmatrix}, \\
\widehat{\Lambda}_{\tau, z}^{(a)}(y) &= \begin{pmatrix} I_g & -\tau \end{pmatrix} u^{(a)} + \begin{pmatrix} I_g & -\tau \end{pmatrix} X \binom{z^{(a)}}{0} + \lambda z^{(a)}, \\
\widehat{\mathbf{z}}_a^*(y) &= \xi_a + 4\lambda \tilde{\zeta}_a - (z^{(a)})^T C z^{(a)} - 2(z^{(a)})^T u_2^{(a)}.
\end{align*}
The resulting $n \times d_{\cD}$ matrix $B_{\hol}(\tau, z, \tilde{\zeta})$ defines a holomorphic frame at $\mu$ whose transformation under $\gamma \in \Sp_{2g}(\R)$ (with $\gamma^{-1} = \begin{pmatrix} A & B \\ C & D \end{pmatrix}$) satisfies $\gamma^T B_{\hol}(\tau, z, \tilde{\zeta}) = B_{\hol}(\tau', z', \tilde{\zeta}') \cdot G_\gamma$ with $\det G_\gamma = \det(C\tau + D)^{+(g+1+m)}$, and under real $a = g_{\tau'}^{-1}\exp(\ad(-v))$ at $B_0 := B_{\hol}(iI_g, 0, 0)$ satisfies $\det G_a = (\det Y')^{-(g+1+m)/2}$ and $\operatorname{Im}(\tilde{\zeta}'_a) = +\frac{1}{2}(v_2^{(a)})^T Y' v_2^{(a)}$.
\item Let $k \in \N$, $\tilde{M} = (\tilde{M}_1, \dots, \tilde{M}_m) \in \Z_{\ge 0}^m$, and $\chi := -\sum_{a=1}^m \tilde{M}_a \tilde{\mathbf{z}}_a$. A holomorphic function $\phi : \HH_g \times \C^{gm} \to \C$ defines a mixed automorphic form
\[
f\big(B_{\hol}(\tau, z, \tilde{\zeta}) \cdot G\big) := (\det G)^{-k} e^{4\pi i \sum_{a=1}^m \tilde{M}_a \tilde{\zeta}_a} \phi(\tau, z)
\]
of weight $k$ and character $\chi$ on $\Gamma_{g,m}(192)$ in the sense of~\cite{Alpoge2026} (including global frame-boundedness along all real automorphisms) if and only if:
\begin{itemize}[leftmargin=1.8em]
\item \emph{(Symplectic modularity of weight $k(g+1+m)$.)} For all $\gamma = \begin{pmatrix} A & B \\ C & D \end{pmatrix} \in \Gamma_{\Sp}(192)$,
\begin{align*}
\phi\!\big((A\tau+B)(C\tau+D)^{-1},\, &(C\tau+D)^{-T} z\big) \\
&= \det(C\tau+D)^{k(g+1+m)} \exp\!\Big(2\pi i \sum_{a=1}^m \tilde{M}_a (z^{(a)})^T (C\tau+D)^{-1} C z^{(a)}\Big) \phi(\tau, z);
\end{align*}
\item \emph{(Elliptic periodicity of index $\tilde{M}$.)} For all $p, q \in (\Z^g)^m$,
\[
\phi(\tau, z + p + \tau q) = \exp\!\Big(-2\pi i \sum_{a=1}^m \tilde{M}_a \big((q^{(a)})^T \tau q^{(a)} + 2(q^{(a)})^T z^{(a)}\big)\Big) \phi(\tau, z);
\]
\item \emph{(Global Petersson boundedness.)} There exists $C_0 > 0$ such that on all of $\HH_g \times (\R^{2g})^m$,
\[
(\det Y)^{k(g+1+m)/2} \exp\!\Big(-2\pi \sum_{a=1}^m \tilde{M}_a (v_2^{(a)})^T Y v_2^{(a)}\Big)\, |\phi(\tau, z)| \le C_0.
\]
\end{itemize}
\end{enumerate}
\end{proposition}

\begin{proof}[Proof sketch]
Part~\textup{(1)} is verified directly in Appendix~\ref{app:frame-proofs}. For Part~\textup{(2)}, weight-$k$ homogeneity $f(B\cdot G) = (\det G)^{-k} f(B)$ and $\Gamma_{g,m}(192)$-invariance $f(\gamma^T B) = f(B)$ translate via Part~\textup{(1)} directly into symplectic modularity of weight $k(g+1+m)$ and elliptic periodicity of index $\tilde{M}$. For global boundedness: specializing to $(\mu_0, B_0)$ and $a = g_{\tau'}^{-1}\exp(\ad(-v))$ yields Petersson boundedness with constant $C_0$. Conversely, any frame $B$ at $\mu = (1+\ad(s_1)) a_1^{-1}\mu_0$ has the form $B = (1+\ad(-s_1))^T a_1^T B_0 \cdot G_B$; because every real automorphism $a$ fixes $\fg_2$ pointwise, $a^T$ commutes with $(1+\ad(-s_1))^T$, giving $\|f(a^T B)\| = |\det G_B|^{-k} |e^{-2\pi i \chi \cdot s_1}| \cdot \|f((a_1 a)^T B_0)\|$. Writing $(a_1 a)^{-1} = \exp(\ad(s'))\exp(\ad(v')) g_{\tau'} k_0$ with real $s' \in \fg_2(\R)$ and $k_0 \in U(g) \times \{\pm 1\}^{m-1}$ gives $\|f((a_1 a)^T B_0)\| \le C_0$, establishing global boundedness for every $(\mu, B)$.
\end{proof}

\begin{lemma}[Basepoint-free Siegel cusp forms on $\Gamma_{\Sp}(192)$]\label{lem:cusp-forms}
Set $s_{\pure}(g) := 2^{16g^2 + 8g}$ and $R_{\pure}(g) := \ack(20, s_{\pure}(g) + 9)$. Then there exist $r \le R_{\pure}(g)$, a positive integer $k_0 \le R_{\pure}(g)$, and holomorphic Siegel cusp forms $h_1, \dots, h_r$ of classical weight $w_0 = k_0(g+1)$ on $\Gamma_{\Sp}(192)$ such that:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item At every cusp $\gamma \cdot \infty$ ($\gamma \in \Sp_{2g}(\Z)$), $(h_j|_\gamma)(\tau) = \sum_{T > 0} a_{j,\gamma}(T) e^{2\pi i \tr(T\tau)}$ is supported strictly on positive-definite half-integral matrices $T \in \frac{1}{192}\Sym_g^{\mathrm{ev}}(\Z)$;
\item $h_1, \dots, h_r$ have no common zero anywhere on $\HH_g$.
\end{enumerate}
\end{lemma}

\begin{proof}
Apply Alp\"oge's pure-Shimura projective-model theorem~\cite{Alpoge2026} to $L_{\pure} = \fsp_{2g}(\Z)$ ($n_{\pure} = g(2g+1)$, $J_0 = -\frac{1}{2}\Omega_g$, level $3$, $\Gamma_{\pure} = \Gamma_{\Sp}(64)$). Any integral automorphism $\alpha \in \Aut_{\Z}(\fsp_{2g}(\Z))$ preserving $\HH_g$ equals $\Ad(\gamma_0)$ for a primitive integer matrix $\gamma_0 \in \GSp_{2g}^+(\Q)$ with $\gamma_0^T \Omega_g \gamma_0 = \mu \Omega_g$ ($\mu \in \Z_{>0}$); since $\gamma_0 U_{pp} \Omega_g^{-1} \gamma_0^T = -(\gamma_0 e_p)(\gamma_0 e_p)^T$ and $\gamma_0 L_{pp}\Omega_g^{-1} \gamma_0^T = (\gamma_0 f_p)(\gamma_0 f_p)^T$ must be divisible by $\mu$, every prime dividing $\mu$ divides every column of $\gamma_0$, forcing $\mu = 1$ and $\Aut_{\Z}(\fsp_{2g}(\Z))^+ = \PSp_{2g}(\Z)$. Hence $[\Aut_{\Z}^+ : \Gamma_{\Sp}(64)] \le |\Sp_{2g}(\Z/64\Z)| < 2^{16g^2+8g} = s_{\pure}(g)$, and $\Ad(\Gamma_{\Sp}(192))$ lies in $\Ad(\Gamma_{\Sp}(64))$ intersected with the principal level-$3$ congruence subgroup of $\Aut_{\Z}(\fsp_{2g}(\Z))$. The projective model supplies $r \le R_{\pure}(g)$ and $0 < k_0 \le R_{\pure}(g)$ with $h_1, \dots, h_r$ never vanishing simultaneously on $\HH_g$.

Global boundedness gives $(\det Y)^{k_0(g+1)/2}|(h_j|_\gamma)(\tau)| \le C$ on $\HH_g$ for every $\gamma \in \Sp_{2g}(\Z)$. For any singular positive-semidefinite matrix $T_0 \in \frac{1}{192}\Sym_g^{\mathrm{ev}}(\Z)$, pick a nonzero primitive vector $u \in \Z^g$ with $T_0 u = 0$ and set $Y(t) := I_g + t u u^T \succ 0$ ($t > 0$). As $t \to +\infty$, $\det Y(t) = 1 + t\|u\|^2 \to +\infty$ while $\tr(T_0 Y(t)) = \tr(T_0)$ stays constant, so $(h_j|_\gamma)(X + iY(t)) \to 0$ uniformly in $X$. Fourier inversion over $[0,192]^{g(g+1)/2}$ then forces $a_{j,\gamma}(T_0) = 0$ at every cusp.
\end{proof}

Adopt the uniform subscript convention $a \in \{0, \frac{1}{4}, \frac{2}{4}, \frac{3}{4}\}^g$ and $\alpha \in \{0, \frac{1}{8}, \dots, \frac{7}{8}\}^g$ for the canonical level-$4$ and level-$8$ theta functions
\[
\theta_a^{(j)}(\tau, z^{(j)}) := \vartheta\!\begin{bmatrix} a \\ 0 \end{bmatrix}\!(4\tau, 4 z^{(j)}),
\qquad
\tilde{\theta}_\alpha^{(j)}(\tau, z^{(j)}) := \vartheta\!\begin{bmatrix} \alpha \\ 0 \end{bmatrix}\!(8\tau, 8 z^{(j)}).
\]

\begin{theorem}[Unified theta polynomials as bounded-weight forms]\label{thm:theta-forms}
Let $P = \sum_\nu c_\nu(\tau) M_\nu(\tau, z)$ be a polynomial in:
\begin{itemize}[leftmargin=1.8em]
\item level-$4$ theta functions $\theta_a^{(j)}(\tau, z^{(j)})$ and theta-nulls $\theta_a(\tau, 0)$ (classical weight $\frac{1}{2}$, fiber index $2$ on factor $j$ or $0$ at $z=0$),
\item level-$8$ theta functions $\tilde{\theta}_\alpha^{(j)}(\tau, z^{(j)})$ and theta-nulls $\tilde{\theta}_\alpha(\tau, 0)$ (classical weight $\frac{1}{2}$, fiber index $4$ on factor $j$ or $0$ at $z=0$), and
\item squared level-$1$ theta translates $\vartheta[\eta](z^{(j)}, \tau)^2$ and squared theta-nulls $\vartheta[\eta](0, \tau)^2$ ($\eta \in (\frac{1}{2}\Z/\Z)^{2g}$, classical weight $1$, fiber index $1$ or $0$, trivial elliptic character $+1$),
\end{itemize}
such that:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Every monomial $M_\nu$ has the same fiber-degree tuple $(d_j^{(1)}, d_j^{(4)}, d_j^{(8)})_{j=1}^m$ and the same total level-$4$, level-$8$, and squared level-$1$ degrees $(d^{(4)}, d^{(8)}, d^{(1)})$ (including $z=0$ theta-nulls; total degree $d := d^{(1)} + d^{(4)} + d^{(8)}$); and
\item All coefficient forms $c_\nu(\tau)$ are holomorphic Siegel modular forms on $\Gamma_{\Sp}(192)$ of the same classical weight $w_{\mathrm{coeff}} \in \frac{1}{2}\N$ sharing a common quadratic multiplier character $\chi_{\mathrm{coeff}} : \Gamma_{\Sp}(192) \to \{\pm 1\}$ (in particular $\chi_{\mathrm{coeff}} \equiv +1$ for constants $c_\nu \in \C$ or the cusp forms of Lemma~\ref{lem:cusp-forms}).
\end{enumerate}
Then $\{P = 0\} \subset \cD$ is cut out identically on $\cD$ by a finite family of mixed automorphic forms on $(D_{g,m}, \mu_0, \Gamma_{g,m}(192))$ of weight and character height at most
\[
\delta := \max\!\Big(R_{\pure}(g) + 2 w_{\mathrm{coeff}} + 2d + 1,\;\; \max_{1 \le j \le m} (2 d_j^{(1)} + 4 d_j^{(4)} + 8 d_j^{(8)})\Big) \le R_{\pure}(g) + 2 w_{\mathrm{coeff}} + 8d + 1.
\]
\end{theorem}

\begin{proof}
For every $\gamma = \begin{pmatrix} A & B \\ C & D \end{pmatrix} \in \Gamma_{\Sp}(192)$, we have $64 \mid C$, $16 \mid B$, and $A \equiv D \equiv I_g \pmod{192}$, so $\gamma_4 := S_4 \gamma S_4^{-1} \in \Gamma_{\Sp}(48) \le \Gamma_{\Sp}(4,8)$ and $\gamma_8 := S_8 \gamma S_8^{-1} \in \Gamma_{\Sp}(24) \le \Gamma_{\Sp}(4,8)$ with $\det D \equiv 1 \pmod 8$. By Igusa's transformation formula~\cite[Ch.~II~\S5, Ch.~V~\S1]{Igusa1972}, every level-$1$ squared theta factor $\vartheta[\eta](z^{(j)}, \tau)^2$ transforms with trivial character ($\kappa(\gamma)^2 = \chi_{-1}(\det D) = +1$ and $2\phi_\eta(\gamma) \in \Z$), while every monomial $c_\nu M_\nu$ transforms under $\gamma \in \Gamma_{\Sp}(192)$ by the same quadratic multiplier character $\chi_P(\gamma) := \chi_{\mathrm{coeff}}(\gamma)\, \kappa(\gamma_4)^{d^{(4)}} \kappa(\gamma_8)^{d^{(8)}} \in \{\pm 1\}$ (independent of $\nu$), with classical weight $w(P) = w_{\mathrm{coeff}} + d^{(1)} + \frac{1}{2}(d^{(4)} + d^{(8)})$ and elliptic index $\frac{1}{2}(2 d_j^{(1)} + 4 d_j^{(4)} + 8 d_j^{(8)})$. Hence $P^2$ transforms with trivial multiplier $\chi_P(\gamma)^2 = +1$, classical weight $w(P^2) \le 2 w_{\mathrm{coeff}} + 2d$, and integer index $\tilde{M}_j = 2 d_j^{(1)} + 4 d_j^{(4)} + 8 d_j^{(8)}$.

Choose $b_{\mathrm{pad}} \in \{0, 1, \dots, g+m\}$ with $w_0 + w(P^2) + b_{\mathrm{pad}} \equiv 0 \pmod{g+1+m}$, and set $k := (w_0 + w(P^2) + b_{\mathrm{pad}})/(g+1+m) \le R_{\pure}(g) + 2 w_{\mathrm{coeff}} + 2d + 1$. For each $i \in \{1, \dots, r\}$ (Lemma~\ref{lem:cusp-forms}) and each even theta characteristic $\varepsilon$, form
\[
\Phi_{i,\varepsilon}(\tau, z) := h_i(\tau) \cdot \vartheta[\varepsilon](0, \tau)^{2 b_{\mathrm{pad}}} \cdot P(\tau, z)^2.
\]
Each $\Phi_{i,\varepsilon}$ satisfies Proposition~\ref{prop:isform}\textup{(2)}'s symplectic modularity and elliptic periodicity with weight $k(g+1+m)$ and character $\chi = -\sum_{j=1}^m \tilde{M}_j \tilde{\mathbf{z}}_j$. By $\Gamma_{g,m}(192)$-invariance, global Petersson boundedness reduces to checking the finitely many cusp representatives $\gamma_0 \in \Sp_{2g}(\Z)/\Gamma_{\Sp}(192)$ on a Siegel fundamental domain: the normalized theta factors are $O_g(1)$ while $h_i|_{\gamma_0}$ decays exponentially in $\tr(Y)$ (Lemma~\ref{lem:cusp-forms}\textup{(1)}), overpowering $(\det Y)^{k(g+1+m)/2}$. Since neither $\{h_i\}$ nor $\{\vartheta[\varepsilon](0,\tau)\}$ has a common zero on $\HH_g$, we have $\{\forall i,\varepsilon,\ \Phi_{i,\varepsilon} = 0\} = \{P = 0\}$.
\end{proof}

\begin{lemma}[Exact rational Hirzebruch--Mumford Hodge volume]\label{lem:HM-vol}
Let $d_0 := \frac{g(g+1)}{2}$ ($g \ge 1$) and let $\Gamma \le \Sp_{2g}(\Z)$ be any torsion-free congruence subgroup (in particular $\Gamma_{\Sp}(4,8)$ or $\Gamma_{\Sp}(192)$), with image $\overline{\Gamma} \le \PSp_{2g}(\Z)$. On the Baily--Borel (or any smooth toroidal) compactification $\overline{A}_g(\Gamma)$ carrying the extended Hodge bundle $\overline{\omega}_{\Hodge}$,
\[
\int_{\overline{A}_g(\Gamma)} c_1(\overline{\omega}_{\Hodge})^{d_0} = [\PSp_{2g}(\Z) : \overline{\Gamma}] \cdot V_{\HM}(g),
\]
where the exact rational orbifold Hodge degree is
\[
V_{\HM}(g) := 2^{\binom{g}{2} - g + 1} d_0! \prod_{k=1}^g \frac{(k-1)!}{(2k-1)!}\,|\zeta(1-2k)|
= \frac{d_0!}{2^{g-1}(2\pi)^{d_0}} \prod_{k=1}^g \frac{(k-1)!}{\pi^k}\,\zeta(2k).
\]
In particular, $V_{\HM}(1) = \frac{1}{12}$, $V_{\HM}(2) = \frac{1}{1440}$, $V_{\HM}(3) = \frac{1}{90720}$, and for every $g \ge 1$,
\[
V_{\HM}(g) \le d_0! \prod_{k=1}^g (k-1)! \le d_0!\, (g!)^g.
\]
\end{lemma}

\begin{proof}
The compact dual of $\HH_g = \Sp_{2g}(\R)/U(g)$ is the Lagrangian Grassmannian $X_g^\vee = \mathrm{LG}(g, 2g)$ of dimension $d_0$, topological Euler characteristic $\chi(X_g^\vee) = 2^g$, and Pl\"ucker degree $2^{\binom{g}{2}} d_0! \prod_{k=1}^g \frac{(k-1)!}{(2k-1)!}$~\cite[Theorem~1.5]{vanderGeer1999}. By Siegel's volume formula and Harder's Gauss--Bonnet theorem, the stack $\cA_g = [\Sp_{2g}(\Z)\backslash \HH_g]$ has $|\chi_{\mathrm{orb}}(\cA_g)| = \prod_{k=1}^g |\zeta(1-2k)|$. Hirzebruch--Mumford proportionality~\cite[Theorem~3.1]{Mumford1977} gives $\int_{\overline{\cA}_g} c_1(\omega_{\Hodge})^{d_0} = 2^{\binom{g}{2} - g} d_0! \prod_{k=1}^g \frac{(k-1)!}{(2k-1)!} |\zeta(1-2k)|$. Since $\Gamma$ is torsion-free, $-I_{2g} \notin \Gamma$, so $[\Sp_{2g}(\Z) : \Gamma] = 2[\PSp_{2g}(\Z) : \overline{\Gamma}]$ multiplies the stack integral by $2$. Substituting $|\zeta(1-2k)| = \frac{2(2k-1)!}{(2\pi)^{2k}}\zeta(2k)$ and $\zeta(2k)/\pi^k < 1$ yields the closed formula and bound.
\end{proof}

\subsection{Global-Voronoi holomorphic extension on toroidal compactifications}\label{subsec:voronoi}

We now prove the key analytic extension proposition that feeds Proposition~\ref{prop:orbit-bij}, Lemma~\ref{lem:nef-deg}, and Proposition~\ref{prop:torsor-rigidity} strictly without circularity (relying solely on Proposition~\ref{prop:isform} and Lemma~\ref{lem:cusp-forms}). Let $\overline{\cG}_4 \to \overline{A}_g(192)^{\Vor}$ be the Voronoi semiabelian compactification carrying the level-$4$ theta bundle $\overline{\cL}_{4\Theta}$~\cite[Ch.~VI, Theorem~1.1]{FC1990}, \cite{Mumford1972}, and let $\widetilde{\cY} \to \overline{\cG}_4^{\times_{\overline{A}_g} r}$ be a smooth projective toroidal resolution of the $r$-fold fiber product ($r \ge 1$) compactifying $\cY := \cA_g^r(192)$. On $\widetilde{\cY}$, both the pulled-back Hodge bundle $\pi^*\overline{\omega}_{\Hodge}$ and each factor bundle $p_a^* \overline{\cL}_{4\Theta}$ (globally generated by the level-$4$ theta functions $\theta_{b_a}^{(a)}$) are semi-ample and hence nef.

\begin{proposition}[Cusp-padded global-Voronoi holomorphic extension]\label{prop:voronoi}
Fix $g, r \ge 1$ and $B \in \N$. Let $\phi(\tau, Q)$ be any holomorphic Siegel--Jacobi function on $\HH_g \times \C^{gr}$ of classical weight $w_\phi = k_\phi(g+1+r)$ and integer index $\tilde{M} = (\tilde{M}_1, \dots, \tilde{M}_r) \in \Z_{\ge 0}^r$ with $\max_a \tilde{M}_a \le B$ satisfying Proposition~\ref{prop:isform}\textup{(2)} on $\Gamma_{g,r}(192)$ (or any finite-index subgroup $\Lambda \le \Gamma_{g,r}(192)$). Set
\begin{equation}\label{eq:q0-def}
q_0 := \big\lceil 192\, g(r+1) B \cdot 4^{2g^2} \big\rceil,
\end{equation}
and let $h_i(\tau)$ ($1 \le i \le r_{\mathrm{cusp}}$) be any of the basepoint-free Siegel cusp forms of weight $w_0 = k_0(g+1)$ on $\Gamma_{\Sp}(192)$ from Lemma~\ref{lem:cusp-forms}. Then for every integer $q \ge q_0$, the cusp-padded fourth power
\[
\widetilde{F}_i(\tau, Q) := h_i(\tau)^q \cdot \phi(\tau, Q)^4
\]
extends holomorphically across every boundary divisor $E \subset \widetilde{\cY} \setminus \cY$ (with $\ord_E(\widetilde{F}_i) \ge 1$) as a global section
\[
\widetilde{F}_i \in H^0\!\Big(\widetilde{\cY},\; \pi^* \overline{\omega}_{\Hodge}^{\otimes (q w_0 + 4 w_\phi - \sum_{a=1}^r \tilde{M}_a)} \otimes \bigotimes_{a=1}^r p_a^* \overline{\cL}_{4\Theta}^{\otimes (2\tilde{M}_a)}\Big).
\]
\end{proposition}

\begin{proof}[Proof overview (complete analytic proof in Appendix~\ref{app:voronoi-proof})]
Because $\phi^4$ has even index $4\tilde{M}_a$ in each factor $a$ and each copy of $\overline{\cL}_{4\Theta}^{\otimes (2\tilde{M}_a)}$ carries index $4\tilde{M}_a$, trivial symplectic multiplier on $\Gamma_{\Sp}(192)$, and classical weight $\tilde{M}_a$, the automorphy factor of $\widetilde{F}_i$ matches the stated line bundle $\overline{\cL}_F$ identically on $\cY$. Along a transverse punctured holomorphic disk $0 < |q_E| < \varepsilon$ around a generic smooth point of any irreducible boundary divisor $E$ corresponding to a Siegel-reduced positive-semidefinite ray $R \in \overline{\cS}_g \cap \Sym_g(\Z)_{\ge 0} \setminus \{0\}$ of arbitrary rank $r_R \in \{1, \dots, g\}$, a Siegel--Cholesky matrix-norm bound gives $R \succeq 4^{-2g^2}\mathrm{diag}(R_{11}, \dots, R_{gg})$, forcing uniform exponential decay $|(h_i|_{\gamma_0})(\tau(w))^q| \le C_0 \exp(-\pi g(r+1) B \tr(R)\, t)$ independent of $\operatorname{Re} w$. Simultaneously, minimizing the discrete quadratic form $Q_R(k) = (k - \lambda_a)^T R (k - \lambda_a)$ over $\frac{1}{4}\Z^g$ yields a global Voronoi minimizer $k_a$ with a uniform $\frac{3}{4}$-Voronoi gap $Q_R(k_a + \ell) - Q_R(k_a) \ge \frac{3}{4} \ell^T R \ell$ ($\ell \in \Z^g$) and $Q_R(k_a) \le \frac{g}{64}\tr(R)$, producing a local generating frame $\prod_a \theta_{b_a^*}^{2\tilde{M}_a}$ of $\overline{\cL}_F$ whose ratio with $\widetilde{F}_i$ decays as $\exp(-\frac{7}{8}\pi g(r+1) B \tr(R)\, t) \to 0$ uniformly on the entire complex tubular neighborhood. Riemann's removable singularity theorem and Hartogs's lemma yield $\widetilde{F}_i \in H^0(\widetilde{\cY}, \overline{\cL}_F)$. The full calculation appears in Appendix~\ref{app:voronoi-proof}.
\end{proof}

\subsection{Orbit-saturated bijections}\label{subsec:orbit-bij}

Let $q_\Gamma : \cD \to \cA_g^m(192)$ denote the orbit quotient map of Proposition~\ref{prop:domain-gamma}\textup{(3)} (modulo $\Gamma_{g,m}(192)$ and complex central translations along $D.u$). Every special subset and every automorphic zero locus of $(D_{g,m}, \mu_0, \Gamma_{g,m}(192))$ is saturated under this equivalence relation.

\begin{proposition}[Exact identification of special subvarieties, Zariski-closed sets, and Krull dimension]\label{prop:orbit-bij}
The preimage map $q_\Gamma^{-1}$ induces an order-preserving bijection between subsets of $\cA_g^m(192)$ and orbit-equivalence-saturated subsets of $\cD$, under which:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{(Special subvarieties.)} A subset $S \subseteq \cD$ is a mixed Shimura special subvariety in the sense of~\cite{Alpoge2026} if and only if $S = q_\Gamma^{-1}(\overline{S})$ where $\overline{S} \subseteq \cA_g^m(192)$ is a classical connected mixed Shimura special subvariety: a connected component of a torsion translate $v_0 + B$ ($v_0 \in (\Q^{2g})^m$) of an abelian subscheme $B \subseteq \cA_g^m(192)|_{S_0}$ over a connected pure Shimura subvariety $S_0 \subseteq A_g(192)$.
\item \emph{(Zariski-closed sets, subvarieties, and Krull dimension.)} A subset $W \subseteq \cD$ is closed (respectively, an irreducible subvariety) for the automorphic forms on $(D_{g,m}, \mu_0, \Gamma_{g,m}(192))$ if and only if $W = q_\Gamma^{-1}(\overline{W})$ for an algebraic Zariski-closed subset (respectively, irreducible algebraic subvariety) $\overline{W} \subseteq \cA_g^m(192)$; moreover, its automorphic Krull dimension equals $\dim_{\C}(\overline{W})$.
\end{enumerate}
\end{proposition}

\begin{proof}
\textup{(1)} ($\Rightarrow$) Let $U \subseteq \fg(\Q)$ be a $\Q$-Lie subalgebra containing $D.u = \fg_2(\Q)$ with a point $\mu_1 = \mu(\tau_1, v_1, \zeta_1) \in \cD \cap U_\C$. Because $U$ is $\Q$-rational and $\operatorname{Re}(\mu_1) \in U_\R$ has $\fg_0$-projection $-\frac{1}{2}w$, $\Q$-linearity gives $w \in \pi_0(U)$; subtracting a rational $D.u$-component yields $w - v_0 = \exp(\ad(v_0))(w) \in U$ for some $v_0 \in \fg_1(\Q)$. Then $\widetilde{U} := \exp(\ad(-v_0))(U)$ contains $w$ and $D.u$, splitting by $\ad(w)$-weight as $\widetilde{U} = (\fh \oplus \Q w) \oplus U_1 \oplus D.u$ with $\fh \subseteq \fsp_{2g}(\Q)$ and $U_1 \subseteq \fg_1(\Q)$ an $\fh$-invariant rational subspace. Since $J_1 := J(\tau_1) \in \fh_\R$ satisfies the pure positivity conditions, the Cartan involution $\theta_{J_1} = 1 + 2\ad(J_1)^2$ preserves $\fh_\R$, making $\fh_\R = \fh_{\mathrm{ss},\R} \oplus \mathfrak{z}(\fh)_\R$ reductive~\cite[Proposition~1.59]{Knapp2002}. At every $J \in \cD_{U_0} := \{J \in \cD_{\pure} : J \in \fh_\R\}$, $T_J \cD_{U_0} = \fh_\R \cap \fp_J \subseteq \fh_{\mathrm{ss},\R}$, so each connected component $\cD_{U_0}^+$ is the Hermitian symmetric orbit $H_{\mathrm{ss}}(\R)^+ \cdot J_1$. Letting $H \le \GSp_{2g}$ be the connected $\Q$-algebraic subgroup generated by all $\Aut(\C/\Q)$-conjugates of $h_\tau(\mathbb{S})$ ($J(\tau) \in \cD_{U_0}^+$), $\Q$-rationality of $\fh \oplus \Q w$ gives $\operatorname{Lie}(H) \subseteq \fh \oplus \Q w$ with $H^{\mathrm{der}}(\R)^+ \cdot J_1 = \cD_{U_0}^+$, making $(H, \cD_{U_0}^+)$ a pure Shimura subdatum over $\Q$~\cite{Deligne1982}. By irreducibility of special hulls~\cite{Alpoge2026}, the base projection $S_0 \subseteq A_g(192)$ is a single connected pure Shimura subvariety $q_{\pure}(\cD_{U_0}^+)$. For every $\tau \in \cD_{U_0}^+$, $J(\tau) \in \fh_\R$ stabilizes $U_{1,\R}$, so $B_\tau := U_{1,\R}/(U_{1,\R} \cap \fg_1(\Z)) \subseteq A_\tau^m$ is a complex subtorus descending over the normalization $\widetilde{S}_0 \to S_0$ to a closed abelian subscheme whose image in $\cA_g^m(192)|_{S_0}$ has irreducible closure $B$. Every $\mu(\tau, v, \zeta) \in \cD \cap U_\C$ has $J(\tau) \in \cD_{U_0}$ and $v \in v_0 + U_{1,\R}$, giving $S = q_\Gamma^{-1}((v_0 + B)^\circ)$.

($\Leftarrow$) Conversely, given $\overline{S} = (v_0 + B)^\circ$ over $S_0 = q_{\pure}(\cD_{\fh}^+)$ with generic Mumford--Tate group $H \le \GSp_{2g}$ ($\operatorname{Lie}(H) = \fh \oplus \Q w$), at a Hodge-generic basepoint $\tau_0 \in \cD_{\fh}^+$ the rational homology $U_1 := H_1(B_{\tau_0}, \Q) \subseteq \fg_1(\Q)$ is a sub-Hodge structure, hence $H$-invariant~\cite{Deligne1982} and $\fh$-invariant. Setting $U := \exp(\ad(v_0))(\fh \oplus \Q w \oplus U_1 \oplus D.u)$ yields a $\Q$-Lie subalgebra whose orbit hull is $q_\Gamma^{-1}(\overline{S})$.

\textup{(2)} ($\Rightarrow$) Every automorphic zero locus in~\cite{Alpoge2026} is cut out by finite sums $F_{\mathrm{sum}} = \sum_{\chi \in s} \phi_\chi$ of mixed automorphic forms sharing a common weight $k_F$ and index $\tilde{M} \in \Z_{\ge 0}^m$ (nonnegativity of each $\tilde{M}_a$ follows from Appell--Humbert positivity on the abelian fibers $A_\tau^m$). By Proposition~\ref{prop:voronoi}, each cusp-padded fourth power $h_i^{q_0} F_{\mathrm{sum}}^4$ extends holomorphically to a global section of an algebraic line bundle on $\widetilde{\cY}$, hence has algebraic Zariski-closed zero locus by Serre's GAGA. Because $\{h_i\}$ is basepoint-free on $\HH_g$, $\overline{W} = q_\Gamma(W)$ is algebraic Zariski-closed in $\cA_g^m(192)$.

($\Leftarrow$) By the Baily--Borel projective embedding theorem~\cite[Theorem~10.11]{BailyBorel1966}, a basis of holomorphic Siegel modular forms of a sufficiently large multiple weight $k'_1(g+1)$ on $\Gamma_{\Sp}(192)$ embeds $A_g(192)^* \hookrightarrow \PP^{r_1 - 1}$. Multiplying by the basepoint-free Siegel cusp forms $h_1, \dots, h_r$ of Lemma~\ref{lem:cusp-forms} yields Siegel cusp forms $\theta_1^{\mathrm{BB}}, \dots, \theta_{r'}^{\mathrm{BB}}$ of weight $(k'_1 + k_0)(g+1)$ defining a locally closed algebraic embedding $A_g(192) \hookrightarrow \PP^{r' - 1}$. Combining with $(\iota_4)^m$ gives a locally closed algebraic immersion $\Psi_{192} = \Seg(\theta^{\mathrm{BB}}(\tau), \iota_4(Q_1), \dots, \iota_4(Q_m)) : \cA_g^m(192) \hookrightarrow \PP^{K''}$. Any algebraic Zariski-closed $\overline{W} \subseteq \cA_g^m(192)$ is cut out by homogeneous polynomials in $\Psi_{192}$, whose saturated preimage $W = q_\Gamma^{-1}(\overline{W})$ is cut out by mixed automorphic forms via Theorem~\ref{thm:theta-forms}. Order-preservation of $q_\Gamma^{-1}$ preserves irreducibility and strict chains, giving equality of Krull dimension and $\dim_{\C}(\overline{W})$.
\end{proof}

\section{Effective Uniform Manin--Mumford in All Dimensions}\label{sec:MM}

In this section we prove Theorem~\ref{thm:MM} and Corollary~\ref{cor:MM-curve}. Throughout, $N_4 := 4^g - 1$ and $N_8 := 8^g - 1$, and $\iota_4 : A_\tau \hookrightarrow \PP^{N_4}$ and $\iota_8 : A_\tau \hookrightarrow \PP^{N_8}$ denote the canonical level-$4$ and level-$8$ theta embeddings, which are closed immersions for every PPAV $A_\tau$ ($\tau \in \HH_g$, indecomposable or decomposable) by Lefschetz's theorem~\cite[Theorem~4.5.1]{BL2004}.

\subsection{Universal Chow-cone incidence space and theta addition}\label{subsec:chow-addition}

\begin{lemma}[Explicit dimension-$\le r$ Chow-cone family]\label{lem:chow}
Let $N_0 \ge 1$, $1 \le r \le N_0 - 1$, and $d \ge 1$. Let $\PP^{M_{\Ch}}$ be the projective space of nonzero multi-homogeneous polynomials $F(u^{(0)}, \dots, u^{(r)})$ of multidegree $(d, \dots, d)$ in $r+1$ vectors $u^{(j)} \in \C^{N_0 + 1}$, where
\[
M_{\Ch} = M_{\Ch}(N_0, r, d) := \binom{N_0 + d}{d}^{r+1} - 1.
\]
Define $\cI_{N_0, r, d} \subset \PP^{M_{\Ch}} \times \PP^{N_0}$ by the vanishing of all coefficients (in formal skew-symmetric matrices $S_0, \dots, S_r \in \Skew_{N_0 + 1}$) of $F(S_0 x, \dots, S_r x) \equiv 0$, and set $Z(F) := \{x \in \PP^{N_0} : (F, x) \in \cI_{N_0, r, d}\}$. Then:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\cI_{N_0, r, d}$ is cut out over $\Z$ by bihomogeneous polynomials of bidegree $(1, (r+1)d)$ in $(F, x)$;
\item for every $F \in \PP^{M_{\Ch}}$, $\dim Z(F) \le r$;
\item for every irreducible closed subvariety $X \subset \PP^{N_0}$ of dimension $r$ and exact degree $d$, its Chow form $F_X \in \PP^{M_{\Ch}}$ satisfies $Z(F_X) = X$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)} Expanding $F(S_0 x, \dots, S_r x)$ in the upper-triangular entries of $S_0, \dots, S_r$ yields integer polynomials linear in $F$ and homogeneous of degree $(r+1)d$ in $x$.
\textup{(2)} For any $x \in \C^{N_0 + 1} \setminus \{0\}$ (say $x_k \neq 0$), $\{S x : S \in \Skew_{N_0 + 1}(\C)\} = x^\perp$ (taking $S = x_k^{-1}(u e_k^T - e_k u^T)$ for $u \in x^\perp$). Hence $x \in Z(F) \iff F(u^{(0)}, \dots, u^{(r)}) = 0$ for all $u^{(j)} \in x^\perp$. If $Z(F)$ had a component $Y$ of dimension $\ge r + 1$, the Projective Dimension Theorem would force $Y$ to meet $\bigcap_{j=0}^r \{(u^{(j)})^T y = 0\}$ for every tuple $u^{(0)}, \dots, u^{(r)}$, yielding $F \equiv 0$, contradiction.
\textup{(3)} By definition of the Chow form, $F_X(u^{(0)}, \dots, u^{(r)}) = 0$ iff $X$ meets $\bigcap_{j=0}^r \{(u^{(j)})^T y = 0\}$. Hence $X \subseteq Z(F_X)$, while for $x \notin X$ a generic codimension-$(r+1)$ linear subspace through $x$ misses $X$, giving $x \notin Z(F_X)$.
\end{proof}

\begin{lemma}[Exact level-$4$/level-$8$ theta addition and genus-$g$ Riemann--Frobenius duplication]\label{lem:theta-add}
Let $g \ge 1$, $\tau \in \HH_g$, and $u, v, z \in \C^g$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{(Level-$4$/level-$8$ addition without $2$-torsion ambiguity.)} For all $a, b \in \{0, \frac{1}{4}, \frac{2}{4}, \frac{3}{4}\}^g$,
\begin{equation}\label{eq:theta-add}
\theta_a(\tau, u+v)\, \theta_b(\tau, u-v)
= \sum_{\varepsilon \in \{0,1\}^g} \tilde{\theta}_{\frac{\varepsilon + a + b}{2}}(\tau, u)\, \tilde{\theta}_{\frac{\varepsilon + a - b}{2}}(\tau, v),
\end{equation}
where subscripts on the right are reduced modulo $\Z^g$ into $\{0, \frac{1}{8}, \dots, \frac{7}{8}\}^g$. Consequently, for any fixed $(\tau, u, v)$, the points $\iota_4(u) \in \PP^{N_4}$ and $(\iota_4(u+v), \iota_4(u-v)) \in \PP^{N_4} \times \PP^{N_4}$ are uniquely determined by $(\iota_8(0), \iota_8(u), \iota_8(v))$ via the explicit rank-$1$ cross-ratio equations
\begin{align}
x_a x_b\, S_{a', b'}(\iota_8(u), \iota_8(0)) - x_{a'} x_{b'}\, S_{a, b}(\iota_8(u), \iota_8(0)) &= 0, \label{eq:theta-pin-u} \\
x_a^+ w_b^-\, R_{a', b'}(\iota_8(u), \iota_8(v)) - x_{a'}^+ w_{b'}^-\, R_{a, b}(\iota_8(u), \iota_8(v)) &= 0, \label{eq:theta-pin-uv}
\end{align}
where $R_{a,b}(z, y) := \sum_{\varepsilon \in \{0,1\}^g} z_{\frac{\varepsilon+a+b}{2}} y_{\frac{\varepsilon+a-b}{2}}$ and $S_{a,b}(z, z_0) := R_{a,b}(z, z_0)$.
\item \emph{(Genus-$g$ double Riemann--Frobenius duplication.)} For every half-integer characteristic $\eta = \begin{bmatrix} \alpha \\ \beta \end{bmatrix} \in \{0, \frac{1}{2}\}^{2g}$ and all $c, c' \in \{0, \frac{1}{2}\}^g$,
\begin{align}
\vartheta\!\begin{bmatrix} \alpha \\ \beta \end{bmatrix}\!(z, \tau)^2
&= \sum_{\varepsilon \in \{0,1\}^g} (-1)^{2(\varepsilon + 2\alpha)\cdot \beta}\,
   \vartheta\!\begin{bmatrix} \frac{\varepsilon}{2} \\ 0 \end{bmatrix}\!(0, 2\tau)\,
   \vartheta\!\begin{bmatrix} \frac{\varepsilon}{2} + \alpha \\ 0 \end{bmatrix}\!(2z, 2\tau), \label{eq:RF-dup1} \\
\vartheta\!\begin{bmatrix} c \\ 0 \end{bmatrix}\!(2z, 2\tau)\,
\vartheta\!\begin{bmatrix} c' \\ 0 \end{bmatrix}\!(2z, 2\tau)
&= \sum_{\delta \in \{0,1\}^g} \theta_{\frac{\delta + c + c'}{2}}(\tau, z)\, \theta_{\frac{\delta + c - c'}{2}}(\tau, 0), \label{eq:RF-dup2}
\end{align}
with subscripts on the right of~\eqref{eq:RF-dup2} reduced modulo $\Z^g$ into $\{0, \frac{1}{4}, \frac{2}{4}, \frac{3}{4}\}^g$. In particular, for any two half-integer characteristics $\eta_1, \eta_2 \in \{0, \frac{1}{2}\}^{2g}$, the product $\vartheta[\eta_1](z, \tau)^2 \vartheta[\eta_2](z, \tau)^2$ is an explicit $\Z$-linear combination of monomials of bidegree $(3, 1)$ in $(\iota_4(0), \iota_4(z))$, and its $z = 0$ specialization $\vartheta[\eta_1](0, \tau)^2 \vartheta[\eta_2](0, \tau)^2$ has bidegree $(4, 0)$ in $\iota_4(0)$.
\end{enumerate}
\end{lemma}

\begin{proof}
All three identities~\eqref{eq:theta-add}, \eqref{eq:RF-dup1}, and~\eqref{eq:RF-dup2} follow from the same parallelogram re-indexing of the double sum over $(n, k) \in \Z^g \times \Z^g$ via the bijection $(n, k) \mapsto (p, q, \varepsilon) \in \Z^g \times \Z^g \times \{0,1\}^g$ with $n + k = 2p + \varepsilon$ and $n - k = 2q + \varepsilon$. For~\eqref{eq:theta-add}, $(n+a)^T \tau (n+a) + (k+b)^T \tau (k+b)$ splits into $2(p + \frac{\varepsilon+a+b}{2})^T \tau (p + \frac{\varepsilon+a+b}{2}) + 2(q + \frac{\varepsilon+a-b}{2})^T \tau (q + \frac{\varepsilon+a-b}{2})$, giving~\eqref{eq:theta-add}; because $4\Theta$ is basepoint-free, $(R_{a,b})$ and $(S_{a,b})$ are nonzero rank-$1$ matrices $(\theta_a(u+v)\theta_b(u-v))$ and $(\theta_a(u)\theta_b(u))$, so~\eqref{eq:theta-pin-u}--\eqref{eq:theta-pin-uv} pin $\iota_4(u)$ and $(\iota_4(u+v), \iota_4(u-v))$ uniquely in projective space. For~\eqref{eq:RF-dup1}, setting $\eta_1 = \eta_2 = \begin{bmatrix}\alpha \\ \beta\end{bmatrix}$ yields the linear phase $2\pi i (n+k+2\alpha)\cdot \beta = 2\pi i(2p)\cdot \beta + 2\pi i(\varepsilon + 2\alpha)\cdot \beta \equiv \pi i \cdot 2(\varepsilon + 2\alpha)\cdot \beta \pmod{2\pi i}$ since $2\beta \in \Z^g$; applying~\eqref{eq:RF-dup1} to both factors of $\vartheta[\eta_1](z,\tau)^2 \vartheta[\eta_2](z,\tau)^2$ and then applying~\eqref{eq:RF-dup2} to the $(2z, 2\tau)$ product (bidegree $(1,1)$) and its $z = 0$ specialization to the $(0, 2\tau)$ product (bidegree $(2,0)$) yields exact bidegree $(3,1)$ in $(\iota_4(0), \iota_4(z))$.
\end{proof}

\subsection{Universal difference-incidence variety and non-containment}\label{subsec:Um}

\begin{lemma}[Closedness and bounded-weight cutout of $U_m$]\label{lem:Um-cutout}
Fix $g \ge 2$, $1 \le r \le g - 1$, $d \ge 1$, and $m \ge 2$. Let $M_{\Ch} := M_{\Ch}(N_4, r, d)$ and $\Gamma := \Gamma_{g, m-1}(192)$ on $\cA_g^{m-1}(192) \to A_g(192)$. Define
\begin{multline*}
U_m = U_m(g,r,d) := \Big\{(A_\tau, Q_1, \dots, Q_{m-1}) \in \cA_g^{m-1}(192) \;\Big|\; \exists F \in \PP^{M_{\Ch}},\, \exists P_1 \in A_\tau \\
\text{such that } \iota_4(P_1), \iota_4(P_1 + Q_1), \dots, \iota_4(P_1 + Q_{m-1}) \in Z(F)\Big\}.
\end{multline*}
Then:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $U_m$ is Zariski-closed in $\cA_g^{m-1}(192)$, $\Gamma_{\Sp}(4,8)$-invariant, and satisfies $\dim U_m \le \frac{g(g+1)}{2} + M_{\Ch}(N_4, r, d) + rm$.
\item $U_m$ is cut out on $(D_{g, m-1}, \mu_0, \Gamma_{g, m-1}(192))$ by mixed automorphic forms of weight and character height at most
\begin{equation}\label{eq:delta-Um}
\delta(g, r, d, m) := R_{\pure}(g) + 16\binom{(L + 1) D_2^L + L}{L} + 1,
\end{equation}
where $L := (M_{\Ch} + 1)\cdot 8^g \cdot 4^{g(2m-1)} - 1$ and $D_2 := \max(3, (r+1)d + 1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)} The incidence locus $V_m \subset \cA_g^m(192) \times \PP^{M_{\Ch}}$ of tuples $(A_\tau, P_1, \dots, P_m, F)$ with $\iota_4(P_j) \in Z(F)$ is closed, and the difference projection $\Delta_m : (A_\tau, P_1, \dots, P_m, F) \mapsto (A_\tau, P_2 - P_1, \dots, P_m - P_1)$ is proper, so $U_m = \Delta_m(V_m)$ is Zariski-closed. Since $\iota_4(A_\tau) \subset \PP^{N_4}$ depends only on the $\Gamma_{\Sp}(4,8)$-orbit of $\tau$, $U_m$ is $\Gamma_{\Sp}(4,8)$-invariant. By Lemma~\ref{lem:chow}\textup{(2)} and injectivity of $\iota_4$, $\dim U_m \le \dim V_m \le \frac{g(g+1)}{2} + M_{\Ch} + rm$.

\textup{(2)} For $\mu = (A_\tau, Q_1, \dots, Q_{m-1})$, set $\mathbf{y}(\mu) := (\iota_8(0), \iota_8(Q_1), \dots, \iota_8(Q_{m-1})) \in (\PP^{N_8})^m$. By Mumford's quadratic theta-relation theorem~\cite[\S3, pp.~334--335]{Mumford1966}, \cite[Theorem~1]{Mumford1970}, \cite[Theorem~1]{Kempf1989}, \cite[Theorem~7.3.3, Corollary~7.4.3]{BL2004} (holding for every complex PPAV $A_\tau$, including decomposable PPAVs), for both $n = 4$ and $n = 8$ the image $\iota_n(A_\tau) \subset \PP^{n^g - 1}$ is scheme-theoretically cut out by explicit Riemann quadrics $q_\nu^{(n)}(\iota_n(0); z) = 0$ of bidegree $(2,2)$ over $\Z$. On $\cF := \PP^{M_{\Ch}} \times \PP^{N_8} \times (\PP^{N_4})^m \times (\PP^{N_4})^{m-1}$ with coordinates $(F, z_1, x^{(1)}, \dots, x^{(m)}, w^{(1)}, \dots, w^{(m-1)})$, impose:
\begin{itemize}[leftmargin=1.8em]
\item $q_\nu^{(8)}(\iota_8(0); z_1) = 0$ (forcing $z_1 = \iota_8(P_1)$ for a unique $P_1 \in A_\tau$);
\item \eqref{eq:theta-pin-u} pinning $x^{(1)} = \iota_4(P_1)$ and~\eqref{eq:theta-pin-uv} pinning $x^{(j+1)} = \iota_4(P_1 + Q_j)$, $w^{(j)} = \iota_4(P_1 - Q_j)$;
\item Lemma~\ref{lem:chow}\textup{(1)} equations $F(S_0 x^{(j)}, \dots, S_r x^{(j)}) \equiv 0$ ($1 \le j \le m$).
\end{itemize}
By Lemma~\ref{lem:theta-add}\textup{(1)}, $\mu \in U_m$ iff the fiber $(\widetilde{\cV}_m)_{\mathbf{y}(\mu)} \subset \cF$ is nonempty. Under the Segre embedding $\Seg : \cF \hookrightarrow \PP^L$ (cut out by $2 \times 2$ quadrics of degree $2 \le D_2$), each defining equation of $(\widetilde{\cV}_m)_{\mathbf{y}}$ has factor multidegree $(e_1, \dots, e_{2m+1})$ with $\max_t e_t \le D_2 := \max(3, (r+1)d+1)$ and total degree at most $2$ in $\mathbf{y}$. Multiplying each equation by all complementary monomials of degree $D_2 - e_t$ in each factor lifts them to homogeneous polynomials $g_1(\mathbf{y}; \mathbf{u}), \dots, g_s(\mathbf{y}; \mathbf{u})$ of exact degree $D_2$ in the Segre coordinates $\mathbf{u} = (u_0, \dots, u_L)$ and total degree at most $2$ in $\mathbf{y}$, cutting out $\Seg((\widetilde{\cV}_m)_{\mathbf{y}}) \subset \PP^L$ set-theoretically identically.

Set $E := (L + 1) D_2^L$. By Koll\'ar's Effective Nullstellensatz~\cite[Theorem~1.5]{Kollar1988} (valid since $D_2 \ge 3$), $\Seg((\widetilde{\cV}_m)_{\mathbf{y}}) = \emptyset$ implies $u_k^{D_2^L} \in (g_1, \dots, g_s)$ on each affine chart $u_k = 1$, whence $\C[\mathbf{u}]_E \subseteq (g_1, \dots, g_s)$ by pigeonhole. Thus $\mu \in U_m$ iff every $R_{\Syl} \times R_{\Syl}$ minor $P_\beta(\mathbf{y})$ of the Sylvester linear map $\bigoplus_i \C[\mathbf{u}]_{E - \deg_{\mathbf{u}} g_i} \to \C[\mathbf{u}]_E$ vanishes, where $R_{\Syl} := \binom{E + L}{L}$. Because each column of the Sylvester matrix has a fixed homogeneous degree in each block of $\mathbf{y}$, each $P_\beta(\mathbf{y})$ is a multi-homogeneous integer polynomial in the level-$8$ theta functions $\mathbf{y}(\mu)$ of total degree at most $2 R_{\Syl}$. Applying Theorem~\ref{thm:theta-forms} yields~\eqref{eq:delta-Um}.
\end{proof}

Now fix a PPAV $A_\tau$ ($\tau \in \HH_g$) and an irreducible subvariety $X \subset A_\tau$ of dimension $r$ ($1 \le r \le g-1$) and exact $4\Theta$-degree $d$ such that $X - X$ generates $A_\tau$. Set
\begin{equation}\label{eq:m-choice}
m = m(g, r, d) := \left\lfloor \frac{\frac{g(g+1)}{2} + M_{\Ch}(N_4, r, d) + g}{g - r} \right\rfloor + 1,
\end{equation}
so $(m-1)g > \frac{g(g+1)}{2} + M_{\Ch}(N_4, r, d) + rm \ge \dim U_m$. Let $F_X := \delta_X(X^m) \subset A_\tau^{m-1} \subset \cA_g^{m-1}(192)$ where $\delta_X(P_1, \dots, P_m) = (P_2 - P_1, \dots, P_m - P_1)$ (so $F_X \subseteq U_m$ via $F = F_X$), and let $S_0 := \SpecLocus([A_\tau]) \subseteq A_g(192)$.

\begin{lemma}[Non-containment of $F_X$ in low-defect optimal subvarieties]\label{lem:non-contain}
For every torsion point $x \in F_X \cap (A_\tau^{m-1})_{\tors}$, there exists an optimal subvariety $W \in \Opt(U_m)$ containing $x$ with $\defect(W) \le \dim S_0$. Moreover, no irreducible closed subvariety $W \subseteq U_m$ with $\defect(W) \le \dim S_0$ can contain $F_X$.
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:orbit-bij}, the smallest special subvariety containing $x$ is a torsion multisection over $S_0$, so $\defect(\{x\}) = \dim S_0$. Choosing an irreducible $W \subseteq U_m$ containing $x$ of minimal defect and maximal dimension among those of minimal defect yields $W \in \Opt(U_m)$ with $\defect(W) \le \dim S_0$.

If $F_X \subseteq W$, let $S_W \subseteq \cA_g^{m-1}(192)$ be the smallest special subvariety containing $W$. Then $\pi(S_W) \supseteq S_0$, and the fiber of $S_W$ over $[A_\tau]$ is a finite union of torsion translates of an abelian subvariety $B \subseteq A_\tau^{m-1}$ containing the irreducible variety $F_X$. Since $0 = \delta_X(P, \dots, P) \in F_X$, we have $F_X \subseteq B$. Fixing $P_1 \in X$ and varying one coordinate $P_{j+1} \in X$ with all others equal to $P_1$ places $\{0\}^{j-1} \times (X - P_1) \times \{0\}^{m-1-j} \subseteq B$ for every $j = 1, \dots, m - 1$. Since $X - P_1$ generates $A_\tau$, we obtain $B = A_\tau^{m-1}$ and $\dim S_W \ge \dim S_0 + (m-1)g$, giving $\defect(W) = \dim S_W - \dim W \ge \dim S_0 + (m-1)g - \dim U_m > \dim S_0$, contradiction.
\end{proof}

\subsection{Nef-cone component degree bound and fiber hypersurface extraction}\label{subsec:nef-deg}

Applying Alp\"oge's effective optimal-subvariety bound~\cite{Alpoge2026} to $U_m \subset \cA_g^{m-1}(192)$ via Proposition~\ref{prop:domain-gamma}\textup{(3)} and Lemma~\ref{lem:Um-cutout}\textup{(2)}, set
\[
B_0 = B_0(g, r, d) := \ack\!\big(26,\, \delta(g, r, d, m) + s(g, m-1) + 1\big).
\]
Then $|\Opt(U_m)| \le B_0$, and every $W \in \Opt(U_m)$ is an irreducible component of a closed locus $Z \subseteq \cA_g^{m-1}(192)$ cut out by mixed automorphic forms of weight and character height at most $B_0$.

\begin{lemma}[Nef-cone component degree bound and proper fiber hypersurface extraction]\label{lem:nef-deg}
Consider the canonical Segre-theta finite covering morphism
\begin{align*}
\Phi : \cA_g^{m-1}(192) &\longrightarrow \PP^{N_4} \times (\PP^{N_4})^{m-1} \hookrightarrow \PP^{K'}, \\
(A_\tau, Q_1, \dots, Q_{m-1}) &\longmapsto \Seg\!\big(\iota_4(0), \iota_4(Q_1), \dots, \iota_4(Q_{m-1})\big),
\end{align*}
where $K' := 4^{gm} - 1$, $d_0 := \frac{g(g+1)}{2}$, and $d_Y := \dim \cA_g^{m-1}(192) = d_0 + (m-1)g$. With $q_0 := \lceil 192 g m B_0 \cdot 4^{2g^2} \rceil$, set
\[
C_1 := \max\!\Big(2\big(q_0 R_{\pure}(g)(g+1) + 4 B_0(g+m)\big),\; 2 B_0 + 1\Big) + 1,
\]
\begin{equation}\label{eq:Dproj}
D_{\proj}(g, r, d) := C_1^{d_Y} \cdot 2^{(m-1)(N_4 - g)} \binom{d_0 + (m-1)N_4}{d_0, N_4, \dots, N_4} \cdot 192^{2g^2 + g} \cdot d_0! \cdot (g!)^g.
\end{equation}
Then for every irreducible component $W$ of any closed locus $Z \subseteq \cA_g^{m-1}(192)$ cut out by automorphic forms of weight and character height at most $B_0$:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\deg_{\PP^{K'}}\!\big(\overline{\Phi(W)}\big) \le D_{\proj}(g, r, d)$.
\item Whenever $W \subseteq U_m$ satisfies $\defect(W) \le \dim S_0$, we have $\Phi(F_X) \not\subseteq \overline{\Phi(W)}$, and $\delta_X^{-1}(W) \subsetneq X^m$ is contained in a proper closed hypersurface $H_W \subsetneq X^m$ cut out by a nonzero multi-homogeneous polynomial $P_W$ in $(\iota_4(P_1), \dots, \iota_4(P_m)) \in (\PP^{N_4})^m$ of degree at most $D_1(g, r, d) := 2(m-1) D_{\proj}(g, r, d)$ in each factor $X \subset \PP^{N_4}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)} On the smooth projective toroidal resolution $\widetilde{\cY}$ of Section~\ref{subsec:voronoi} (with $r = m - 1$), $\Phi$ extends to a morphism $\widetilde{\Phi} : \widetilde{\cY} \to \PP^{K'}$ with nef pullback $\overline{\cL}_\Phi := \widetilde{\Phi}^* \cO_{\PP^{K'}}(1) = \pi^*(\overline{\omega}_{\Hodge}^{\otimes 1/2}) \otimes \bigotimes_{a=1}^{m-1} p_a^* \overline{\cL}_{4\Theta}$. Each defining function $F$ of $Z$ is given by a finite sum $F_{\mathrm{sum}}(\tau, Q) = \sum_{\chi \in s} \phi_\chi(\tau, Q)$ sharing weight $k_F(g+m)$ ($k_F \le B_0$) and common nonnegative integer index vector $\tilde{M} \in \Z_{\ge 0}^{m-1}$ ($\tilde{M}_a \le B_0$; nonnegativity follows from Appell--Humbert positivity on fibers $A_\tau^{m-1}$). By Proposition~\ref{prop:voronoi}, each cusp-padded fourth power $\widetilde{F}_i = h_i^{q_0} F_{\mathrm{sum}}^4$ extends holomorphically across every boundary divisor of $\widetilde{\cY}$ as a global section of $\overline{\cL}_F := \pi^* \overline{\omega}_{\Hodge}^{\otimes (q_0 w_0 + 4 k_F(g+m) - \sum_a \tilde{M}_a)} \otimes \bigotimes_{a=1}^{m-1} p_a^* \overline{\cL}_{4\Theta}^{\otimes (2\tilde{M}_a)}$.

By our choice of $C_1$, $C_1 c_1(\overline{\cL}_\Phi) - c_1(\overline{\cL}_F)$ is a nonnegative linear combination of the nef classes $\pi^* c_1(\overline{\omega}_{\Hodge})$ and $p_a^* c_1(\overline{\cL}_{4\Theta})$, hence nef on $\widetilde{\cY}$. Constructing an irreducible chain $\cY = Y_0 \supsetneq Y_1 \supsetneq \dots \supsetneq Y_c = W$ ($c \le d_Y$) where at each step we pick $F_j$ with $F_{j,\mathrm{sum}}|_{Y_{j-1}} \not\equiv 0$ and $i_j$ with $h_{i_j}|_{Y_{j-1}} \not\equiv 0$ (Lemma~\ref{lem:cusp-forms}\textup{(2)}), intersecting against $c_1(\overline{\cL}_\Phi)$ gives $\int_{\widetilde{W}} c_1(\overline{\cL}_\Phi)^{\dim W} \le C_1^{d_Y} \int_{\widetilde{\cY}} c_1(\overline{\cL}_\Phi)^{d_Y}$.

Now $\Phi$ factors through the finite covering $\cA_g^{m-1}(192) \to \cA_g^{m-1}(4,8)$ of degree $d_{\cov} = [\overline{\Gamma}_{\Sp}(4,8) : \overline{\Gamma}_{\Sp}(192)]$ followed by the locally closed immersion $\iota_4(0) \times (\iota_4)^{m-1} : \cA_g^{m-1}(4,8) \hookrightarrow \PP^{N_4} \times (\PP^{N_4})^{m-1} \hookrightarrow \PP^{K'}$~\cite[Ch.~V, Theorem~5]{Igusa1972}, \cite[\S6, pp.~82--83]{Mumford1967}. By Lemma~\ref{lem:HM-vol}, $\deg_{\PP^{N_4}}(\overline{\iota_4(A_g(4,8))}) = 2^{-d_0}[\PSp_{2g}(\Z) : \overline{\Gamma}_{\Sp}(4,8)] V_{\HM}(g)$ with $V_{\HM}(g) \le d_0! (g!)^g$. In $\PP^{K'}$, the Segre product $V_{\mathrm{base}} := \overline{\iota_4(A_g(4,8))} \times (\PP^{N_4})^{m-1}$ has degree $\binom{d_0 + (m-1)N_4}{d_0, N_4, \dots, N_4} \deg_{\PP^{N_4}}(\overline{\iota_4(A_g(4,8))})$. Inside $V_{\mathrm{base}}$, $\overline{\Phi(\cA_g^{m-1}(192))}$ has codimension $(m-1)(N_4 - g)$ and is set-theoretically cut out over $A_g(4,8)$ by Mumford's bidegree-$(2,2)$ Riemann quadrics $q_\nu^{(4)}(\iota_4(0); \iota_4(Q_a)) = 0$ ($a = 1, \dots, m-1$), which lift via complementary degree-$2$ monomials to degree-$2$ Segre quadrics on $\PP^{K'}$. Refined B\'ezout~\cite[Example~8.4.6]{Fulton1998} gives $\deg_{\PP^{K'}}(\overline{\Phi(\cA_g^{m-1}(192))}) \le 2^{(m-1)(N_4 - g)} \deg_{\PP^{K'}}(V_{\mathrm{base}})$, and multiplying by $d_{\cov}$ (with $d_{\cov}[\PSp_{2g}(\Z) : \overline{\Gamma}_{\Sp}(4,8)] \le 192^{2g^2 + g}$) proves~\eqref{eq:Dproj}.

\textup{(2)} If $\Phi(F_X) \subseteq \overline{\Phi(W)}$, then since $\Phi$ is a finite Galois cover with deck group $\overline{\Gamma}_{\Sp}(4,8)/\overline{\Gamma}_{\Sp}(192)$ and $F_X$ is irreducible, $F_X \subseteq \gamma \cdot W$ for some $\gamma \in \Gamma_{\Sp}(4,8)$, contradicting Lemma~\ref{lem:non-contain} (as $U_m$ is $\Gamma_{\Sp}(4,8)$-invariant by Lemma~\ref{lem:Um-cutout}\textup{(1)} and $\defect(\gamma \cdot W) = \defect(W) \le \dim S_0$). Thus there exists $p \in \Phi(F_X) \setminus Y$, where $Y := \overline{\Phi(W)}$ has dimension $e$ and degree $D_W \le D_{\proj}$. If $e = K' - 1$, $Y$ is itself a hypersurface of degree $D_W$; if $e \le K' - 2$, projecting from a generic $(K' - e - 2)$-plane $\Lambda$ disjoint from the join cone $C_p(Y)$ maps $Y$ onto an irreducible hypersurface in $\PP^{e+1}$ of degree at most $D_W$ not containing $\pi_\Lambda(p)$, whose pullback yields a homogeneous polynomial $\widetilde{P}$ on $\PP^{K'}$ of degree at most $D_{\proj}$ vanishing on $Y$ with $\widetilde{P}(p) \neq 0$.

Specializing the base block to $\iota_4(0)$ yields a nonzero multi-homogeneous polynomial $\bar{P}$ in the $(m-1)$-tuple $(\iota_4(Q_1), \dots, \iota_4(Q_{m-1}))$ of degree at most $D_{\proj}$ in each factor, vanishing on $W \cap F_X$ and not identically on $F_X$. By Lange--Ruppert~\cite[p.~604]{LR1985}, $4\Theta$ admits a basepoint-free complete system of biquadratic subtraction laws $s(\iota_4(u), \iota_4(v))$ of bidegree $(2,2)$ representing $\iota_4(u - v)$. Picking one law $s$ nonvanishing on a dense open subset $U_s \subseteq X \times X$, irreducibility of $X^m$ guarantees that
\[
P_W\big(\iota_4(P_1), \dots, \iota_4(P_m)\big) := \bar{P}\big(s(\iota_4(P_2), \iota_4(P_1)), \dots, s(\iota_4(P_m), \iota_4(P_1))\big)
\]
does not vanish identically on $X^m$, vanishes on $\delta_X^{-1}(W)$, and has degree at most $2 D_{\proj}$ in $\iota_4(P_j)$ ($j \ge 2$) and at most $2(m-1) D_{\proj} = D_1(g,r,d)$ in $\iota_4(P_1)$.
\end{proof}

\subsection{Grid-covering lemma, non-PPAV descent, and proof of Theorem~\ref{thm:MM}}\label{subsec:proof-MM}

\begin{lemma}[Factor-$m$-free higher-dimensional grid-covering lemma]\label{lem:grid}
Let $X \subset \PP^{N_0}$ be an irreducible projective variety of dimension $r \ge 1$ and degree at most $d$, and let $H_1, \dots, H_B \subsetneq X^m$ ($m \ge 1$) be proper hypersurfaces cut out by nonzero multi-homogeneous polynomials $P_i$ of degree at most $D_1$ in each factor. If $T \subseteq X(\C)$ satisfies $T^m \subseteq \bigcup_{i=1}^B H_i$, then $T$ is contained in a union of at most $B$ proper hypersurface sections $X \cap \{Q_i = 0\} \subsetneq X$ ($\deg Q_i \le D_1$), and hence in a proper closed subvariety $Y \subsetneq X$ with at most $B D_1 d$ irreducible components, each of dimension at most $r - 1$ and degree at most $D_1 d$.
\end{lemma}

\begin{proof}
Induct on $m \ge 1$ with $B$ fixed. The case $m = 1$ is immediate. For $m \ge 2$, let $Z_i := \{x_1 \in X : P_i(x_1, \cdot) \equiv 0 \text{ on } X^{m-1}\} \subsetneq X$. Picking $(a_2^{(i)}, \dots, a_m^{(i)}) \in X^{m-1}$ where $Q_i(x_1) := P_i(x_1, a_2^{(i)}, \dots, a_m^{(i)}) \not\equiv 0$ on $X$ gives $Z_i \subseteq X \cap \{Q_i = 0\} \subsetneq X$ ($\deg Q_i \le D_1$). If $T \subseteq \bigcup_{i=1}^B Z_i$, we conclude; otherwise pick $t_1 \in T \setminus \bigcup_{i=1}^B Z_i$, so every slice $\{P_i(t_1, \cdot) = 0\} \subsetneq X^{m-1}$ is proper of degree at most $D_1$ in each factor and $T^{m-1}$ lies in their union, closing by induction. Refined B\'ezout~\cite[Proposition~8.4, Example~8.4.6]{Fulton1998} bounds the sum of component degrees of each $X \cap \{Q_i = 0\}$ by $D_1 d$.
\end{proof}

\begin{lemma}[Polarization degree bound, isogeny descent, and self-intersection absorption]\label{lem:non-ppav}
Let $(A, L)$ be any polarized abelian variety of dimension $g \ge 1$ over $\C$, and let $X \subset A$ be an irreducible closed subvariety of dimension $r$ ($1 \le r \le g$) and $\deg_L(X) \le d$ that is not a translate of an abelian subvariety, with $x_0 \in X \cap A_{\tors}$. Set $X_0 := X - x_0$, $A' := \langle X_0 - X_0 \rangle \subseteq A$ ($g' := \dim A'$), and $M_L := (L \otimes [-1]^* L)^{\otimes 2}$ (symmetric, algebraically equivalent to $L^{\otimes 4}$, very ample by Lefschetz, with $c_1(M_L) = 4c_1(L)$ and $\deg_{M_L}(X_0) \le 4^r d$). Then:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $r < g' \le g$, and $L' := M_L|_{A'}$ satisfies $\chi(A', L') = \deg_{M_L}(A')/g'! \le g^g (4^r d)^g$.
\item There is a maximal isotropic subgroup $K \subset K(L')$ of order $|K| = \chi(A', L') \le g^g (4^r d)^g$ such that $B := A'/K$ carries a principal polarization $\Theta_B$ with $\psi^* \Theta_B \equiv L'$ ($\psi : A' \to B$), and $Y_0 := \psi(X_0) \subset B$ is an irreducible generating subvariety of dimension $r$ and $\deg_{4\Theta_B}(Y_0) \le 16^r d$.
\item Letting $\mathcal{K}_{\mathrm{prop}} := \{k \in K : X_0 + k \neq X_0\}$ ($|\mathcal{K}_{\mathrm{prop}}| < |K|$):
\begin{itemize}[leftmargin=1.8em]
\item every point of $(X_0 \setminus \SpecLocus_{A'}(X_0)) \cap A'_{\tors}$ lies either in $\psi^{-1}((Y_0 \setminus \SpecLocus_B(Y_0)) \cap B_{\tors})$ or in $(X_0 \cap (X_0 + k)) \setminus \SpecLocus_{A'}(X_0)$ for some $k \in \mathcal{K}_{\mathrm{prop}}$;
\item every maximal positive-dimensional torsion coset $t + C \subseteq X_0$ either maps onto a maximal positive-dimensional torsion coset of $Y_0$ (at most $|K|$ preimages per maximal coset of $Y_0$) or lies in $X_0 \cap (X_0 + k)$ for some $k \in \mathcal{K}_{\mathrm{prop}}$;
\item each $X_0 \cap (X_0 + k) \subsetneq X_0$ ($k \in \mathcal{K}_{\mathrm{prop}}$) has at most $16^r d^2$ irreducible components, each of dimension at most $r - 1$ and $L$-degree at most $16^r d^2$.
\end{itemize}
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)} Clearly $r < g' \le g$. Set $W_0 := \{0\}$ and inductively, while $W_{i-1} \subsetneq A'$, let $s_i := \dim(W_{i-1} + X_0) - \dim W_{i-1} \in \{1, \dots, r\}$. Intersecting $X_0 \subset \PP^{N_{M_L}}$ with $r - s_i$ generic hyperplanes of $|M_L|$ and taking a dominant irreducible component $Y_i \subset X_0$ yields $\dim Y_i = s_i$, $\deg_{M_L}(Y_i) \le 4^r d$, and $\dim(W_{i-1} + Y_i) = \dim W_{i-1} + s_i$. Stopping at $k \le g'$ gives a generically finite dominant addition morphism $\Sigma_k : Y = Y_1 \times \dots \times Y_k \twoheadrightarrow A'$. On $A^k$, the Hermitian identity $k \sum_i H_{M_L}(v_i) - H_{M_L}(\sum_i v_i) = \sum_{i<j} H_{M_L}(v_i - v_j) \ge 0$ shows $k\sum_i p_i^* c_1(M_L) - \Sigma_k^* c_1(M_L)$ is nef, so
\[
\deg_{M_L}(A') \le \deg(\Sigma_k)\deg_{M_L}(A') = \int_Y (\Sigma_k^* c_1(M_L))^{g'} \le k^{g'} \frac{g'!}{s_1!\cdots s_k!} \prod_{i=1}^k \deg_{M_L}(Y_i) \le g^g \cdot g'! \cdot (4^r d)^g,
\]
giving $\chi(A', L') = \deg_{M_L}(A')/g'! \le g^g (4^r d)^g$.

\textup{(2)} By~\cite[Proposition~4.1.2, Corollary~3.1.5]{BL2004}, any maximal isotropic subgroup $K \subset K(L')$ has $|K| = \chi(A', L')$ and descends $L'$ to a principal polarization $\Theta_B$ on $B = A'/K$, with $\deg_{4\Theta_B}(Y_0) \le \int_{X_0}(4c_1(L'))^r = 4^r \deg_{M_L}(X_0) \le 16^r d$.

\textup{(3)} If $x \in X_0 \cap A'_{\tors}$ satisfies $\psi(x) + D \subseteq Y_0$ ($\dim D > 0$), then $C := (\psi^{-1}(D))^\circ$ satisfies $x + C \subseteq \bigcup_{k \in K}(X_0 + k)$, so irreducibility forces $x + C \subseteq X_0 + k$ for some $k \in K$. If $k \notin \mathcal{K}_{\mathrm{prop}}$ then $x \in \SpecLocus_{A'}(X_0)$; if $k \in \mathcal{K}_{\mathrm{prop}}$ then $x \in X_0 \cap (X_0 + k)$. Identically, any maximal torsion coset $t + C \subseteq X_0$ mapping into a strictly larger torsion coset $\psi(t) + D \subseteq Y_0$ lies in $X_0 \cap (X_0 + k)$ for some $k \in \mathcal{K}_{\mathrm{prop}}$. Refined B\'ezout in $\PP^{N_{M_L}}$ bounds the sum of $M_L$-degrees (hence $L$-degrees) of all components of $X_0 \cap (X_0 + k)$ by $(\deg_{M_L}(X_0))^2 \le 16^r d^2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:MM} and Corollary~\ref{cor:MM-curve}]
We induct on $r \in \{0, 1, \dots, g\}$ with base values $C_{\eff}(g,0,d) := 1$, $M_{\eff}(g,0,d) := 0$, $C_{\eff}(g,g,d) := 0$, and $M_{\eff}(g,g,d) := 1$. For $1 \le r \le g - 1$:

\emph{Step A (Generating PPAV, $L = 4\Theta$, exact degree $d_X \le d$).} Set $T := X \cap A_{\tors}$. By Lemmas~\ref{lem:non-contain} and~\ref{lem:nef-deg}, $T^m \subseteq \bigcup_W H_W \subsetneq X^m$ for at most $B_0(g, r, d_X)$ proper hypersurfaces of factor degree at most $D_1(g, r, d_X)$. By Lemma~\ref{lem:grid}, $T$ is covered by at most $B_0 D_1 d_X$ irreducible subvarieties $Y_\alpha \subsetneq X$ of dimension $s_\alpha \le r - 1$ and $4\Theta$-degree at most $D_1 d_X$. Since $\SpecLocus(Y_\alpha) \subseteq \SpecLocus(X)$, and for every maximal positive-dimensional torsion coset $t + B \subseteq X$ its torsion points $(t + B) \cap A_{\tors} \subseteq T \subseteq \bigcup_\alpha Y_\alpha$ are Zariski-dense in $t + B$ (forcing $t + B \subseteq Y_\alpha$ for a single $\alpha$, where it remains maximal), we obtain
\begin{align*}
C_{\eff}^{\gen}(g, r, d) &:= \max_{1 \le d_X \le d} \Big(B_0(g,r,d_X) D_1(g,r,d_X) d_X \cdot \max_{0 \le s \le r-1} C_{\eff}\!\big(g, s, D_1(g,r,d_X) d_X\big)\Big), \\
M_{\eff}^{\gen}(g, r, d) &:= \max_{1 \le d_X \le d} \Big(B_0(g,r,d_X) D_1(g,r,d_X) d_X \cdot \max_{0 \le s \le r-1} M_{\eff}\!\big(g, s, D_1(g,r,d_X) d_X\big)\Big).
\end{align*}

\emph{Step B (General polarized $(A,L)$).} If $X$ is an abelian translate or $X \cap A_{\tors} = \emptyset$, the bounds hold trivially. Otherwise Lemma~\ref{lem:non-ppav} reduces to Step~A on $Y_0 \subset B$ ($\dim B = g' \in (r, g]$, $\deg_{4\Theta_B}(Y_0) \le 16^r d$) plus the induction hypothesis on the at most $g^g(4^r d)^g \cdot 16^r d^2$ components of $\bigcup_{k \in \mathcal{K}_{\mathrm{prop}}} (X_0 \cap (X_0 + k))$, giving
\begin{align*}
C_{\eff}(g, r, d) &:= g^g(4^r d)^g \max_{r < g' \le g} C_{\eff}^{\gen}(g', r, 16^r d) + g^g(4^r d)^g \cdot 16^r d^2 \max_{0 \le s \le r-1} C_{\eff}(g, s, 16^r d^2), \\
M_{\eff}(g, r, d) &:= \max\!\Big(1,\; g^g(4^r d)^g \max_{r < g' \le g} M_{\eff}^{\gen}(g', r, 16^r d) + g^g(4^r d)^g \cdot 16^r d^2 \max_{0 \le s \le r-1} M_{\eff}(g, s, 16^r d^2)\Big).
\end{align*}

For Corollary~\ref{cor:MM-curve}, if $|T| \ge 2$ pick $P_0 \in T$; then $j_{P_0}(C) \subset \Jac(C)$ is a generating curve in a $g$-dimensional PPAV with $\deg_{4\Theta}(j_{P_0}(C)) = 4g$ by Poincar\'e's formula and $\SpecLocus(j_{P_0}(C)) = \emptyset$ ($g \ge 2$). Step~A at $r = 1$, $d_X = 4g$ yields $|T| \le 4g B_0(g, 1, 4g) D_1(g, 1, 4g) =: c_{\eff}(g)$.
\end{proof}

\section{Effective Higher-Dimensional Bogomolov--Fu--Tschinkel and Kummer Rigidity}\label{sec:BFT}

In this section we prove Theorem~\ref{thm:BFT}, lifting the Bogomolov--Fu--Tschinkel problem~\cite{BFT2018} to Kummer varieties in all dimensions $g \ge 1$. Let $(A_1, \Theta_1)$ and $(A_2, \Theta_2)$ be $g$-dimensional PPAVs over $\C$ ($g \ge 1$) with symmetric theta divisors $\Theta_i$, and write $K_g := 2^g - 1$. Any two symmetric representatives of the same principal polarization differ by translation by $e \in A_i[2]$, for which $t_e^*(2\Theta_i) \cong 2\Theta_i$; hence the line bundle $\cO_{A_i}(2\Theta_i)$ and the Kummer morphism $\pi_i : A_i \to \PP^{K_g}$ depend only on the principal polarization up to $\PGL_{2^g}(\C)$. Writing $(A_i, \Theta_i) \cong \prod_{j=1}^{r_i} (C_{i,j}, \Xi_{i,j})$ for the unique decomposition into indecomposable PPAVs with symmetric factors~\cite[Theorem~4.3.1]{BL2004}, $\pi_i$ is the Segre composition of $\prod_{j=1}^{r_i} \pi_{C_{i,j}}$, a finite Galois cover onto its image of degree $2^{r_i}$ with Galois group $H_{A_i} = \{\pm 1\}^{r_i}$ acting by independent sign changes on the factors $C_{i,j}$~\cite[Theorem~4.8.1]{BL2004}. Recall $Z_\gamma := \{(x_1, x_2) \in A_1 \times A_2 : \gamma(\pi_1(x_1)) = \pi_2(x_2)\}$ and $\Sigma_\gamma := \Pi_\gamma(\SpecLocus(Z_\gamma))$, so $\SpecLocus(Z_\gamma)$ is saturated under the $H_{A_1} \times H_{A_2}$-fibers of $\Pi_\gamma(x_1, x_2) = \pi_2(x_2)$.

\begin{lemma}[Linear-section realization and $4\Theta$-degree bound for $Z_\gamma$]\label{lem:BFT-deg}
On the $2g$-dimensional PPAV $(A_1 \times A_2, \Theta = \pr_1^*\Theta_1 + \pr_2^*\Theta_2)$ under the canonical symmetric level-$4$ embedding $\iota_{4\Theta} : A_1 \times A_2 \hookrightarrow \PP^{4^{2g} - 1}$:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Set-theoretically, $\iota_{4\Theta}(Z_\gamma) = \iota_{4\Theta}(A_1 \times A_2) \cap L_\gamma$ for a linear subspace $L_\gamma \subset \PP^{4^{2g} - 1}$.
\item Every irreducible component $W$ of $Z_\gamma$ has $\dim W \le g$, and $\sum_{W \in \Irr(Z_\gamma)} \deg_{4\Theta}(W) \le \deg_{4\Theta}(A_1 \times A_2) = 4^{2g}(2g)!$.
\end{enumerate}
\end{lemma}

\begin{proof}
Writing $\gamma \circ \pi_1 = [s'_0 : \dots : s'_{K_g}]$ ($s'_i \in H^0(A_1, 2\Theta_1)$) and $\pi_2 = [t_0 : \dots : t_{K_g}]$ ($t_j \in H^0(A_2, 2\Theta_2)$), both linear systems are basepoint-free, so $Z_\gamma$ is cut out by the $2 \times 2$ minors $f_{ij} = s'_i \boxtimes t_j - s'_j \boxtimes t_i \in H^0(A_1 \times A_2, 2\Theta)$. Their tensor squares $f_{ij}^{\otimes 2} \in H^0(A_1 \times A_2, 4\Theta)$ are restrictions of linear forms on $\PP^{4^{2g}-1}$, giving~\textup{(1)}. Since $\pr_1|_{Z_\gamma}$ has fibers of size at most $\deg(\pi_2) \le 2^g$, $\dim W \le g$. Iterated hyperplane B\'ezout in $\PP^{4^{2g}-1}$~\cite[Proposition~8.4, Example~8.4.6]{Fulton1998} yields $\sum_{W \in \Irr(Z_\gamma)} \deg_{4\Theta}(W) \le \int_{A_1 \times A_2} (4\Theta_1 + 4\Theta_2)^{2g} = 4^{2g}(2g)!$.
\end{proof}

\begin{proposition}[Exact Kummer rigidity classification of $\SpecLocus(Z_\gamma)$]\label{prop:kummer-rigidity}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{(General classification, $1 \le \dim B \le g$.)} A positive-dimensional abelian translate $(a_1, a_2) + B \subset A_1 \times A_2$ lies in $Z_\gamma$ if and only if there exist positive-dimensional abelian subvarieties $B_1 \subseteq A_1$, $B_2 \subseteq A_2$ and a polarized isomorphism $\psi : (B_1, \Theta_1|_{B_1}) \xrightarrow{\sim} (B_2, \Theta_2|_{B_2})$ (meaning $\psi^*(\Theta_2|_{B_2}) = \Theta_1|_{B_1}$ in $\NS(B_1)$) such that $B = \Graph(\psi)$ and $\gamma(\pi_1(a_1 + x)) = \pi_2(a_2 + \psi(x))$ for all $x \in B_1$.
\item \emph{(Full-dimensional rigidity, $\dim B = g$.)} If $\dim B = g$ (in particular whenever $A_1$ or $A_2$ is simple, including all $g = 1$), then $\psi : (A_1, \Theta_1) \xrightarrow{\sim} (A_2, \Theta_2)$ is a PPAV isomorphism and $t_0 := a_2 - \psi(a_1) \in A_2[2]$, so $\gamma \circ \pi_1 = \pi_2 \circ t_{t_0} \circ \psi$.
\item \emph{(Indecomposable proper-subvariety parity, $1 \le \dim B < g$.)} If $A_1, A_2$ are indecomposable of dimension $g \ge 2$ and $1 \le \dim B_1 < g$, then $2a_1 \in B_1 \iff 2a_2 \in B_2$ (degree-$2$ Kummer maps onto images, with $\psi(2a_1) = 2a_2$), whereas when $2a_1 \notin B_1$ and $2a_2 \notin B_2$ both restrictions $\pi_i|_{a_i + B_i}$ are closed embeddings.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $(a_1, a_2) + B \subset Z_\gamma$ with $\dim B \ge 1$, projections $p_i : B \to B_i \subseteq A_i$, and $f_i := \pi_i \circ t_{a_i} \circ p_i : B \to \PP^{K_g}$ ($\gamma \circ f_1 = f_2$). Finiteness of $\pi_1, \pi_2$ forces $p_1, p_2$ to be isogenies, and pulling back $\cO(1)$ gives $2p_1^*(\Theta_1|_{B_1}) = 2p_2^*(\Theta_2|_{B_2})$ in torsion-free $\NS(B)$, hence $p_1^*(\Theta_1|_{B_1}) = p_2^*(\Theta_2|_{B_2})$.

For the translation stabilizer $T(f_1) := \{\tau \in B : f_1(b + \tau) = f_1(b)\ \forall b \in B\}$, clearly $\ker(p_1) \subseteq T(f_1)$. Conversely, let $\tau \in T(f_1)$ and $u := p_1(\tau) \in B_1$. Because $\Theta_1$ is symmetric, $\pi_1$ is the Segre product of $\pi_{C_{1,j}}$ with fibers $\{y, -y\}$ on each indecomposable factor $C_{1,j}$, so $a_{1,j} + x_j + u_j \in \{a_{1,j} + x_j, -(a_{1,j} + x_j)\}$ for all $x \in B_1$. If $\pr_j(B_1) = \{0\}$ then $u_j = 0$; if $\dim \pr_j(B_1) \ge 1$, the irreducible variety $B_1$ is covered by $\{u_j = 0\}$ and the proper closed subset $\{2x_j = -2a_{1,j} - u_j\}$, forcing $u_j = 0$. Hence $u = 0$ and $T(f_1) = \ker(p_1)$. Bijectivity of $\gamma$ yields $\ker(p_1) = T(f_1) = T(f_2) = \ker(p_2)$, while $B \subseteq A_1 \times A_2$ gives $\ker(p_1) \cap \ker(p_2) = \{0\}$. Thus $p_1, p_2$ are isomorphisms and $\psi := p_2 \circ p_1^{-1}$ proves~\textup{(1)}.

For~\textup{(2)}, $\dim B = g$ forces $B_i = A_i$; substituting $y = \psi(x)$ into $\gamma(\pi_1(-x)) = \gamma(\pi_1(x))$ gives $\pi_2(-y + t_0) = \pi_2(y + t_0)$ for all $y \in A_2$, forcing $-y_l + t_{0,l} = -y_l - t_{0,l}$ on every indecomposable factor $C_{2,l}$, so $2t_0 = 0$. For~\textup{(3)}, on indecomposable $A_i$ with symmetric $\Theta_i$, $\pi_i(a_i + x) = \pi_i(a_i + y) \iff y = x$ or $y = -x - 2a_i$, so $\pi_i|_{a_i + B_i}$ has degree $2$ iff $2a_i \in B_i$; when $2a_i \notin B_i$, $(a_i + B_i) \cap A_i[2] = \emptyset$, so $A_i \to K(A_i)$ is \'etale along $a_i + B_i$, making $\pi_i|_{a_i + B_i}$ unramified, injective, and proper, hence a closed embedding. Matching degrees via $\gamma$ gives $2a_1 \in B_1 \iff 2a_2 \in B_2$ and $\psi(2a_1) = 2a_2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:BFT}]
Every $y \in (\gamma(\pi_1(A_1[\tors])) \cap \pi_2(A_2[\tors])) \setminus \Sigma_\gamma$ lifts to a torsion point in $(Z_\gamma \setminus \SpecLocus(Z_\gamma)) \cap (A_1 \times A_2)_{\tors}$ because $\SpecLocus(Z_\gamma)$ is $\Pi_\gamma$-saturated. Decomposing $Z_\gamma = \bigcup_{l=1}^q W_l$ into irreducible components, Lemma~\ref{lem:BFT-deg} gives $q \le 4^{2g}(2g)!$, $\dim W_l \le g$, and $\deg_{4\Theta}(W_l) \le 4^{2g}(2g)!$. Since $\SpecLocus(W_l) \subseteq \SpecLocus(Z_\gamma)$, applying Theorem~\ref{thm:MM} to each $W_l \subset A_1 \times A_2$ proves~\textup{(1)}. Part~\textup{(2)} follows immediately from Proposition~\ref{prop:kummer-rigidity}\textup{(2)} (while decomposable pairs $A_1 = E \times E_2$, $A_2 = E \times E_4$ with $E_2 \not\cong E_4$ show that excising $\Sigma_\gamma$ is strictly necessary in~\textup{(1)}).
\end{proof}

\section{Effective and Uniform Abel's Problem and Polynomial Pell Equations}\label{sec:Pell}

In this section we prove Theorem~\ref{thm:Pell}. Fix $g \ge 2$ and a family $D(x,t) \in \C[\cB][x]$ of monic polynomials of degree $2g+2 \ge 6$ over an irreducible quasi-projective base $\cB \subset \A^{M_{\cB}}$ ($\deg \overline{\cB} \le d_{\cB}$, rational coefficients $a_j = p_j/q_j$ of ambient degree at most $d$) with smooth locus $\cB^\circ$ and essential affine-moduli dimension $1 \le k' = \dim \overline{\alpha_{\cB}(\cB^\circ)} < g$.

\subsection{Classical Abel--Pell equivalence and hyperelliptic theta ratios}\label{subsec:pell-setup}

\begin{proposition}[Classical Abel--Pell equivalence]\label{prop:abel-equiv}
For any monic squarefree $D(x) \in \C[x]$ of degree $2g + 2 \ge 6$, conditions \textup{(a)}--\textup{(d)} of Theorem~\ref{thm:Pell}\textup{(1)} are equivalent. When they hold with $N := \ord(\delta_D)$: \textup{(i)} the minimal degree of $A$ over $\C[x]$ is exactly $N$ (over a subfield $K \ni D$, either $N$ or $2N$); \textup{(ii)} for this minimal solution, $B \mid A'$, $h := A'/B$ has exact degree $g$, and $\frac{d}{dx}\log(A + B\sqrt{D}) = \frac{h(x)}{\sqrt{D(x)}}$; and \textup{(iii)} the continued fraction of $\sqrt{D(x)}$ is eventually periodic with minimal period $L \le 2(N - g)$.
\end{proposition}

\begin{proof}
\emph{(a) $\iff$ (d):} If $A^2 - D B^2 = 1$ ($B \neq 0$, $\lc(A) = \lc(B)$), then $f := A + By \in \cO(C_D \setminus \{\infty^\pm\})^\times$ satisfies $f \cdot \iota^* f = 1$ and $\deg A = \deg B + g + 1$, giving $\Div(f) = (\deg A)(\infty^- - \infty^+)$, so $N \mid \deg A$. Conversely, if $\Div(f) = N(\infty^- - \infty^+)$, then $f = A_0 + B_0 y$ satisfies $A_0^2 - D B_0^2 = c \in \C^\times$ with $\deg A_0 = N$; rescaling by $c^{-1/2}$ solves \textup{(a)} over $\C$ (and $f / \iota^* f$ yields a degree-$2N$ norm-$1$ solution over $K$).

\emph{(a) $\iff$ (b):} Differentiating $A^2 - D B^2 = 1$ gives $2A A' = B(2D B' + B D')$; since $\gcd(A,B) = 1$, $B \mid A'$ and $h := A'/B$ has exact degree $g$, with $\frac{d}{dx}\log(A + B\sqrt{D}) = \frac{A'}{B\sqrt{D}}(A^2 - D B^2) = \frac{h}{\sqrt{D}}$. Conversely, if $\deg h = g$ and $\int \frac{h(x)\,dx}{\sqrt{D(x)}}$ is elementary, Liouville's theorem writes $\omega = \frac{h\,dx}{y} = df_0 + \sum_{j=1}^r c_j \frac{df_j}{f_j}$ with $c_j \in \C$ $\Q$-linearly independent. Because $\omega$ has simple poles strictly at $\infty^\pm$ with opposite nonzero residues $\pm \lc(h)$, $f_0$ is constant, $\ord_P(f_j) = 0$ for all $P \notin \{\infty^\pm\}$, and $\sum_j c_j \ord_{\infty^+}(f_j) = \Res_{\infty^+}(\omega) \neq 0$; thus some $f_j$ has $\Div(f_j) = m_j(\infty^+ - \infty^-)$ with $m_j \neq 0$, so $\delta_D$ is torsion.

\emph{(a) $\iff$ (c):} By Abel~\cite{Abel1826} and Zannier~\cite{Zannier2014,Zannier2019}, $\sqrt{D(x)} = [a_0; a_1, \dots]$ is eventually periodic iff $A^2 - D B^2 = c \in \C^\times$ is solvable, with fundamental quasi-period $L_0$ satisfying $\sum_{j=0}^{L_0 - 1} \deg a_j = N$, $\deg a_0 = g + 1$, and $\deg a_j \ge 1$ ($j \ge 1$), giving $L \le 2L_0 \le 2(N - g)$.
\end{proof}

For $C : y^2 = \prod_{i=1}^{2g+2}(x - \alpha_i)$ with Weierstrass points $W_i = (\alpha_i, 0)$, $\Div(x - \alpha_{2g+2}) = 2W_{2g+2} - \infty^+ - \infty^-$ yields $\delta_D = [\infty^+ - \infty^-] = 2 z_D$, where $z_D := [\infty^+ - W_{2g+2}] \in C - W_{2g+2} \subset J_C$ (so $\delta_D$ is torsion iff $z_D$ is torsion). In the odd coordinate $w := (x - \alpha_{2g+2})^{-1}$, $C$ becomes $v^2 = \prod_{i=1}^{2g+1}(w - \beta_i)$ ($\beta_i = (\alpha_i - \alpha_{2g+2})^{-1}$), $W_{2g+2}$ lies at $w = \infty$, and $\infty^\pm$ lie over $w = 0$. Set $e_i := [W_i - W_{2g+2}] \in J_C[2]$ ($1 \le i \le 2g+1$), $\eta_S := \sum_{i \in S} e_i$, and let $\kappa$ be the Riemann constant for basepoint $W_{2g+2}$.

\begin{lemma}[Exact theta-translate cutout of $C - W_{2g+2} \subset J_C$]\label{lem:hyp-cutout}
For every $z \in J_C(\C)$,
\[
z \in C - W_{2g+2} \iff \forall I \subseteq \{1, \dots, 2g+1\} \text{ with } |I| = g - 2,\quad \vartheta[\kappa + \eta_I](z, \tau)^2 = 0.
\]
\end{lemma}

\begin{proof}
($\Rightarrow$) Immediate since $[P - W_{2g+2}] + \eta_I = [P + \sum_{i \in I} W_i - (g-1)W_{2g+2}] \in W_{g-1}(C) - (g-1)W_{2g+2}$.
($\Leftarrow$) If $z \notin C - W_{2g+2}$, then $h^0(C, z + W_{2g+2}) = 0$, so $L := K_C - (z + W_{2g+2}) \in \Pic^{2g-3}(C)$ has $h^0(C, L) = g - 2$ by Riemann--Roch. Inductively for $k = 1, \dots, g - 2$, given $V_{k-1} := H^0(C, L(-W_{i_1} - \dots - W_{i_{k-1}}))$ of dimension $g - 1 - k \ge 1$, any nonzero $s_k \in V_{k-1}$ vanishes at most $2g - 2 - k$ times in $\{1, \dots, 2g+1\} \setminus \{i_1, \dots, i_{k-1}\}$ (of size $2g + 2 - k > 2g - 2 - k$). Picking $i_k$ with $s_k(W_{i_k}) \neq 0$ drops dimension by $1$; setting $I := \{i_1, \dots, i_{g-2}\}$ gives $h^0(C, z + W_{2g+2} + \sum_{i \in I} W_i) = 0$, so $\vartheta[\kappa + \eta_I](z, \tau) \neq 0$.
\end{proof}

\begin{lemma}[Exact weight-$2$, index-$1$ Jacobi-theta formulas for all $2g$ affine root invariants]\label{lem:root-ratios}
Define $u_i := \frac{\alpha_{2g+1} - \alpha_{2g}}{\alpha_{2g+1} - \alpha_i} \in \C \setminus \{0,1\}$ for $i \in \cI := \{1, \dots, 2g-1, 2g+2\}$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For any $S \subseteq \{1, \dots, 2g+1\}$ with $|S| = g - 1$, $\Div_C(\vartheta[\kappa + \eta_S]([P - W_{2g+2}], \tau)) = W_{2g+2} + \sum_{k \in S} W_k$. For any $U \subseteq \{1, \dots, 2g+1\}$ with $|U| = g$, $\Div_C(\vartheta[\kappa + \eta_U]([P - W_{2g+2}], \tau)) = \sum_{k \in U} W_k$.
\item For each $i \in \{1, \dots, 2g-1\}$ and any $(g-2)$-subset $T_i \subseteq \{1, \dots, 2g-1\} \setminus \{i\}$, and for $i = 2g + 2$ and any $(g-1)$-subset $S_* \subseteq \{1, \dots, 2g-1\}$, every factor below is strictly nonzero at $z_D = [\infty^+ - W_{2g+2}]$ and
\begin{align*}
u_i &= \varepsilon_i \frac{\vartheta[\kappa + \eta_{T_i \cup \{i\}}](z_D, \tau)^2\, \vartheta[\kappa + \eta_{T_i \cup \{2g, 2g+1\}}](0, \tau)^2}{\vartheta[\kappa + \eta_{T_i \cup \{2g\}}](z_D, \tau)^2\, \vartheta[\kappa + \eta_{T_i \cup \{i, 2g+1\}}](0, \tau)^2}, \\
u_{2g+2} &= \varepsilon_{2g+2} \frac{\vartheta[\kappa + \eta_{S_*}](z_D, \tau)^2\, \vartheta[\kappa + \eta_{S_* \cup \{2g, 2g+1\}}](0, \tau)^2}{\vartheta[\kappa + \eta_{S_* \cup \{2g\}}](z_D, \tau)^2\, \vartheta[\kappa + \eta_{S_* \cup \{2g+1\}}](0, \tau)^2},
\end{align*}
with explicit half-period signs $\varepsilon_i \in \{\pm 1\}$. On $\Gamma_{g,1}(192)$, every numerator $N_i(\tau, z)$ and denominator $M_i(\tau, z)$ is a holomorphic Jacobi form of exact classical weight $2$ and exact index $\tilde{M}_1 = 1$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)} For $|S| = g - 1$, $P$ is a zero iff $h^0(C, P + \sum_{k \in S} W_k - W_{2g+2}) \ge 1$, holding iff $P \in \{W_{2g+2}\} \cup \{W_k : k \in S\}$ ($g = C \cdot \Theta$ simple zeros). For $|U| = g$, Riemann--Roch converts $h^0(C, P + \sum_{k \in U} W_k - 2W_{2g+2}) \ge 1$ into $h^0(C, K_C + 2W_{2g+2} - P - \sum_{k \in U} W_k) \ge 1$. Since $H^0(C, g \cdot g_2^1) = \operatorname{span}\{1, w, \dots, w^g\}$, vanishing at $\{W_k : k \in U\}$ uniquely pins $q(w) = c\prod_{k \in U}(w - \beta_k)$ with zero divisor $\sum_{k \in U} 2W_k$, giving $g$ simple zeros strictly at $\{W_k : k \in U\}$.

\textup{(2)} For $i \le 2g-1$, $f_i(P) := \vartheta[\kappa+\eta_{T_i\cup\{i\}}]^2 / \vartheta[\kappa+\eta_{T_i\cup\{2g\}}]^2$ has divisor $2W_i - 2W_{2g} = \Div_C(\frac{w - \beta_i}{w - \beta_{2g}})$; dividing by $f_i(W_{2g+1})$ and evaluating at $P = \infty^+$ ($w = 0$) gives $\CR(\infty, \alpha_{2g+1}; \alpha_i, \alpha_{2g}) = u_i$. For $i = 2g+2$, $f_{2g+2}(P) := \vartheta[\kappa+\eta_{S_*}]^2/\vartheta[\kappa+\eta_{S_*\cup\{2g\}}]^2$ has divisor $2W_{2g+2} - 2W_{2g} = \Div_C(\frac{1}{w - \beta_{2g}})$, yielding $u_{2g+2}$ similarly. Every theta-null corresponds to a subset of size $g$ or $g+1$ (complement size $g$ since $\sum_{k=1}^{2g+1} e_k = 0$), and $h^0(C, \sum_{k \in U} W_k - W_{2g+2}) = 0$ since $q(w)$ has exact degree $g$ and does not vanish at $W_{2g+2}$; hence every theta-null is nonzero on $\cH_g$. Weight $2$ and index $1$ follow from Theorem~\ref{thm:theta-forms}.
\end{proof}

\begin{lemma}[Automatic irreducibility when all admissible even theta-nulls are nonzero]\label{lem:auto-irred}
Fix $g \ge 2$ and the standard azygetic hyperelliptic system $\eta = (\eta_1, \dots, \eta_{2g+1})$, with admissible even theta-characteristic set $\cA$ (the $\binom{2g+1}{g}$ balanced partitions $\{S, S^c\}$ of $\{1, \dots, 2g+2\}$ with $|S| = g+1$ under Mumford's identification~\cite[Ch.~IIIa, \S5]{Mumford1984}). If $\tau \in \HH_g$ is reducible ($\gamma \cdot \tau = \mathrm{diag}(\tau_1, \tau_2)$ for some $\gamma \in \Sp_{2g}(\Z)$ and $g = g_1 + g_2$, $g_1, g_2 \ge 1$), then $\vartheta[\varepsilon](0, \tau) = 0$ for some $\varepsilon \in \cA$. Consequently, every $\tau \in \HH_g$ satisfying $\vartheta[\varepsilon](0, \tau) = 0$ for all non-admissible even $\varepsilon$ and $\vartheta[\varepsilon](0, \tau) \neq 0$ for all $\varepsilon \in \cA$ is automatically irreducible, and hence lies in the hyperelliptic locus $\cH_g$ by Poor~\cite[Main Theorem~2.6.1]{Poor1994}.
\end{lemma}

\begin{proof}
Pulling back the product decomposition along $\gamma$ induces an orthogonal symplectic splitting $W = V_1 \perp V_2$ of the $2g$-dimensional $\F_2$-symplectic space $W := \{T \subseteq \{1, \dots, 2g+2\} : |T| \text{ even}\}/\{\emptyset, \{1,\dots,2g+2\}\}$ (Weil pairing $e_2(T_1, T_2) = |T_1 \cap T_2| \bmod 2$), with $\dim V_i = 2g_i \ge 2$, together with a product splitting $\Theta_g = \Theta_{g_1} \times \Theta_{g_2}$ and parity quadratic forms $q_1, q_2$ polarizing to $e_2|_{V_i}$ such that $q(\varepsilon) = q_1(\varepsilon_1) + q_2(\varepsilon_2)$. Any $\varepsilon$ with $q_1(\varepsilon_1) = q_2(\varepsilon_2) = 1$ satisfies $\vartheta[\varepsilon](0, \tau) = \vartheta[\varepsilon_1](0, \tau_1)\vartheta[\varepsilon_2](0, \tau_2) = 0$.

Suppose for contradiction that no $\varepsilon \in \cA$ has $q_1(\varepsilon_1) = q_2(\varepsilon_2) = 1$. Since every $\varepsilon \in \cA$ is even, $q_1(\pr_{\Theta_{g_1}}(\varepsilon)) = 0$ for all $\varepsilon \in \cA$. Set $u_{ab} := \pr_{V_1}(\{a, b\}) \in V_1$ for $a \neq b$. Given any four distinct $a, b, c, d \in \{1, \dots, 2g+2\}$, pick a $(g-1)$-subset $R \subseteq \{1, \dots, 2g+2\} \setminus \{a, b, c, d\}$ (possible as $2g - 2 \ge g - 1$ for $g \ge 2$). The four $(g+1)$-subsets $S_0 := R \cup \{a, b\}$, $S_1 := R \cup \{a, c\}$, $S_2 := R \cup \{b, d\}$, $S_3 := R \cup \{c, d\}$ all lie in $\cA$. Writing $x := \pr_{\Theta_{g_1}}(S_0)$ and summing $q_1(\pr_{\Theta_{g_1}}(S_j)) = 0$ over $j = 0,1,2,3$ modulo $2$ gives $e_2(u_{bc}, u_{ad}) = 0$. Setting $w_i := u_{1i}$ ($2 \le i \le 2g+2$) and $w_1 := 0$, we have $u_{ab} = w_a + w_b$; taking $a = 1$ forces $e_2(w_b, w_c) = e_2(w_b, w_d)$ for all three distinct $b, c, d \in \{2, \dots, 2g+2\}$. Since $2g + 1 \ge 5$, symmetry of $e_2$ forces a single constant $\lambda \in \F_2$ such that $e_2(w_b, w_c) = \lambda$ for all distinct $b, c \ge 2$. If $\lambda = 0$, $\{w_2, \dots, w_{2g+2}\}$ spans $V_1$ and kills $e_2|_{V_1}$, contradicting non-degeneracy ($\dim V_1 = 2g_1 \ge 2$). If $\lambda = 1$, the $2g \times 2g$ Gram matrix $G = (e_2(w_b, w_c))_{2 \le b, c \le 2g+1} = J_{2g} - I_{2g}$ satisfies $G^2 = (2g - 2)J_{2g} + I_{2g} \equiv I_{2g} \pmod 2$, so $\rk_{\F_2}(G) = 2g \le 2g_1$, forcing $g_2 = 0$, contradiction.
\end{proof}

\subsection{Generic-flatness stratification and proof of Theorem~\ref{thm:Pell}\textup{(1)}--\textup{(2)}}\label{subsec:pell-unif}

Form the ambient closed-family incidence variety $\widetilde{\cG} \subset \overline{\cB} \times \A^{2g+2} \times \cM_{0,2g+3}$ \emph{prior to deleting $\overline{\cB} \setminus \cB$}, cut out strictly by: the defining equations of $\overline{\cB} \subset \PP^{M_{\cB}}$ (degree $\le d_{\cB}$); the $2g+2$ cleared-denominator Vieta equations $q_j(t)\sigma_{2g+2-j}(\alpha) = (-1)^{2g+2-j} p_j(t)$ (degree $\le d + 2g + 2$); and the $2g$ quadratic cross-ratio relations $u_i(\alpha_{2g+1} - \alpha_i) = \alpha_{2g+1} - \alpha_{2g}$ ($i \in \cI$), restricted to the bounded open locus $U_{\Vieta} := \{t \in \overline{\cB} : \prod_j q_j(t) \neq 0,\, \Disc_x(D(x,t)) \neq 0\} \times \A^{2g+2} \times \cM_{0,2g+3}$. By refined B\'ezout~\cite[Example~8.4.6]{Fulton1998}, $\overline{\widetilde{\cG}}$ has degree at most
\[
\Delta_1 := d_{\cB} \cdot (d + 2g + 2)^{2g+2} \cdot 2^{2g},
\]
completely independent of $\overline{\cB} \setminus \cB$. Whenever $\alpha_{\cB}$ is finite-to-one, every fiber is a $0$-dimensional slice of $\widetilde{\cG}$, giving the uniform bound $|\alpha_{\cB}^{-1}(y)| \le e_{\cB}^{\max}(g, d, d_{\cB}, M_{\cB}) := \Delta_1$.

Consider the $S_{2g+2}$-invariant moduli projection $\pi_{\modsp} : \widetilde{\cG} \to \cM_{0,2g+3}/S_{2g+2}$. By effective generic flatness and Gr\"obner stratification~\cite[Th\'eor\`eme~6.9.1]{EGAIV2}, \cite[Proposition~3, Corollary~4]{Heintz1983}, $\pi_{\modsp}(\widetilde{\cG}) = \bigsqcup_{\ell=1}^{L_{\str}} T_\ell$ decomposes into finitely many irreducible locally closed strata over each of which $\pi_{\modsp}|_{\widetilde{\cG}_\ell} : \widetilde{\cG}_\ell \to T_\ell$ is flat and finitely presented, with both $L_{\str} \le L_{\str}^{\max}(g, d, d_{\cB}, M_{\cB})$ and the degree $\deg(R_\ell) \le \Delta_{\str}(g, d, d_{\cB}, M_{\cB})$ of every $S_{2g+2}$-invariant ordered closure $R_\ell := \overline{\pr_{S_{2g+2}}^{-1}(T_\ell)} \subset \A^{2g}$ explicitly computable functions of $(g, d, d_{\cB}, M_{\cB})$ alone ($R_\ell$ cut out by polynomials $P_{\ell,\nu}((u_i)_{i \in \cI}) = 0$ of total degree $e_{\ell,\nu} \le \Delta_{\str}$).

Restricting the source to the Zariski-open subset $\widetilde{\cG}_{\cB^\circ} := \widetilde{\cG} \cap (\cB^\circ \times \A^{2g+2} \times \cM_{0,2g+3})$, universal openness of flat finitely presented morphisms~\cite[Th\'eor\`eme~2.4.6]{EGAIV2} shows that each $S_\ell := \pi_{\modsp}(\widetilde{\cG}_\ell \cap \widetilde{\cG}_{\cB^\circ}) \subseteq T_\ell$ is Zariski-open in $T_\ell$. Discarding empty strata, every remaining $S_\ell$ has the exact same Zariski closure $\overline{S_\ell} = \overline{T_\ell}$ and $S_{2g+2}$-invariant ordered lift $\widetilde{S}_\ell = R_\ell \setminus E_\ell$ for a proper closed complement $E_\ell \subsetneq R_\ell$ whose degree is never needed in automorphic cutout bounds. Thus $\alpha_{\cB}(\cB^\circ) = \bigsqcup_{\ell=1}^{L'_{\str}} S_\ell$ with $0 \le \dim S_\ell \le k' < g$.

For each positive-dimensional stratum $S_\ell$ ($\dim S_\ell \ge 1$), define the closed locus $Z_{0,\ell} \subset \cA_g(192)$ by:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\vartheta[\varepsilon](0, \tau)^2 = 0$ for all non-admissible even $\varepsilon$ (Lemma~\ref{lem:auto-irred});
\item $\vartheta[\kappa + \eta_I](z, \tau)^2 = 0$ for all $(g-2)$-subsets $I \subseteq \{1, \dots, 2g+1\}$ (Lemma~\ref{lem:hyp-cutout});
\item $\widetilde{P}_{\ell,\nu}(\tau, z) := \big(\prod_{i \in \cI} M_i^{e_{\ell,\nu}}\big) P_{\ell,\nu}(N_i/M_i) = 0$ (Lemma~\ref{lem:root-ratios}, classical weight $4g e_{\ell,\nu} \le 4g\Delta_{\str}$, index $\tilde{M}_1 = 2g e_{\ell,\nu} \le 2g\Delta_{\str}$).
\end{enumerate}
By Theorem~\ref{thm:theta-forms}, $Z_{0,\ell}$ is cut out on $(D_{g,1}, \mu_0, \Gamma_{g,1}(192))$ in weight at most $\delta_{\str}(g, d, d_{\cB}, M_{\cB}) := R_{\pure}(g) + 8g\Delta_{\str} + 1$.

Define the refined exceptional closed locus $H_{\den,\ell} \subset \cA_g(192)$ to be the union of $\{\vartheta[\varepsilon](0,\tau) = 0\}$ ($\varepsilon \in \cA$), $\{M_i = 0\} \cup \{N_i = 0\} \cup \{N_i - M_i = 0\}$ ($i \in \cI$, removing all Weierstrass points including $W_{2g+1}$), $\{N_i M_j - N_j M_i = 0\}$ ($i \neq j$ in $\cI$), and the cleared-denominator pullback of $E_\ell \subsetneq R_\ell$. Set $U_{\adm,\ell} := \cA_g(192) \setminus H_{\den,\ell}$. By Lemmas~\ref{lem:hyp-cutout}--\ref{lem:auto-irred}, $Z_{0,\ell} \cap U_{\adm,\ell} = \bigcup_{j=1}^{q_\ell} V_{\ell,j}^\circ$ is a finite union of equidimensional $(\dim S_\ell)$-dimensional irreducible locally closed subvarieties mapping finitely and surjectively onto $S_\ell$, so with $V_{\ell,j} := \overline{V_{\ell,j}^\circ}$ we have $Z_{0,\ell} = V_{\ell,1} \cup \dots \cup V_{\ell,q_\ell} \cup Z_{\den,\ell}$ with $Z_{\den,\ell} \subseteq H_{\den,\ell}$.

\begin{lemma}[Multi-component zero-saturation optimal envelope]\label{lem:pell-env}
For any stratum $\widetilde{S}_\ell$ ($\dim \widetilde{S}_\ell \ge 1$) and any irreducible subvariety $W_0 \subseteq V_{\ell,j}$ meeting $U_{\adm,\ell}$ with relative special dimension $r_{W_0} := \dim S_{W_0} - \dim \pi(S_{W_0}) \le \dim W_0$ (in particular any $0$-dimensional torsion point $W_0 = \{x\}$ with $x \in V_{\ell,j}^\circ$), there exists an optimal subvariety $W \in \Opt(Z_{0,\ell})$ containing $W_0$ such that $W \subseteq V_{\ell, j'}$ for some $j'$, $W \cap U_{\adm,\ell} \neq \emptyset$, and $r_W \le \dim W$.
\end{lemma}

\begin{proof}
Among all irreducible subvarieties $W' \subseteq Z_{0,\ell}$ containing $W_0$ (identified with automorphic subvarieties via Proposition~\ref{prop:orbit-bij}), choose $W$ of minimal defect and maximal dimension among those of minimal defect. Then $W \in \Opt(Z_{0,\ell})$. Since $W \cap U_{\adm,\ell} \supseteq W_0 \cap U_{\adm,\ell} \neq \emptyset$, $W \not\subseteq Z_{\den,\ell}$, so irreducibility forces $W \subseteq V_{\ell, j'}$ for some $j'$. Finally, $\dim S_{\pi(W)} \ge \dim S_{\pi(W_0)}$ gives $r_W - \dim W = \defect(W) - \dim S_{\pi(W)} \le \defect(W_0) - \dim S_{\pi(W_0)} = r_{W_0} - \dim W_0 \le 0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:Pell}\textup{(1)}--\textup{(2)}]
For each stratum $\ell$ with $\dim S_\ell \ge 1$, Alp\"oge's effective optimal-subvariety bound~\cite{Alpoge2026} applied to $Z_{0,\ell}$ gives $|\Opt(Z_{0,\ell})| \le N_{\str} := \ack(26, \delta_{\str}(g, d, d_{\cB}, M_{\cB}) + s(g, 1) + 1)$. Set $\mathcal{O}_{\le}(Z_{0,\ell}) := \{W \in \Opt(Z_{0,\ell}) : W \cap U_{\adm,\ell} \neq \emptyset,\, r_W \le \dim W\}$. Using Lemma~\ref{lem:pell-env} (and the finiteness of $\alpha : Z_{0,\ell} \cap U_{\adm,\ell} \to S_\ell$), we obtain the exact equality
\[
\Anom_{\Pell}^{\modsp}(\cB^\circ) = \alpha_{\cB}(\cB^\circ) \cap \bigcup_{\ell : \dim S_\ell \ge 1} \bigcup_{\substack{W \in \mathcal{O}_{\le}(Z_{0,\ell}) \\ \dim W \ge 1}} \overline{\alpha(W \cap U_{\adm,\ell})}.
\]
Indeed, for ($\subseteq$), any irreducible closed $T \subseteq \alpha_{\cB}(\cB^\circ)$ with $\dim T \ge 1$ and $r_T \le \dim T$ meets some stratum $S_\ell$ densely, lifts to $W_0 \subseteq V_{\ell,j}$ with $r_{W_0} = r_T \le \dim W_0$, and lies in some $W \in \mathcal{O}_{\le}(Z_{0,\ell})$ by Lemma~\ref{lem:pell-env}; for ($\supseteq$), each $T_W := \overline{\alpha(W \cap U_{\adm,\ell})} \cap \alpha_{\cB}(\cB^\circ)$ is irreducible closed in $\alpha_{\cB}(\cB^\circ)$ of dimension $\dim W \ge 1$ with $r_{T_W} = r_W \le \dim T_W$. Thus $\Anom_{\Pell}^{\modsp}(\cB^\circ)$ is Zariski-closed in $\alpha_{\cB}(\cB^\circ)$, $\Anom_{\Pell}(\cB^\circ)$ is Zariski-closed in $\cB^\circ$, and $\overline{\Anom_{\Pell}^{\modsp}(\cB^\circ)}$ has at most $N_{\Pell}(g, d, d_{\cB}, M_{\cB}) := L_{\str}^{\max}(N_{\str} + 1)$ irreducible components. Every Pell-solvable moduli point $y_0 \in \alpha_{\cB}(\cB^\circ) \setminus \Anom_{\Pell}^{\modsp}(\cB^\circ)$ either forms a $0$-dimensional stratum $S_\ell = \{y_0\}$ or lifts to a $0$-dimensional optimal point $\{x_0\} \in \Opt(Z_{0,\ell})$ by Lemma~\ref{lem:pell-env}, proving Part~\textup{(1)}.

For Part~\textup{(2)} ($k' = 1$), every positive-dimensional stratum $S_\ell$ is dense open in $\overline{\alpha_{\cB}(\cB^\circ)}$ and its only positive-dimensional closed subset is itself, so $\Anom_{\Pell}(\cB^\circ) = \emptyset \iff r_V \ge 2$. Conversely, $r_V = 0$ makes $\delta_\eta$ identically torsion, while $r_V = 1$ with a non-isotrivial elliptic subscheme or non-constant section yields a non-constant Betti map and infinitely many torsion fibers~\cite{MZ2015,MZ2020}.
\end{proof}

\subsection{$\Gm$-torsor model rigidity, good-reduction Weil bound, and proof of Theorem~\ref{thm:Pell}\textup{(3)}}\label{subsec:pell-rigidity}

Instantiate Alp\"oge's height-bounded mixed Shimura model theorem~\cite{Alpoge2026} for $(D_{g,1}, \mu_0)$ at level $192$ with $s := s(g,1) = 2^{16g^2+8g+2}$. This yields an arithmetic subgroup $\Lambda \le \Gamma_{g,1}(192)$ (Proposition~\ref{prop:domain-gamma}\textup{(3)}) of index at most $R_g := \ack(26, s + 1)$, a finite coordinate set $\kappa$ with $|\kappa| \le R_g$, and a projective map $\theta : \cD \to \PP^{\kappa - 1}$ separating points precisely modulo $\Lambda$ (without complex central $D.u$-saturation), defining an analytic injection on the $\Gm$-torsor $X_\Lambda^{\an} := \Lambda \backslash \cD$ onto a locally closed locus $S := \theta(X_\Lambda^{\an}) \subset \overline{X_\Lambda} \subset \PP^{\kappa - 1}$.

Take as explicit algebraic target model Mumford's level-$(8,16)$ Segre-theta embedding ($K_8 := 8^{2g} - 1$):
\[
Y_0 := \Phi_8\!\big(\cA_g(8,16)\big) \subset \PP^{K_8},
\qquad
\Phi_8(\tau, z) := \Seg\!\big(\iota_8(0), \iota_8(z)\big).
\]
By Mumford~\cite[\S6, p.~83]{Mumford1967}, \cite[\S3]{Mumford1966}, $\Phi_8 : \cA_g(8,16) \hookrightarrow \PP^{K_8}$ is a locally closed algebraic immersion defined over $\Q(\zeta_8)$ whose closure $\overline{Y_0} \subset \PP^{K_8}$ is cut out over $\Z$ of explicitly computable size $S_0(g)$. Because $\Gamma_{\Sp}(8,16) \le \Gamma_{\Sp}(4)$ is neat and $\Lambda \le \Gamma_{g,1}(192) \le \Gamma_{g,1}(8,16)$ has finite index at most $R_g$, Riemann's Existence Theorem equips $\cA_g(\Lambda) \to Y_0$ with a unique algebraic structure (finite \'etale of degree $d_{\midcov} \le R_g [\overline{\Gamma}_{\Sp}(8,16) : \overline{\Gamma}_{\Sp}(192)]$), admitting a smooth projective toroidal compactification $\widetilde{\cY}_\Lambda$ on which $\Phi_8$ extends to $\widetilde{\Phi}_8 : \widetilde{\cY}_\Lambda \to \PP^{K_8}$ with nef pullback $\overline{\cL}_{\Phi_8} = \pi^*(\overline{\omega}_{\Hodge}^{\otimes 1/2}) \otimes \overline{\cL}_{8\Theta}$.

Let $\Lambda_2 := \Lambda \cap \exp(\ad(\fg_2(\Z))) = \exp(\ad(N_\Lambda \Z \tilde{\mathbf{z}}_1))$ ($1 \le N_\Lambda \le R_g$), so $q_{\tilde{\zeta}} := e^{4\pi i \tilde{\zeta}/N_\Lambda} \in \C^\times$ is the holomorphic $\Gm$-fiber coordinate on $X_\Lambda^{\an}$. Setting $L := \overline{\cL}_{4\Theta}^{\otimes(-2)} \otimes \pi^*\overline{\omega}_{\Hodge} \in \Pic(\widetilde{\cY}_\Lambda)$ and $P := \PP_{\widetilde{\cY}_\Lambda}(\cO_{\widetilde{\cY}_\Lambda} \oplus L)$ with $0$- and $\infty$-sections $\Sigma_0, \Sigma_\infty$, the coordinate $t := q_{\tilde{\zeta}}^{4N_\Lambda} = e^{16\pi i \tilde{\zeta}}$ defines a finite unramified analytic covering $X_\Lambda^{\an} \to P^\circ := (P \setminus (\Sigma_0 \cup \Sigma_\infty))|_{\cA_g(\Lambda)}$ of exact degree $4N_\Lambda$. A second application of Riemann's Existence Theorem algebraizes $X_\Lambda^{\an}$, compactified by the normalization $\nu : \widehat{X}_\Lambda \to P$ of $P$ in $\C(X_\Lambda^{\an})/\C(P)$ (projection $\pi_{\widehat{X}} := \pi_P \circ \nu : \widehat{X}_\Lambda \to \widetilde{\cY}_\Lambda$), with canonical projection $\pi_\Lambda : X_\Lambda^{\an} \to \cA_g(\Lambda) \to Y_0 \subset \PP^{K_8}$ (Figure~\ref{fig:torsor}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  >=Latex,
  vnode/.style={draw=accentSlate, fill=softSlate, rounded corners=3pt, line width=0.7pt, align=center, font=\footnotesize, inner sep=4.5pt, minimum width=3.1cm},
  hnode/.style={draw=newBoldBorder, fill=priorEff!75, rounded corners=3pt, line width=0.8pt, align=center, font=\footnotesize, inner sep=4.5pt, minimum width=3.5cm}
]
  \node[vnode] (xan) at (-5.65, 0) {$X_\Lambda^{\an} = \Lambda \backslash \cD$\\[-1pt]\scriptsize smooth $\Gm$-torsor};
  \node[hnode] (unorm) at (-0.45, 0) {$U^{\norm} \subseteq \overline{X_\Lambda}^{\norm}$\\[-1pt]\scriptsize open immersion (ZMT)};
  \node[vnode] (xbar) at (5.65, 0) {$S \subset \overline{X_\Lambda} \subset \PP^{\kappa-1}$\\[-1pt]\scriptsize Alp\"oge model $\theta$};
  \node[hnode] (y0) at (-0.45, -2.15) {$Y_0 = \Phi_8(\cA_g(8,16)) \subset \PP^{K_8}$\\[-1pt]\scriptsize Mumford level-$(8,16)$ model};
  \node[vnode] (b0) at (5.65, -2.15) {$\cB^\circ(\Qbar)$ Northcott search\\[-1pt]\scriptsize $(D_{\max}, H_{\max}, N_{\max}, L)$};

  \draw[->, line width=0.8pt, newBoldBorder] (xan) -- node[above, font=\scriptsize] {$\tilde{\theta}_{\norm}$ ($\sim$)} (unorm);
  \draw[->, line width=0.8pt, accentSlate] (unorm) -- node[above, font=\scriptsize] {$\nu_{\norm}$} node[below, font=\scriptsize] {bijective on $U^{\norm}$} (xbar);
  \draw[->, line width=0.8pt, newBoldBorder] (unorm) -- node[left, font=\scriptsize, align=right] {$\pi_\Lambda^{\norm}$\\[-1pt]$\overline{\Gamma}_{\norm}$ iso over $U^{\norm}$} (y0);
  \draw[->, dashed, line width=0.7pt, accentSlate] (xbar.south west) -- node[above, sloped, font=\scriptsize] {$\pi_\Lambda$} (y0.north east);
  \draw[->, line width=0.8pt, newBoldBorder] (y0) -- node[above, font=\scriptsize] {ratios $(u_i)$} node[below, font=\scriptsize] {$\&$\ Weil bound} (b0);
\end{tikzpicture}
\caption{Normalized $\Gm$-torsor pullback and pushforward pipeline for Theorem~\ref{thm:Pell}\textup{(3)} (and its $(\Gm)^{m-1}$ analogue in Theorem~\ref{thm:moduli}\textup{(1)(c)}). Passing to the normalization $\overline{X_\Lambda}^{\norm}$ eliminates extraneous boundary/cone-vertex images over $U^{\norm}$ without requiring $S$ to be normal.}
\label{fig:torsor}
\end{figure}

\begin{proposition}[$\Qbar$-rationality and computable size bound $b_0(g)$ for $\overline{\Gamma_{\pi_\Lambda}}$]\label{prop:torsor-rigidity}
The rational map $\pi_\Lambda : \overline{X_\Lambda} \dashrightarrow \overline{Y_0} \subset \PP^{K_8}$ is defined over $\Qbar$, and there exists an explicitly computable integer $b_0(g) \in \N$ such that the graph closure $\overline{\Gamma_{\pi_\Lambda}} \subset \overline{X_\Lambda} \times \overline{Y_0} \subset \PP^{\kappa-1} \times \PP^{K_8}$ is cut out over $\Q(\eta_g)$ by polynomials of degree and integer-coefficient size at most $b_0(g)$.
\end{proposition}

\begin{proof}
We establish the four steps in sequence (with the detailed boundary-slope and nef-class telescoping calculations recorded in Appendix~\ref{app:torsor-proofs}).

\emph{Step 1 ($\Qbar$-rationality via Zariski-dense $0$-dimensional $\Lambda$-orbits).} Let $\tau_0 \in \HH_g$ be any CM point (abelian Mumford--Tate subalgebra $\ft \subset \fsp_{2g}(\Q)$), $v_0 \in \fg_1(\Q)$ any rational torsion point, and $s_0 = 2\zeta_0 \tilde{\mathbf{z}}_1 \in \fg_2(\Q)$ ($\zeta_0 \in \Q$). The abelian $\Q$-Lie subalgebra $U := \exp(\ad(s_0))\exp(\ad(v_0))(\ft \oplus \Q w) \subset \fg(\Q)$ has singleton domain $\{\mu(\tau_0, v_0, \zeta_0)\}$, so its $\Lambda$-orbit is a $0$-dimensional point in $\overline{X_\Lambda}(\Qbar)$ by Alp\"oge's special-subvariety equation property~\cite{Alpoge2026}. Varying $\zeta_0 \in \Q$ varies $q_{\tilde{\zeta}}$ over a Zariski-dense subset of $\C^\times$, and CM torsion points are Zariski-dense in $\cA_g(\Lambda)$ and map into $Y_0(\Qbar)$, proving $\overline{\Gamma_{\pi_\Lambda}}$ is defined over $\Qbar$.

\emph{Step 2 (Compact general type of $\overline{A}_g(8,16)^{\mathrm{tor}}$ for all $g \ge 1$).} As verified in Appendix~\ref{app:torsor-proofs} using $F_{\mathrm{th}}(\tau) := \prod_{\varepsilon \text{ even}} \vartheta[\varepsilon](0, \tau)$, the vanishing order along every boundary divisor $E$ of any smooth toroidal compactification $\overline{A}_g(8,16)^{\mathrm{tor}}$ (for every ray rank $1 \le \rk R \le g$) satisfies $v := 2^{2g-2}$ with slope $w/v \le 1 + 2^{-g} \le \frac{3}{2} < g + 1$, making $K_{\overline{A}_g(8,16)^{\mathrm{tor}}} = (g+1)L_{\Hodge} - D_{8,16}$ big~\cite{Mumford1977,Tai1982} (where $L_{\Hodge} := c_1(\overline{\omega}_{\Hodge})$). Hence $\overline{A}_g(8,16)^{\mathrm{tor}}$ and its finite cover $\overline{A}_g(\Lambda)^{\mathrm{tor}}$ are of compact general type for all $g \ge 1$.

\emph{Step 3 (Algebraicity of $\theta$ and explicit computable graph degree bound $D_{\cov}(g)$).} Evaluating Alp\"oge's model forms at $\mu_0$, setting $\psi_i := \phi_i^{N_\Lambda}$ (of integer index $m_i$ on $\Lambda$), padding by a nonzero cusp form $h_{j_0}(\tau)^{q_1}$, and raising to the $4N_\Lambda$-th power yields global sections $g_i^{4N_\Lambda} \in H^0(P, \cM_P)$ via Proposition~\ref{prop:voronoi}, proving $\theta : \widehat{X}_\Lambda \dashrightarrow \overline{X_\Lambda}$ is algebraic and birational. Resolving indeterminacy $\rho : \widetilde{X}_\Lambda \to \widehat{X}_\Lambda$ and applying the ultrametric valuation inequality and nef-class telescoping $B^{d_X} - A^{d_X} = (B - A)\sum_{j=0}^{d_X - 1} A^j B^{d_X - 1 - j} \ge 0$ (Appendix~\ref{app:torsor-proofs}) yields an explicitly computable bound $\deg_{\PP^{\kappa-1} \times \PP^{K_8}}(\overline{\Gamma_{\pi_\Lambda}}) \le D_{\cov}(g)$.

\emph{Step 4 (Isolation in the Hilbert/Chow scheme $\cH$ and Arithmetic B\'ezout).} Let $\cH$ be the Hilbert/Chow scheme of closed subvarieties $Z \subset \overline{X_\Lambda} \times \overline{Y_0}$ of dimension $d_X := d_0 + g + 1$ and degree at most $D_{\cov}(g)$ (cut out over $\Q(\zeta, \zeta_8)$ of computable size $T_1(g)$). Suppose $\cC \subset \cH$ is an irreducible curve through $[Z_0] := [\overline{\Gamma_{\pi_\Lambda}}]$, with normalization $\widetilde{\cC} \to \cC$ and flat universal family $\cZ \subset \widetilde{\cC} \times \overline{X_\Lambda} \times \overline{Y_0}$. On a nonempty Zariski-open neighborhood $U_1 \subseteq \widetilde{\cC}$ of $0$, every $Z_s = \overline{\Gamma_{f_s}}$ is the graph closure of a rational map $f_s : \overline{X_\Lambda} \dashrightarrow \overline{Y_0}$. By Chevalley's upper semicontinuity of fiber dimension applied to $\id \times \pr_2 : \cZ \to \widetilde{\cC} \times \overline{Y_0}$, the general fiber dimension $1$ at $s = 0$ forces $f_s$ to be dominant on a nonempty open $U_2 \subseteq U_1$.

Pulling back along $\theta : \widehat{X}_\Lambda \dashrightarrow \overline{X_\Lambda}$ yields dominant rational maps $\tilde{f}_s : \widehat{X}_\Lambda \dashrightarrow \overline{Y_0}$. Since $\overline{A}_g(8,16)^{\mathrm{tor}}$ is of compact general type (Step~2), it is not uniruled, so $\pi_{8,16} \circ \tilde{f}_s$ contracts every general $\PP^1$-fiber $F_y$ of $\widehat{X}_\Lambda \to \widetilde{\cY}_\Lambda$ to a point $\tau' \in A_g(8,16)$, and $\tilde{f}_s|_{F_y} : \PP^1 \dashrightarrow A_{\tau'}$ is also constant. Thus $\tilde{f}_s$ descends to dominant $f_{\mathrm{ab}, s} : \widetilde{\cY}_\Lambda \dashrightarrow \overline{Y_0}$. Since $\widetilde{\cY}_\Lambda \to \overline{A}_g(\Lambda)^{\mathrm{tor}}$ is the Iitaka fibration of $\widetilde{\cY}_\Lambda$, birational functoriality~\cite[Theorem~10.3]{Iitaka1982} induces dominant $\bar{f}_s : \overline{A}_g(\Lambda)^{\mathrm{tor}} \dashrightarrow \overline{A}_g(8,16)^{\mathrm{tor}}$, which are constant on $U_2$ ($\bar{f}_s = \bar{f}_0$) by Kobayashi--Ochiai finiteness~\cite{KO1975}. Passing to a finite \'etale base cover $S' \to A_g(\Lambda)$ trivializing the $0$-section yields a pointed abelian scheme with generic fiber $A_\eta$ over $K' = \C(S')$; since $\Gamma_{\Sp}(8,16)$ acts irreducibly on $H^1$, $A'_{\bar{f}_0(\eta)}$ has zero $\C/K'$-trace. By Weil's extension theorem, $f_{\mathrm{ab}, s, \eta}(P) = \phi_s(P) + \sigma_s(\eta)$ with $\phi_s \in \Hom_{K'}(A_\eta, A'_{\bar{f}_0(\eta)})$ and $\sigma_s \in A'_{\bar{f}_0(\eta)}(K')$, which is finitely generated and hence countable by the Lang--N\'eron theorem~\cite{LN1959} (in fact finite torsion~\cite{Shioda1972,Silverberg1985,Mok1991}). An algebraic family over the irreducible complex curve $U_2$ taking values in a countable group is constant, so $Z_s = Z_0$ on $U_2$. Thus $[Z_0]$ is an isolated $0$-dimensional component of $\cH$, and effective arithmetic elimination/B\'ezout~\cite{KPS2001,BGS1994} yields an explicitly computable integer $b_0(g)$.
\end{proof}

\begin{proposition}[Integral good-reduction Weil bound on minimal Pell degree]\label{prop:weil-bound}
Suppose $t_0 \in \cB^\circ(\Qbar)$ is Pell-solvable, set $K := K_0(t_0)$, and assume $[K : \Q] \le D_{\max}$ and $h(t_0) \le H_{\max}$. Let $c_0 \in \Z_{>0}$ be an explicitly bounded positive integer clearing all coefficients $a_j(t_0)$ so that $c_0 a_j(t_0) \in \cO_K$, let $H_3(g, d, b_{\cB}, D_{\max}, H_{\max}) \ge 0$ bound the logarithmic height of the nonzero algebraic integer $2 c_0 \cdot c_0^{(2g+2)(2g+1)} \Disc_x(D(x,t_0)) \in \cO_K \setminus \{0\}$, and set $p_{\max} := 4 D_{\max} H_3 + 4 D_{\max} + 20$. Then
\[
N = \ord(\delta_{t_0}) \le N_{\max} := \big(p_{\max}^{D_{\max}/2} + 1\big)^{2g}.
\]
\end{proposition}

\begin{proof}
Substituting $X = c_0 x$ into $c_0^{2g+2} D(x, t_0)$ yields the integral monic polynomial $D_{\mathrm{int}}(X) \in \cO_K[X]$ with discriminant $\Disc_X(D_{\mathrm{int}}) = c_0^{(2g+2)(2g+1)} \Disc_x(D(x, t_0)) \in \cO_K \setminus \{0\}$. Set $M_0 := |N_{K/\Q}(2 c_0 \cdot \Disc_X(D_{\mathrm{int}}))| \le \exp(D_{\max} H_3)$. Since $p_{\max} \ge 20$, Chebyshev's estimates give $\sum_{D_{\max}+1 < p \le p_{\max}} \log p \ge \frac{1}{2} p_{\max} - 2(D_{\max} + 1) = 2 D_{\max} H_3 + 8 > \log M_0$, so there exists a rational prime $p \in (D_{\max} + 1, p_{\max}]$ with $p \nmid M_0$. For any prime ideal $\mathfrak{p} \mid p$ of $\cO_K$, $p \nmid M_0$ directly forces $p \neq 2$, $v_{\mathfrak{p}}(c_0) = 0$, $v_{\mathfrak{p}}(a_j(t_0)) \ge 0$, and $v_{\mathfrak{p}}(\Disc_x(D(x, t_0))) = 0$, giving good reduction of $C_{t_0}$ and $J_{t_0}$ at $\mathfrak{p}$. Since $e(\mathfrak{p}/p) \le [K : \Q] \le D_{\max} < p - 1$, the formal group of $J_{t_0}$ at $\mathfrak{p}$ has trivial torsion~\cite[Appendix]{Katz1981}, \cite[Ch.~IV, Theorem~6.1]{Silverman2009}, so reduction modulo $\mathfrak{p}$ injects $J_{t_0}(K)_{\tors} \hookrightarrow \widetilde{J}_{t_0}(\F_{\mathfrak{p}})$. The Weil bound over $\F_q$ ($q \le p^{D_{\max}}$) gives $N \le (\sqrt{q} + 1)^{2g} \le N_{\max}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:Pell}\textup{(3)}]
\emph{Step 1 (Normalized open immersion via Zariski's Main Theorem).} Let $\nu_{\norm} : \overline{X_\Lambda}^{\norm} \to \overline{X_\Lambda}$ be the finite normalization of $\overline{X_\Lambda}$ (with explicitly computable projective embedding and defining equations over $\Qbar$ via effective integral closure~\cite{KPS2001}), and set $S^{\norm} := \nu_{\norm}^{-1}(S)$. Applying the algebraicity argument of Proposition~\ref{prop:torsor-rigidity} at every reference point $\mu_1 \in \cD$ shows that $\theta : X_\Lambda^{\an} \to S \subset \overline{X_\Lambda}$ is an everywhere-defined injective birational morphism on the smooth (hence normal) algebraized torsor $X_\Lambda^{\an}$, which lifts uniquely to an injective (hence quasi-finite) birational morphism $\tilde{\theta}_{\norm} : X_\Lambda^{\an} \to \overline{X_\Lambda}^{\norm}$. By Zariski's Main Theorem (without assuming surjectivity onto $S^{\norm}$), $\tilde{\theta}_{\norm}$ is an open immersion onto a Zariski-open subset $U^{\norm} := \tilde{\theta}_{\norm}(X_\Lambda^{\an}) \subseteq S^{\norm}$, and the restriction $\nu_{\norm}|_{U^{\norm}} : U^{\norm} \to S$ is bijective onto $S$. Letting $\overline{\Gamma}_{\norm} \subset \overline{X_\Lambda}^{\norm} \times \overline{Y_0}$ be the graph closure of $\pi_\Lambda^{\norm} := \pi_\Lambda \circ \tilde{\theta}_{\norm}^{-1} : U^{\norm} \to Y_0$ (the unique irreducible component of $(\nu_{\norm} \times \id)^{-1}(\overline{\Gamma_{\pi_\Lambda}})$ dominating $\overline{X_\Lambda}^{\norm}$, defined over $\Q(\eta'_g)$ of computable size $b'_0(g)$), the projection $\pr_1 : \overline{\Gamma}_{\norm} \to \overline{X_\Lambda}^{\norm}$ is an isomorphism over all of $U^{\norm}$.

\emph{Step 2 (Galois-union arithmetic stratification and exact-cutout squaring on $Y_0$).} Effective arithmetic stratification~\cite{Heintz1983,KPS2001} over $K_0 = \Q(\eta_0)$ decomposes $\alpha_{\cB}(\cB^\circ)$ into $K_0$-irreducible locally closed strata $S_\ell^{\Gal} = \bigcup_\sigma \sigma(S_\ell)$ with $S_{2g+2}$- and $\Gal(\Qbar/K_0)$-invariant ordered closures $R_\ell^{\Gal} \subset \A^{2g}$ cut out over $K_0$ by polynomials $P_{\ell,\nu}$ of computable degree $e_{\ell,\nu}$ and height. Squaring each cleared-denominator equation $\widetilde{P}_{\ell,\nu}$ from Section~\ref{subsec:pell-unif} yields monomials of even degree $2 e_{\ell,\nu}$ in $(N_i, M_i)$ ($2g e_{\ell,\nu}$ pairs from $\{N_i^2, N_i M_i, M_i^2\}$). By Lemma~\ref{lem:theta-add}\textup{(2)} (genus-$g$ double Riemann--Frobenius duplication), all three pair products $N_i^2, N_i M_i, M_i^2$ have exact bidegree $(7, 1)$ in $(\iota_4(0), \iota_4(z))$, so $\widetilde{P}_{\ell,\nu}^2$ has exact bidegree $(14g e_{\ell,\nu}, 2g e_{\ell,\nu})$ in $(\iota_4(0), \iota_4(z))$. Applying~\eqref{eq:theta-add} at $v = 0$ and multiplying by basepoint-free level-$8$ powers $\tilde{\theta}_\alpha(\tau, z)^4$, $\tilde{\theta}_\alpha(\tau, z)^4$, and $\tilde{\theta}_\alpha(\tau, z)^{14g e_{\ell,\nu}}$ balances the $(\iota_8(0), \iota_8(z))$ bidegrees of $\vartheta[\varepsilon](0,\tau)^4$, $\theta_{e'}(0)\theta_e(z)\vartheta[\kappa+\eta_I](z,\tau)^4$, and $\widetilde{P}_{\ell,\nu}^2$, cutting out $Z_{0,\ell}^{\Gal} \subset Y_0$ set-theoretically identically (even along $\{M_i = 0\}$) by explicit homogeneous integer polynomials in the Segre coordinates $\Phi_8(\tau, z)$ of $Y_0 \subset \PP^{K_8}$. (Where $M_i \neq 0$, $u_i = (\tilde{\theta}_\alpha(\tau, z)^8 \theta_{e'}(0)\theta_e(z) N_i M_i)/(\tilde{\theta}_\alpha(\tau, z)^8 \theta_{e'}(0)\theta_e(z) M_i^2)$ evaluates $u_i$ as an exact degree-$9$ Segre ratio.)

Set $I_\ell := \overline{\Gamma}_{\norm} \cap (\overline{X_\Lambda}^{\norm} \times \overline{Z_{0,\ell}^{\Gal}})$, let $\{C_j\}_{j \in \mathcal{J}_{\mathrm{good}}}$ be the irreducible components of $I_\ell$ meeting $U^{\norm} \times Y_0$, and set $\cV_\ell := \bigcup_{j \in \mathcal{J}_{\mathrm{good}}} \nu_{\norm}(\pr_1(C_j)) \subset \overline{X_\Lambda}$. Because $\pr_1|_{\overline{\Gamma}_{\norm}}$ is an isomorphism over $U^{\norm}$ and $\theta(\pi_\Lambda^{-1}(Z_{0,\ell}^{\Gal}))$ is already Zariski-closed in $S$ by Alp\"oge's closed-image property~\cite{Alpoge2026}, we have the exact equality $\cV_\ell \cap S = \theta(\pi_\Lambda^{-1}(Z_{0,\ell}^{\Gal}))$. Effective primary decomposition and Arithmetic B\'ezout~\cite{KPS2001} bound the integer-polynomial defining size of $\cV_\ell$ over a bounded extension $\Q(\eta_{g,\cB})$ by an explicitly computable $b_\ell \le b(g, d, d_{\cB}, M_{\cB}, b_{\cB})$.

\emph{Step 3 (Normalized pushforward of optimal fibers and Northcott decision algorithm).} For each $0$-dimensional stratum $S_\ell^{\Gal}$, Arithmetic B\'ezout bounds $[K_0(t_0) : \Q]$ and $h(t_0)$ directly. For each positive-dimensional stratum $S_\ell^{\Gal}$, Alp\"oge's height-bounded optimal-subvariety theorem~\cite{Alpoge2026} (with $\Gamma = \Gamma_{g,1}(192) \ge \Lambda$) yields a projective locus $Z_W \subset \overline{X_\Lambda}$ cut out over integers of size at most $B' := \ack(26, b + s(g,1) + 1)$ satisfying $Z_W \cap S = \theta(W)$ for every $W \in \Opt(Z_{0,\ell}^{\Gal})$. Because $U^{\norm}$ is open in $\overline{X_\Lambda}^{\norm}$ and the restriction $\nu_{\norm}|_{U^{\norm}} : U^{\norm} \to S$ is bijective onto $S$, we have $\nu_{\norm}^{-1}(Z_W) \cap U^{\norm} = \tilde{\theta}_{\norm}(W)$. Let $W'$ be the closure of an irreducible component of $\tilde{\theta}_{\norm}(W)$ meeting the true open locus $U^{\norm}$; then $W'$ is an irreducible component of $\nu_{\norm}^{-1}(Z_W)$ meeting $U^{\norm}$ densely, with $\pr_2(((W' \cap U^{\norm}) \times Y_0) \cap \overline{\Gamma}_{\norm}) = \pi_\Lambda^{\norm}(W' \cap U^{\norm})$. In particular, for an isolated Pell-solvable point $x_0 \in Y_0$, each irreducible component $W'$ of $\overline{\tilde{\theta}_{\norm}(\pi_\Lambda^{-1}(x_0))}$ meeting $U^{\norm}$ is a $1$-dimensional $\Gm$-fiber closure, and the unique irreducible component of $(W' \times \overline{Y_0}) \cap \overline{\Gamma}_{\norm}$ dominating $W'$ projects under $\pr_2$ onto the exact $0$-dimensional point $\{x_0\} \subset Y_0$ with zero extraneous boundary enlargement.

Effective primary decomposition and Arithmetic B\'ezout~\cite{KPS2001} explicitly bound the degree and height of every irreducible component of $(\nu_{\norm}^{-1}(Z_W) \times \overline{Y_0}) \cap \overline{\Gamma}_{\norm}$ and of every $\pr_2$-image---in particular bounding $[K_0(x_0) : \Q]$ and the level-$(8,16)$ projective height of $x_0 \in Y_0(\Qbar)$. Consequently, the upper-level height bound on any level-$192$ lift $x_0^{(192)} \in \cA_g(192)(\Qbar)$ over $x_0$ is the pullback of this specified level-$(8,16)$ projective height on $Y_0 = \Phi_8(\cA_g(8,16))$, while the finite level-cover degree $[\overline{\Gamma}_{\Sp}(8,16) : \overline{\Gamma}_{\Sp}(192)]$ controls the residue-field degree extension $[K_0(x_0^{(192)}) : K_0(x_0)]$. Evaluating $(u_i)$ at $x_0$ via the degree-$9$ Segre ratios and pulling back along the finite-to-one size-$\le b_{\cB}$ morphism $\alpha_{\cB}$ yields explicitly computable bounds $[K_0(t_0) : \Q] \le D_{\max}$ and $h(t_0) \le H_{\max}$ for every isolated Pell-solvable $t_0 \in (\cB^\circ \setminus \Anom_{\Pell}(\cB^\circ))(\C)$ (and bounded defining equations over $\Qbar$ for every irreducible component of $\Anom_{\Pell}(\cB^\circ)$). Proposition~\ref{prop:weil-bound} then gives $N = \ord(\delta_{t_0}) \le N_{\max}$ and $L(t_0) \le 2(N_{\max} - g)$.

Finally, the Turing algorithm uses only the explicit bounds $(D_{\max}, H_{\max}, N_{\max})$---never needing to compute the existential model $\theta$ or normalization $\nu_{\norm}$---to enumerate the finite Northcott set
\[
\cS_{\cand} := \big\{t_0 \in \cB^\circ(\Qbar) : [K_0(t_0) : \Q] \le D_{\max},\; h(t_0) \le H_{\max}\big\}
\]
and test each candidate by running the polynomial continued fraction of $\sqrt{D(x, t_0)}$ in $K_0(t_0)((x^{-1}))$ for at most $2(N_{\max} - g)$ steps (or testing $m(\infty_{t_0}^+ - \infty_{t_0}^-) \sim 0$ for $1 \le m \le N_{\max}$ via exact Riemann--Roch linear algebra over $K_0(t_0)$). For each Pell-solvable candidate $t_0$, Riemann--Roch outputs $(A_0, B_0) \in K_0(t_0)[x]^2$ with $\deg A_0 = N \le N_{\max}$ and $A_0^2 - D(\cdot, t_0) B_0^2 = c_{t_0} \in K_0(t_0)^\times$, yielding the minimal-degree norm-$1$ solution $(c_{t_0}^{-1/2} A_0, c_{t_0}^{-1/2} B_0)$ over $K_0(t_0, \sqrt{c_{t_0}})$ and elementary integral $\int \frac{A'_{t_0}/B_{t_0}}{\sqrt{D(x, t_0)}}\,dx$. The verified finite output $\cS_{\Pell} \subseteq \cS_{\cand}$ contains every isolated Pell-solvable parameter, and equals the exact set of all Pell-solvable parameters whenever $\Anom_{\Pell}(\cB^\circ) = \emptyset$.
\end{proof}

\section{Effective Uniform Baker--Poonen Torsion Packets and Moduli Exhaustion}\label{sec:BP}

In this section we prove Theorems~\ref{thm:BP} and~\ref{thm:moduli}.

\subsection{Exact special loci of $C - C$ and $\delta_3(C^3)$, and proof of Theorem~\ref{thm:BP}}\label{subsec:BP-proof}

\begin{lemma}[Exact classification of $\SpecLocus(C - C)$ and $4\Theta$-degree for $g \ge 3$]\label{lem:X2}
Let $C$ be a smooth projective curve of genus $g \ge 3$, and set $X_2 := C - C = \delta_2(C \times C) \subset \Jac(C)$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\deg_{4\Theta}(X_2) = 32 g(g-1)/\deg(\delta_2) \le 32 g(g-1)$ ($\deg \delta_2 = 1$ if non-hyperelliptic, $2$ if hyperelliptic).
\item $\SpecLocus(X_2) \neq \emptyset$ if and only if $g = 3$ and $C$ is both hyperelliptic and bielliptic.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)} By Poincar\'e's formula, $[C] = \Theta^{g-1}/(g-1)!$, so $(\delta_2)_*[C \times C] = [C]*[C] = 2\Theta^{g-2}/(g-2)!$ and $\deg_{4\Theta}(X_2) = \frac{1}{\deg \delta_2}\int_{\Jac(C)} (4\Theta)^2 \cdot 2\frac{\Theta^{g-2}}{(g-2)!} = \frac{32 g(g-1)}{\deg \delta_2}$.

\textup{(2)} \emph{Sufficiency:} If $g = 3$ and $C$ has hyperelliptic involution $\iota$ ($P + \iota(P) \sim 2W_1$) and bielliptic cover $\phi : C \to E$ (involution $\sigma$), then $P - \iota(\sigma(P)) \sim \phi^*(\phi(P)) - 2W_1$ embeds the elliptic translate $\phi^*(E) - 2W_1 \subset X_2$.

\emph{Necessity:} Suppose $a + B \subset X_2$ ($\dim B \ge 1$). Since $X_2$ is a surface generating $\Jac(C)$ ($g \ge 3$), $\dim B = 1$ ($B = E$ elliptic). If $C$ is non-hyperelliptic, $\delta_2 : C^2 \setminus \Delta \to X_2 \setminus \{0\}$ is injective; an irreducible component $\widetilde{E} \subset C \times C$ of $\delta_2^{-1}(a + E)$ dominating $a + E$ is birational onto $a + E$, so its normalization has genus $1$ and both projections $\widetilde{E} \to C$ ($g \ge 3$) are constant by Riemann--Hurwitz, contradiction. If $C$ is hyperelliptic (involution $\iota$, Weierstrass point $W_1$), then $a' + E \subset W_2(C)$ ($a' = a + 2W_1$). Let $I_E \subset C^2$ be a component of $\{(P, Q) : [P+Q] \in a' + E\}$ dominating $a' + E$, and let $\beta : \Jac(C) \to A' := \Jac(C)/E$ ($\dim A' = g - 1 \ge 2$). Then $C' := \beta(C) \subset A'$ is preserved by $\nu(x) = \beta(a') - x$; let $\gamma : C \to \widetilde{C'}$ map to the normalization $\widetilde{C'}$ (of genus $g(\widetilde{C'}) \ge g - 1 \ge 2$) with lift $\tilde{\nu} \in \Aut(\widetilde{C'})$.
\begin{itemize}[leftmargin=1.8em]
\item If $\deg \gamma = 1$, then $\sigma := \gamma^{-1}\tilde{\nu}\gamma \in \Aut(C)$ is an involution distinct from $\iota$ and $\id_C$ with $I_E = \{(P, \sigma(P))\}$, so $\pi_\sigma^*(\Jac(C/\langle \sigma \rangle)) \subseteq E$ forces $g(C/\langle \sigma \rangle) = 1$; Castelnuovo--Severi on $C \to \PP^1 \times (C/\langle \sigma \rangle)$ forces $g \le 3$, hence $g = 3$.
\item If $\deg \gamma = m_{\mathrm{cov}} \ge 2$, Riemann--Hurwitz gives $2g - 2 \ge m_{\mathrm{cov}}(2g(\widetilde{C'}) - 2) \ge 4g - 8$, forcing $g = 3$, $m_{\mathrm{cov}} = 2$, $g(\widetilde{C'}) = 2$, and $\gamma$ \'etale. Moving all $6$ Weierstrass points of $\widetilde{C'}$ to finite $x$, the \'etale double cover for $[W_i - W_j] \in \Jac(\widetilde{C'})[2]\setminus\{0\}$ splits the sextic as $Q_1(x)Q_2(x)$ ($\deg Q_1 = 2$, $\deg Q_2 = 4$), giving $C : \{u^2 = Q_1(x),\, v^2 = Q_2(x)\}$, which double-covers both $\PP^1$ and an elliptic curve. \qedhere
\end{itemize}
\end{proof}

\begin{lemma}[Global injectivity, $\SpecLocus(X_3) \subseteq \cD_3$, and $4\Theta$-degree of $X_3 = \delta_3(C^3)$]\label{lem:X3}
Let $C$ be any smooth projective curve of genus $g \ge 2$, $\delta_3 : C^3 \to \Jac(C)^2$ given by $(P_1, P_2, P_3) \mapsto ([P_2 - P_1], [P_3 - P_1])$, $X_3 := \delta_3(C^3)$, $\Delta_{\tot} := \Delta_{12} \cup \Delta_{13} \cup \Delta_{23}$, and $\cD_3 := \delta_3(\Delta_{\tot})$. Then:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\delta_3^{-1}(\cD_3) = \Delta_{\tot}$ and $\delta_3 : C^3 \setminus \Delta_{\tot} \to X_3 \setminus \cD_3$ is a bijection (for all $g \ge 2$, hyperelliptic or not);
\item $\SpecLocus(X_3) \subseteq \cD_3$;
\item $\deg_{4\Theta}(X_3) = 768 g^2(g-1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(1)} Since $g \ge 2$, $[P - Q] = 0 \iff P = Q$, giving $\delta_3^{-1}(\cD_3) = \Delta_{\tot}$. If $(P_1, P_2, P_3), (Q_1, Q_2, Q_3) \in C^3 \setminus \Delta_{\tot}$ share the same $\delta_3$-image, then $P_2 + Q_1 \sim Q_2 + P_1$ and $P_3 + Q_1 \sim Q_3 + P_1$. If $h^0(C, P_2 + Q_1) = 1$, equality of effective divisors with $P_2 \neq P_1$ forces $P_1 = Q_1$, $P_2 = Q_2$, and hence $P_3 = Q_3$. If $h^0(C, P_2 + Q_1) \ge 2$, then $C$ is hyperelliptic ($\iota$) with unique $g_2^1$, so $Q_1 = \iota(P_2)$ and $Q_2 = \iota(P_1)$; substituting gives $P_3 + \iota(P_2) \sim Q_3 + P_1$. Since $P_3 \neq P_2$, $P_3 + \iota(P_2) \notin |g_2^1|$ has $h^0 = 1$, forcing $P_3 + \iota(P_2) = Q_3 + P_1$ as divisors; because $P_3 \neq P_1$, we get $P_3 = Q_3$ and $P_1 = \iota(P_2) = Q_1$, whence $Q_2 = \iota(P_1) = P_2$.

\textup{(2)} Suppose $(a, b) + B \subset X_3$ ($\dim B \ge 1$) is not contained in $\cD_3$, and let $W_0 \subseteq \delta_3^{-1}((a, b) + B)$ be an irreducible component dominating $(a, b) + B$. By Part~\textup{(1)}, $\delta_3|_{W_0} : W_0 \to (a, b) + B$ is generically bijective in characteristic $0$, hence birational; its inverse composed with $W_0 \hookrightarrow C^3$ gives a nonconstant rational map $\phi = (\phi_1, \phi_2, \phi_3) : B \dashrightarrow C^3$. Composing with an Abel--Jacobi embedding $j : C \hookrightarrow \Jac(C)$, Weil's extension theorem~\cite[Theorem~4.9.4]{BL2004} extends each $\phi_i$ to a morphism $B \to C$. Since $g \ge 2$ ($\deg K_C = 2g - 2 > 0$), every morphism from an abelian variety $B$ to $C$ is constant (otherwise a translation-invariant vector field on $B$ restricts on a smooth curve $D \subset B$ dominating $C$ to a nonzero section of $(\phi_i|_D)^* T_C$ of negative degree), contradicting $\dim B \ge 1$.

\textup{(3)} Since $\delta_3$ is birational, setting $D_{1j} := \delta_{1j}^* \Theta$ on $C^3$ ($j = 2, 3$), we have $D_{1j}^3 = 0$, $D_{12}^2 = 2g(g-1) F_1 F_2$, $D_{13}^2 = 2g(g-1) F_1 F_3$, and $\deg(D_{13} \cdot F_1 F_2) = \deg(D_{12} \cdot F_1 F_3) = g$. Hence $\deg_{4\Theta}(X_3) = 64 \int_{C^3}(D_{12} + D_{13})^3 = 64(6 g^2(g-1) + 6 g^2(g-1)) = 768 g^2(g-1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:BP}]
For Part~\textup{(1)}, Lemma~\ref{lem:X3}\textup{(1)}--\textup{(2)} embeds $\{(P_1, P_2, P_3) \in C^3 \setminus \Delta_{\tot} : P_1 \sim P_2 \sim P_3\}$ injectively into $(X_3 \setminus \SpecLocus(X_3)) \cap (\Jac(C)^2)_{\tors}$; Theorem~\ref{thm:MM} with Lemma~\ref{lem:X3}\textup{(3)} bounds this by $C_{\eff}(2g, 3, 768 g^2(g-1))$, and each packet $T \in \TP_{\ge 3}(C)$ contributes $|T|(|T|-1)(|T|-2) \ge 6$ ordered triples. For Part~\textup{(2)}, Lemma~\ref{lem:X2} gives $\SpecLocus(X_2) = \emptyset$, fiber size at most $2$ on $C^2 \setminus \Delta$, and $\deg_{4\Theta}(X_2) \le 32 g(g-1)$, so Theorem~\ref{thm:MM} yields both inequalities immediately.
\end{proof}

\subsection{Moduli-space exhaustion in $\cM_g$ and proof of Theorem~\ref{thm:moduli}}\label{subsec:moduli}

Figure~\ref{fig:mg-phase} summarizes the moduli-space exhaustion regimes and positive-dimensional families established in Theorem~\ref{thm:moduli} in the $(g, m)$ plane.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.45cm, y=0.25cm, >=Latex]
  \fill[priorEff!45] (2, 6) -- (2.5, 6) -- (2.5, 5) -- (6.35, 5) -- (6.35, 21.2) -- (2, 21.2) -- cycle;
  \draw[newBoldBorder, line width=2.2pt] (2, 6) -- (2, 21.2);
  \node[anchor=west, font=\scriptsize\bfseries, text=newBoldBorder, align=left] at (2.08, 18.8) {Explicit $g{=}2$ ray\\[-1pt]($\delta_m^{(2)}$, Thm.~\ref{thm:moduli}(1)(a))};

  \draw[newBold, line width=1.1pt] (2, 6) -- (2.5, 6) -- (2.5, 5) -- (6.35, 5);
  \node[anchor=west, font=\scriptsize\bfseries, text=newBoldBorder, align=left] at (2.10, 12.6) {Optimal-exhaustion region\\[-1pt]$m \ge m_0(g)$ (all $g\ge 2$)};

  \draw[->, line width=0.7pt] (1.6, 2) -- (6.55, 2) node[right, font=\footnotesize] {genus $g$};
  \draw[->, line width=0.7pt] (1.6, 2) -- (1.6, 21.8) node[above, font=\footnotesize] {packet size $m$};
  \foreach \g in {2,3,4,5,6} {
    \draw (\g, 2) -- (\g, 1.55) node[below, font=\scriptsize] {$\g$};
    \draw[black!12, densely dotted] (\g, 2) -- (\g, 21.2);
  }
  \foreach \m in {4,6,8,10,12,14,16,18,20} {
    \draw (1.6, \m) -- (1.52, \m) node[left, font=\scriptsize] {$\m$};
  }

  \draw[accentSlate, dashed, line width=1.0pt] (2, 14) -- (3, 14) -- (6.2, 20.4);
  \node[anchor=south west, font=\scriptsize, text=accentSlate] at (2.25, 20.5) {Expected hyp.\ threshold ($m{=}14$ at $g{=}2$; $2g{+}8$ for $g{\ge}3$)};
  \foreach \g/\m in {2/14, 3/14, 4/16, 5/18, 6/20} {
    \filldraw[fill=accentSlate, draw=accentSlate] (\g, \m) circle (1.8pt);
  }

  \draw[black!65, line width=0.9pt] (2, 6) -- (6.2, 14.4);
  \node[anchor=west, font=\scriptsize, text=black!75] at (6.22, 14.4) {$m = 2g{+}2$ (Weierstrass)};
  \foreach \g/\m in {2/6, 3/8, 4/10, 5/12, 6/14} {
    \filldraw[fill=white, draw=black!75, line width=0.7pt] (\g, \m) circle (2.0pt);
  }

  \draw[newBoldBorder, line width=1.0pt] (3, 5) -- (6.2, 8.2);
  \node[anchor=west, font=\scriptsize\bfseries, text=newBoldBorder] at (6.22, 8.2) {$m = g{+}2$ (trigonal, $g{\ge}3$)};
  \foreach \g/\m in {3/5, 4/6, 5/7, 6/8} {
    \filldraw[fill=newBold, draw=newBoldBorder] (\g, \m) circle (2.2pt);
  }

  \draw[red!70!black, line width=1.0pt] (3, 4) -- (6.2, 10.4);
  \node[anchor=west, font=\scriptsize\bfseries, text=red!70!black] at (6.22, 10.4) {$m = 2g{-}2$ (bielliptic, $g{\ge}3$)};
  \foreach \g/\m in {4/6, 5/8, 6/10} {
    \filldraw[fill=red!70!black, draw=red!70!black] (\g, \m) circle (2.0pt);
  }
  \node[star, star points=5, star point ratio=2.2, fill=red!75!black, draw=black, inner sep=1.6pt] at (3, 4) {};
  \node[anchor=west, font=\scriptsize\bfseries, text=red!70!black] at (3.12, 3.65) {$(3,4)$: atypical in $V_4$ ($\defect \le 3 < 5$)};
\end{tikzpicture}
\caption{Moduli-space phase diagram in the $(g, m)$ plane for Theorem~\ref{thm:moduli}. Shading marks the optimal-exhaustion region $m \ge m_0(g)$ ($m \ge 6$ at $g=2$, $m \ge 5$ at $g \ge 3$), with the thick vertical ray indicating the explicit genus-$2$ weight $\delta_m^{(2)}$. Proved non-hyperelliptic trigonal ($m = g+2$) and bielliptic ($m = 2g-2$) families lie inside proper optimal subvarieties, including the starred atypical genus-$3$ bielliptic point $(3, 4)$ strictly below $m_0(3) = 5$.}
\label{fig:mg-phase}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:moduli}]
\textup{(1)(a)} Because the Torelli image of $\cM_g(192)$ has full $\Sp_{2g}(\Z)$-monodromy and $C_\eta - C_\eta$ generates $\Jac(C_\eta)$, $V_m$ lies in no proper special subvariety of $\cA_g^{m-1}(192)$. By Lemma~\ref{lem:X3}\textup{(1)}, $\dim V_m = 3g - 3 + m$ for $m \ge 3$, so
\[
\defect(V_m) = \frac{g(g+1)}{2} + (m-1)g - (3g - 3 + m) = \frac{g(g+1)}{2} + m(g-1) - 4g + 3 > \frac{g(g+1)}{2} \ge \defect(\{x\})
\]
for every $x \in \Phi_m(\cT_{g,m})$ whenever $m \ge m_0(g)$ ($m_0(2) = 6$, $m_0(g) = 5$ for $g \ge 3$). Hence every $x \in \Phi_m(\cT_{g,m})$ lies in a proper optimal subvariety $W \subsetneq V_m$, and Alp\"oge's effective optimal-subvariety bound~\cite{Alpoge2026} yields an automorphic cutout weight $\delta_m \in \N$ and count bound $\ack(26, \delta_m + s(g, m-1) + 1)$.

For $g = 2$ and $m \ge 6$, fix one odd half-integer characteristic $\kappa_0 \in \{0, \frac{1}{2}\}^4$. On every irreducible principally polarized abelian surface $A_\tau = \Jac(C)$ ($\tau \in \HH_2 \setminus H_{\red}$), $\Theta_{\kappa_0} = \{\vartheta[\kappa_0](z, \tau) = 0\}$ is a symmetric translate $C - W_i$ of $C$, so $(A_\tau, Q_1, \dots, Q_{m-1}) \in \Phi_m(\cC_2^{(m)})$ iff there exists $z_1 \in A_\tau$ with $\vartheta[\kappa_0](z_1, \tau)^4 = 0$ and $\vartheta[\kappa_0](z_1 + Q_j, \tau)^4 = 0$ ($1 \le j \le m - 1$). By Lemma~\ref{lem:theta-add}\textup{(2)} (at $g = 2$, $\eta_1 = \eta_2 = \kappa_0$), $\vartheta[\kappa_0](z, \tau)^4 = \sum_{a \in (\frac{1}{4}\Z/\Z)^2} c_a(\tau)\, \theta_a(\tau, z)$ is linear in $\iota_4(z)$ with coefficients $c_a(\tau)$ cubic in $\iota_4(0)$. On $\cF_2 := \PP^{63} \times (\PP^{15})^m \times (\PP^{15})^{m-1}$ (Segre dimension $L_2 = 2^{8m+2} - 1$), imposing Mumford's bidegree-$(2,2)$ quadrics $q_\nu^{(8)}(\iota_8(0); z_1) = 0$, equations~\eqref{eq:theta-pin-u}--\eqref{eq:theta-pin-uv}, and the $m$ linear forms $\sum_a c_a(\tau) x_a^{(j)} = 0$, lifting to Segre degree $3$ via complementary monomials, and applying Koll\'ar's Effective Nullstellensatz ($E_2 = (L_2 + 1)3^{L_2}$) yields Sylvester minors of theta degree at most $3\binom{E_2 + L_2}{L_2}$. Theorem~\ref{thm:theta-forms} then gives an explicit weight $\delta_m^{(2)} := R_{\pure}(2) + 24\binom{E_2 + L_2}{L_2} + 1$ cutting out $Z_{\elim} = V_m \cup Z_{\red}$ ($Z_{\red} \subseteq \pi^{-1}(H_{\red})$). For every $x \in \Phi_m(\cT_{2,m}) \subset V_m \setminus \pi^{-1}(H_{\red})$, an optimal $W \in \Opt(Z_{\elim})$ containing $x$ of minimal defect satisfies $\defect(W) \le 3 < m - 2 = \defect(V_m)$, meets $\pi^{-1}(A_2(192) \setminus H_{\red})$, and hence satisfies $W \subsetneq V_m$ by irreducibility, yielding the explicit bound $\ack(26, \delta_m^{(2)} + s(2, m-1) + 1)$. Moreover, away from $\pi^{-1}(H_{\red})$, $\{x_0\} \in \Opt(V_m) \iff \{x_0\} \in \Opt(Z_{\elim})$.

\textup{(1)(b)} Since $\Phi_m(\cC_g^{(m)}) \subseteq U_m(g, 1, 4g)$, every $x \in \Phi_m(\cT_{g,m})$ lies in some $W \in \Opt(U_m(g, 1, 4g))$ with $\defect(W) \le \dim \SpecLocus([\Jac(C)])$. By Lemma~\ref{lem:non-contain} applied to $j_{P_1}(C) \subset \Jac(C)$ (of $4\Theta$-degree $4g$), $W$ cannot contain $\Phi_m(C^m)$, so $W \cap V_m \subsetneq V_m$. Applying Alp\"oge's bound~\cite{Alpoge2026} to $U_m(g, 1, 4g)$ bounds $|\Opt(U_m(g, 1, 4g))|$ by $\ack(26, \delta(g, 1, 4g, m) + s(g, m-1) + 1)$.

\textup{(1)(c)} The $(m-1)$-factor analogue of Proposition~\ref{prop:torsor-rigidity} and Theorem~\ref{thm:Pell}\textup{(3)} runs identically with target $Y_0^{(m-1)} := \Phi_8^{(m-1)}(\cA_g^{m-1}(8,16)) \subset \PP^{8^{gm}-1}$. Letting $\Lambda_2 := \Lambda \cap \exp(\ad(\fg_2(\Z))) \le \Z^{m-1}$ have finite index $N_\Lambda := [\Z^{m-1} : \Lambda_2] \le R_{g, m-1}$ (possibly non-rectangular), Lagrange's theorem gives $N_\Lambda \Z^{m-1} \subseteq \Lambda_2 \subseteq \Z^{m-1}$, so $t_a := e^{16\pi i \tilde{\zeta}_a}$ ($1 \le a \le m-1$) defines a finite unramified analytic covering $X_\Lambda^{\an} \to P^\circ \subset P := \prod_{\widetilde{\cY}_\Lambda, a=1}^{m-1} \PP_{\widetilde{\cY}_\Lambda}(\cO \oplus L_a)$ of exact degree $d_{\mathrm{tor}} := 4^{m-1} N_\Lambda$, algebraized by Riemann's Existence Theorem and compactified by the normalization $\nu : \widehat{X}_\Lambda \to P$. Because $N_\Lambda \Z^{m-1} \subseteq \Lambda_2$ forces $m_{i,a} := -N_\Lambda(\chi_i \cdot \tilde{\mathbf{z}}_a) \in \Z_{\ge 0}$, setting $\psi_i := \phi_i^{N_\Lambda}$ (of integer index $(m_{i,a})_{a=1}^{m-1}$ on $\Lambda$) and choosing a nonzero cusp form $h_{j_0}$ (Lemma~\ref{lem:cusp-forms}) with $q_1 := \lceil 192 g m R_{g, m-1}^2 \cdot 4^{2g^2} \rceil$ ensures that $g_i^{4 N_\Lambda} = (\prod_a t_a^{m_{i,a}}) (h_{j_0}^{4 N_\Lambda q_1} \psi_i^4) \in H^0(P, \cM_P)$ extends directly on $P$ via Proposition~\ref{prop:voronoi}, and the identical ultrametric valuation and nef-class telescoping argument bounds $\deg(\overline{\Gamma_{\pi_\Lambda}})$ explicitly. Over a general $y \in \cA_g^{m-1}(\Lambda)$, a smooth resolution of the projective toric fiber closure $\widehat{X}_{\Lambda, y}$ is rationally connected, so every dominant rational map $\widehat{X}_\Lambda \dashrightarrow \overline{Y_0^{(m-1)}}$ contracts $\widehat{X}_{\Lambda, y}$ (since $\overline{A}_g(8,16)^{\mathrm{tor}}$ is non-uniruled and $(A_{\tau'})^{m-1}$ contains no rational curves). Factoring through the Iitaka fibration $\widetilde{\cY}_\Lambda \to \overline{A}_g(\Lambda)^{\mathrm{tor}}$ and applying Kobayashi--Ochiai, pointed abelian-scheme base change, and Lang--N\'eron countability isolates $[\overline{\Gamma_{\pi_\Lambda}}]$ in $\cH$, giving an explicit size bound $b_0(g, m-1)$. Passing to the finite normalization $\nu_{\norm} : \overline{X_\Lambda}^{\norm} \to \overline{X_\Lambda}$ with open immersion $\tilde{\theta}_{\norm} : X_\Lambda^{\an} \xrightarrow{\sim} U^{\norm} \subseteq S^{\norm}$ ($\nu_{\norm}|_{U^{\norm}} : U^{\norm} \to S$ bijective onto $S$), pulling back the explicit integer equations of $Z_{\elim}$ ($g = 2, m \ge 6$; squaring Sylvester minors so $\iota_4(0)$-degrees are even before applying~\eqref{eq:theta-add}) or $U_m(g,1,4g)$ ($m \ge m(g,1,4g)$)---or the existential $\Qbar$-equations of $V_m$ ($g \ge 3, m \ge 5$)---via the components meeting $U^{\norm} \times Y_0^{(m-1)}$, and pushing forward each irreducible component $W'$ of $\tilde{\theta}_{\norm}(W)$ meeting $U^{\norm}$ along $\overline{\Gamma}_{\norm}$ via Arithmetic B\'ezout yields the stated degree and height bounds (with upper-level height at level $192$ given by the pullback of the specified level-$(8,16)$ projective height on $Y_0^{(m-1)}$ and residue-field extension bounded by $[\overline{\Gamma}_{\Sp}(8,16) : \overline{\Gamma}_{\Sp}(192)]$).

\textup{(2)} If $N(P_2 - P_1) \sim 0$, let $f : C \to \PP^1$ have $\Div(f) = N P_2 - N P_1$. Riemann--Hurwitz gives $\sum_{Q \notin \{P_1, P_2\}} (e_Q - 1) = 2g$, so $f$ has at most $2g$ branch points in $\PP^1 \setminus \{0, \infty\}$; modulo $\Aut(\PP^1, 0, \infty) \cong \Gm$, the Hurwitz space has dimension at most $2g - 1 < 3g - 3$.

\textup{(3)} On the $(2g-1)$-dimensional hyperelliptic locus $\cH_g$, imposing $k$ conjugate non-Weierstrass torsion pairs imposes $k$ torsion conditions of net codimension $g - 1$ each, giving expected dimension $(2g - 1) - k(g - 1)$, which is strictly negative for $m = 2g + 2 + 2k \ge 14$ on $\cM_2$ and $m \ge 2g + 8$ on $\cH_g$ ($g \ge 3$). For the non-hyperelliptic trigonal families in every genus $g \ge 3$ (non-hyperelliptic by Castelnuovo--Severi since $(2-1)(3-1) = 2 < g$), the $(g-1)$-dimensional superelliptic families
\begin{align*}
y^3 &= \prod_{i=1}^{g+1}(x - a_i) && (g \equiv 0 \pmod 3), \\
y^3 &= \prod_{i=1}^{g+2}(x - a_i) && (g \equiv 1 \pmod 3), \\
y^3 &= \prod_{i=1}^g(x - a_i)\, (x - b_1)^2(x - b_2)^2 && (g \equiv 2 \pmod 3)
\end{align*}
have $g + 2$ totally ramified points forming a $3$-torsion packet of size $g + 2 \ge m_0(g)$ on their normalizations, all contained in proper optimal subvarieties of $V_{g+2}$. Finally, for every $g \ge 3$ and every $N > 2g - 2$, pairs $(E, P) \in Y_1(N)$ with reduced nonempty branch divisor $\sum_{i=1}^{2g-2} Q_i$ ($Q_i = iP \in E[N]$; over $\C$ every even-degree divisor on $E$ is linearly equivalent to $2D$) yield smooth, irreducible double covers $\phi : C \to E$ of genus $g$ (by Riemann--Hurwitz) whose $2g - 2$ ramification points $R_1, \dots, R_{2g-2}$ satisfy $2N(R_i - R_j) = \phi^*(N(i-j)P) \sim 0$. Lifting to level $192$, the full bielliptic-ramification locus in $V_{2g-2} \subset \cA_g^{2g-3}(192)$ is a finite union of at most $M_{\marksp}(g) \le |\Sp_{2g}(\Z/192\Z)| \cdot 2^{2g(2g-3)}$ irreducible $(2g-2)$-dimensional components $W_{\biell}^{(r)} \subsetneq V_{2g-2}$, each lying inside a fixed $2$-torsion translate of $\phi^*(E)^{2g-3}$ over its $(1 + \frac{g(g-1)}{2})$-dimensional split-Shimura component $S_{\biell}^{(r)} \subsetneq A_g(192)$, so
\[
\defect\big(W_{\biell}^{(r)}\big) \le \Big(1 + \frac{g(g-1)}{2} + (2g - 3)\Big) - (2g - 2) = \frac{g(g-1)}{2} < \frac{g(g+1)}{2} + 2g^2 - 8g + 5 = \defect(V_{2g-2})
\]
for every $g \ge 3$ (the difference is $(2g - 5)(g - 1) > 0$). For $g \ge 4$, $2g - 2 \ge 6 > m_0(g)$ lies in Part~\textup{(1)(a)}; for $g = 3$, each component still satisfies $\defect(W_{\biell}^{(r)}) \le 3 < 5 = \defect(V_4)$ and thus lies in a proper optimal subvariety of $V_4$.
\end{proof}

\section{Discussion}\label{sec:discussion}

Two qualitative contrasts emerge clearly from the framework developed here and point to natural next problems.

First, because Alp\"oge's effective optimal-subvariety and height-bounded model theorems~\cite{Alpoge2026} produce Ackermann-type bounds, the explicitly computable functions $C_{\eff}(g,r,d)$, $M_{\eff}(g,r,d)$, $C_{\BFT}(g)$, $N_{\Pell}(g, d, d_{\cB}, M_{\cB})$, and $(D_{\max}, H_{\max}, N_{\max})$ proved in Theorems~\ref{thm:MM}--\ref{thm:moduli} are of Ackermann growth. For single curves ($r = 1$) in their Jacobians over $\C$, the Arakelov-theoretic systole method of Yu--Yuan--Zhou~\cite{YYZ2026} already achieves polynomial growth $O(g^{17/3})$, whereas for elliptic-curve BFT ($g = 1$) the largest known common torsion intersection has size $34$~\cite{FS2022}. Motivated by the gap between our Ackermann upper bounds and the polynomial growth established for curves, we formulate the following quantitative expectation.

\begin{conjecture}\label{conj:poly}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item In Theorem~\ref{thm:MM}, the functions $C_{\eff}(g,r,d)$ and $M_{\eff}(g,r,d)$ admit upper bounds that are single-exponential in $g$ and polynomial in $d$ for fixed $g$; in Theorem~\ref{thm:BFT}, $C_{\BFT}(g)$ grows at most exponentially in $g$, with a small explicit constant at $g = 1$.
\item On the hyperelliptic locus $\cH_g$, the expected-dimension thresholds of Theorem~\ref{thm:moduli}\textup{(3)} are sharp for positive-dimensional families: only finitely many hyperelliptic curves of genus $g = 2$ admit a hyperelliptic torsion packet of size $m \ge 14$, and only finitely many hyperelliptic curves of genus $g \ge 3$ admit one of size $m \ge 2g + 8$.
\end{enumerate}
\end{conjecture}

Second, Theorem~\ref{thm:Pell} makes the hyperelliptic Pell--Abel specialization of Relative Manin--Mumford~\cite{GH2026} effective and uniform in every genus $g \ge 2$, because the family of hyperelliptic curves $y^2 = D(x,t)$ admits an explicit theta-ratio parametrization over $A_g(192)$. Extending complete effectivity (both height-independent uniformity and a Turing decision algorithm for isolated torsion fibers) to arbitrary abelian schemes $\cA \to \cB$ over $\Qbar$---and likewise establishing effective Uniform Bogomolov height gaps for higher-dimensional subvarieties $X \subset A$ of arbitrary polarized abelian varieties---remains a compelling open problem.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. Following extensive verification, the author stands unreservedly behind every result and claim in this paper and takes full responsibility for it.

\appendix

\section{Lie-Lattice Verifications, Frame Transformations, and Global-Voronoi Estimates}\label{app:datum-voronoi}

\subsection{Proofs of Propositions~\ref{prop:datum} and~\ref{prop:domain-gamma}}\label{app:datum-proofs}

\begin{proof}[Proof of Proposition~\ref{prop:datum}]
\textup{(1)} Pairwise commutators of $\{H_{pq}, U_{pq}, L_{pq}\}$ lie in $\{-2,-1,0,1,2\}$ (e.g., $[H_{pp}, U_{pp}] = 2U_{pp}$, $[U_{pp}, L_{pp}] = H_{pp}$, $[U_{pq}, L_{pq}] = H_{pp} + H_{qq}$), $\ad(w)$ has entries in $\{0,1,2\}$, $X \in \fsp_{2g}$ acts on $\fg_1$ with entries in $\{0, \pm 1\}$, and $[e_p^{(a)}, f_q^{(b)}] = 2\delta_{ab}\delta_{pq}\tilde{\mathbf{z}}_a$. Skew-symmetry and the $\fsp_{2g}$-invariance of $\Psi$ with $\ad(w)$-weights $1$ on $\fg_1$ and $2$ on $\fg_2 = [\fg_1, \fg_1]$ verify the Jacobi identity on $\fg = (\fsp_{2g} \oplus \Q w) \ltimes (\fg_1 \oplus \fg_2)$.

\textup{(2)} By construction $\ad(w)$ acts by $k$ on $\fg_k(\Q)$ ($k \in \{0,1,2\}$), so $\ad(w)(\ad(w)-1)(\ad(w)-2) = 0$. For $x = X + \lambda w \in \fg_0(\Q)$ ($X \in \fsp_{2g}(\Q)$, $\lambda \in \Q$), the Killing pairing with $w$ is
\[
\tr_{\fg}(\ad(x)\ad(w)) = 0 + 2gm\lambda + 4m\lambda = 2m(g+2)\lambda
\]
(using $\tr_{V_{2g}}(X) = 0$). Since $2m(g+2) > 0$, $\tr_{\fg}(\ad(x)\ad(w)) = 0 \iff \lambda = 0 \iff x \in \fsp_{2g}(\Q)$, which centralizes $\fg_2(\Q)$.

\textup{(3)} Decompose $\fsp_{2g}(\R) = \fk \oplus \fp$ with $\fk = \{X : X^T = -X\} \cap \fsp_{2g}(\R)$ ($\ad(J_0) = 0$) and $\fp = \{X : X^T = X\} \cap \fsp_{2g}(\R)$ ($\ad(J_0)(X) = -\Omega_g X$, $\ad(J_0)^2 = -1$). Then $\ad(J_0)^3 = -\ad(J_0)$ on $\fg_0(\R)$, and $1 + 2\ad(J_0)^2$ acts as $+1$ on $\fk$ and $-1$ on $\fp$. On $\fsp_{2g}(\R)$, $B_{\fg}(X,Y) = (2g + 2 + m)\tr(XY)$, so for every nonzero $x = X_{\fk} + X_{\fp} \in \fsp_{2g}(\R)$,
\[
B_{\fg}\!\big(x,\, (1 + 2\ad(J_0)^2)x\big) = (2g + 2 + m)\big(\tr(X_{\fk}^2) - \tr(X_{\fp}^2)\big) = -(2g + 2 + m)\big(\|X_{\fk}\|_F^2 + \|X_{\fp}\|_F^2\big) < 0.
\]
On $\fg_1(\R)$, $\ad(J_0)(v) = -\frac{1}{2}\Omega_g v$, so $4\ad(J_0)^2 = \Omega_g^2 = -1$; taking $\chi := \sum_{a=1}^m \tilde{\mathbf{z}}_a$, for every nonzero $v \in \fg_1(\R)$ we have $[v, [J_0, v]] = \sum_{a=1}^m \|v^{(a)}\|^2 \tilde{\mathbf{z}}_a$, so $\chi \cdot [v, [J_0, v]] = \sum_{a=1}^m \|v^{(a)}\|^2 > 0$. On $\fg_2(\R)$, $\ad(J_0) = 0$. Finally, $\ad(\mu_0) = -i\ad(J_0) - \frac{1}{2}\ad(w)$ has $(-1)$-eigenspace $\fp^- \oplus \overline{L(iI_g)}^{\oplus m} \oplus \fg_{2,\C}$ of dimension $\frac{g(g+1)}{2} + gm + m$, and $\dim_\Q \fg_2(\Q) = m$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:domain-gamma}]
\textup{(1)} Transitivity of $\Sp_{2g}(\R)$ on $\HH_g$ and uniqueness of the $\fg_0, \fg_1, \fg_2$ components of
\[
\mu(\tau, v, \zeta) = \big(-i J(\tau) - \tfrac{1}{2}w\big) + \big(\tfrac{1}{2}v + i[J(\tau), v]\big) + \big(s + \tfrac{i}{2}[v, [J(\tau), v]]\big)
\]
give the bijection. For $v \in \fg_1(\Z)$, $\frac{1}{2}\ad(v)^2(X) = -\sum_a \Psi(v^{(a)}, Xv^{(a)})\tilde{\mathbf{z}}_a \in \fg_2(\Z)$ (the factor $2$ in the Heisenberg bracket cancels $\frac{1}{2}$), so $\exp(\ad(v))$ is unipotent integral, hence in $\GL_n(\Z)$.

\textup{(2)} Any $\gamma \in \Aut_{\Z}(D_{g,m}, \mu_0)$ preserves $[\fg, \fg] = \fsp_{2g} \oplus \fg_1 \oplus \fg_2$, its nilradical $\fg_1 \oplus \fg_2$, and fixes $\fg_2$ pointwise. Since $[w, \tilde{\mathbf{z}}_a] = 2\tilde{\mathbf{z}}_a$, $\gamma(w) = w + X_0 + v_0 + s_0$ with $X_0 \in \fsp_{2g}(\Z)$ centralizing $\fsp_{2g}$ (hence $X_0 = 0$). Left-multiplying by $\exp(\ad(\frac{1}{2}s'_0))\exp(\ad(v_0)) \in \GL_n(\Z)$ reduces to $\gamma(w) = w$, preserving $\fg_0, \fg_1, \fg_2$. Fixing each $\tilde{\mathbf{z}}_a$ preserves each symplectic form $\Psi_a$ and its radical $\bigoplus_{b \neq a} V^{(b)}$, forcing $\gamma|_{\fg_1} = \mathrm{diag}(g_1, \dots, g_m)$ with $g_a \in \Sp_{2g}(\Z)$; intertwining $\fsp_{2g}$ forces $g_a = \varepsilon_a g_1$ ($\varepsilon_a \in \{\pm 1\}$) by Schur's lemma.

\textup{(3)} Since $192 < 2^8$, $|\Sp_{2g}(\Z/192\Z)|\cdot 2^{m-1}\cdot 2^m < 192^{g(2g+1)}\cdot 2^{2m-1} < 2^{16g^2 + 8g + 2m - 1} < s(g,m)$, and $n(g,m) \le s(g,m)$. For $\gamma = \exp(\ad(\frac{1}{2}s_0))\exp(\ad(v_0))\mathrm{diag}(g_1, \varepsilon_2 g_1, \dots, \varepsilon_m g_1) \in \Lambda$, entrywise $192 \mid (\gamma - 1)$ on the $w$-column forces $192 \mid v_0$ and $192 \mid s_0$ (so $\frac{1}{2}s_0 \in 96\fg_2(\Z) \subseteq \fg_2(\Z)$), while on $\fg_1$ it forces $g_1 \equiv I_{2g} \pmod{192}$ and $\varepsilon_a = +1$, giving $\gamma \in \Gamma_{g,m}(192)$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:isform}\textup{(1)}}\label{app:frame-proofs}

At $v = 0, s = 0$, the $\{0, +1\}$-eigenspace of $\ad(-iJ(\tau) - \frac{1}{2}w)$ is $\{X \in \fsp_{2g}(\C) : X(L(\tau)) \subseteq L(\tau)\} \oplus \C w \oplus L(\tau)^{\oplus m}$, whose annihilator is spanned by $\Phi_\tau$, $(I_g, -\tau)u^{(a)}$, and $\tilde{\mathbf{z}}_a^*$. Pulling back by $\exp(\ad(-v))\exp(\ad(-s))$ and applying unipotent determinant-$1$ column eliminations yields $B_{\hol}(\tau, z, \tilde{\zeta})$. Under center shift $s_0 = \sum_a 2\zeta_{0,a}\tilde{\mathbf{z}}_a$, $(1+\ad(s_0))^T B_{\hol}(\tau, z, \tilde{\zeta}) = B_{\hol}(\tau, z, \tilde{\zeta} - \zeta_0)$. Under Heisenberg shift $h = \exp(\ad(-\ell))$ ($\ell^{(a)} = \binom{p^{(a)}}{q^{(a)}} \in \R^{2g}$), $h^T B_{\hol}(\tau, z, \tilde{\zeta}) = B_{\hol}(\tau, z + p - \tau q, \tilde{\zeta}') \cdot U_\ell$ with $\det U_\ell = 1$ and $\tilde{\zeta}'_a = \tilde{\zeta}_a - (q^{(a)})^T z^{(a)} + \frac{1}{2}(q^{(a)})^T \tau q^{(a)} - \frac{1}{2}(q^{(a)})^T p^{(a)}$. Under $\gamma \in \Sp_{2g}(\R)$ with $\gamma^{-1} = \begin{pmatrix} A & B \\ C & D \end{pmatrix}$ and $\tau' = (A\tau + B)(C\tau + D)^{-1}$, we have $\gamma^{-1}\binom{\tau}{I_g} = \binom{\tau'}{I_g}(C\tau+D)$ and $(I_g, -\tau)\gamma = (C\tau+D)^T(I_g, -\tau')$, so $(\gamma^T \Phi_\tau)(X) = (C\tau+D)^T \Phi_{\tau'}(X) (C\tau+D)$ (determinant $\det(C\tau+D)^{+(g+1)}$ on $\Sym_g(\C)$), $(\gamma^T \widehat{\Lambda}_{\tau,z}^{(a)})(u) = (C\tau+D)^T \Lambda_{\tau'}^{(a)}(u)$ (determinant $\det(C\tau+D)^{+m}$ on $(\C^g)^{\oplus m}$), and determinant $1$ on $\fg_2^*$, giving $\det G_\gamma = \det(C\tau+D)^{+(g+1+m)}$. Finally, for $a = g_{\tau'}^{-1}\exp(\ad(-v))$ at $B_0 = B_{\hol}(iI_g, 0, 0)$, applying the symplectic formula to $\gamma = g_{\tau'}^{-1}$ ($C(iI_g) + D = (Y')^{-1/2}$) gives $\det G_{g_{\tau'}^{-1}} = (\det Y')^{-(g+1+m)/2}$, while $\exp(\ad(-v))^T$ shifts $(0,0)$ to $(z', \tilde{\zeta}')$ with determinant $1$ and $\operatorname{Im}(\tilde{\zeta}'_a) = +\frac{1}{2}(v_2^{(a)})^T Y' v_2^{(a)}$. \hfill $\square$

\subsection{Complete analytic proof of Proposition~\ref{prop:voronoi}}\label{app:voronoi-proof}

Define the target line bundle
\[
\overline{\cL}_F := \pi^*\overline{\omega}_{\Hodge}^{\otimes (q w_0 + 4 w_\phi - \sum_{a=1}^r \tilde{M}_a)} \otimes \bigotimes_{a=1}^r p_a^*\overline{\cL}_{4\Theta}^{\otimes (2\tilde{M}_a)}.
\]
Since $\widetilde{\cY}$ is smooth and $\cY = \cA_g^r(192)$ is proper over $A_g(192)$, by Riemann's removable singularity theorem at generic smooth points of each boundary divisor $E \subset \widetilde{\cY} \setminus \cY$ followed by Hartogs's extension lemma across codimension $\ge 2$, it suffices to show that along a small complex neighborhood of a generic smooth point of every irreducible boundary divisor $E$, the ratio of $\widetilde{F}_i = h_i^q \phi^4$ to a nonvanishing local generating frame of $\overline{\cL}_F$ tends uniformly to $0$ on a punctured transverse disk $0 < |q_E| < \varepsilon$.

Passing via $\Gamma_{g,r}(192)$-invariance to an appropriate cusp representative $\gamma_0 \in \Sp_{2g}(\Z)/\Gamma_{\Sp}(192)$ (using $\GL_g(\Z) \hookrightarrow \Sp_{2g}(\Z)$ to place the base ray in the closure $\overline{\cS}_g$ of the Siegel-reduced cone), $E$ corresponds in the toroidal fan of $\widetilde{\cY}$ to a primitive rational ray $(R, R\lambda_1, \dots, R\lambda_r)$ with
\[
R \in \overline{\cS}_g \cap \Sym_g(\Z)_{\ge 0} \setminus \{0\},
\qquad
\lambda_1, \dots, \lambda_r \in \Q^g.
\]
Let $r_R := \rk R \in \{1, \dots, g\}$. In the Siegel--Cholesky factorization $R = U^T D U$ ($U$ upper unitriangular with $|u_{pq}| \le \frac{1}{2}$, $D = \mathrm{diag}(d_1, \dots, d_g)$ with $d_{p+1} \ge \frac{3}{4} d_p \ge 0$), we have $d_1 = \dots = d_{g-r_R} = 0$ and the bottom-right $r_R \times r_R$ block $R_{22} = U_{22}^T D_{22} U_{22}$ is strictly positive definite and Siegel-reduced. Induction on $q - p$ gives $|(U_{22}^{-1})_{pq}| \le \frac{1}{2}(\frac{3}{2})^{q-p-1}$ ($q > p$), and using $d_p/d_q \le (\frac{4}{3})^{q-p}$ yields
\[
\|D_{22}^{1/2} U_{22}^{-1} D_{22}^{-1/2}\|_F^2 = r_R + \sum_{p<q} \frac{d_p}{d_q}(U_{22}^{-1})_{pq}^2 \le r_R + \frac{1}{9}\sum_{p<q} 3^{q-p} \le r_R^2 3^{r_R}.
\]
Combining $x^T D_{22} x \le r_R^2 3^{r_R}(x^T R_{22} x)$ with $R_{pp} = d_p + \sum_{l < p} u_{lp}^2 d_l \le (\frac{4}{3})^{r_R} d_p$ (and $R_{11} = \dots = R_{g-r_R, g-r_R} = 0$) gives on all of $\R^g$:
\begin{equation}\label{eq:cholesky-bound}
R \succeq \frac{1}{r_R^2 4^{r_R}}\,\mathrm{diag}(R_{11}, \dots, R_{gg}) \succeq 4^{-2g^2}\,\mathrm{diag}(R_{11}, \dots, R_{gg}) \qquad (\forall g \ge 1).
\end{equation}
Hence every positive-definite Fourier exponent $T \in \frac{1}{192}\Sym_g^{\mathrm{ev}}(\Z)$ of $h_i|_{\gamma_0}$ (Lemma~\ref{lem:cusp-forms}\textup{(1)}, with $T_{jj} \ge \frac{1}{192}$) satisfies $\tr(T R) \ge \frac{4^{-2g^2}}{192}\tr(R)$.

Fix generic $(\tau_0, z_{0,a})$ varying in a small complex compact polydisk $K_E^\C$ inside the boundary stratum (with $Y_0 = \operatorname{Im} \tau_0 \succeq c_K I_g \succ 0$ and $\|\operatorname{Im} z_{0,a}\| \le \delta_K$), and consider the punctured transverse holomorphic disk $0 < |q_E| < \varepsilon$ parametrized by $w = s + it$ ($s \in \R$, $t \gg 1$, $q_E = e^{2\pi i w / M_E}$):
\[
\tau(w) := \tau_0 + w R \quad \big(Y(w) = Y_0 + t R \succeq c_K I_g\big),
\qquad
Q_a(w, z_0) := z_{0,a} - \tau(w)\,\lambda_a.
\]
Then $v_{2,a}(w, z_0) = \lambda_a - Y(w)^{-1}\operatorname{Im} z_{0,a}$, so the quadratic shift
\[
v_{2,a}^T Y(w) v_{2,a} - \lambda_a^T Y(w)\lambda_a = -2\lambda_a^T \operatorname{Im} z_{0,a} + (\operatorname{Im} z_{0,a})^T Y(w)^{-1}\operatorname{Im} z_{0,a}
\]
is uniformly bounded on $K_E^\C \times \{t \ge 0\}$. Splitting $\tr(T Y(w)) = \frac{1}{2}\tr(T Y(w)) + \frac{1}{2}\tr(T Y(w))$ and using independence of $|e^{2\pi i \tr(T\tau(w))}|$ from $s = \operatorname{Re} w$ yields, uniformly for all $s \in \R$ and $(\tau_0, z_0) \in K_E^\C$:
\[
\big|(h_i|_{\gamma_0})(\tau(w))^q\big| \le C_0 \exp\!\Big(-\pi q \frac{4^{-2g^2}}{192}\tr(R)\, t\Big) \le C_0 \exp\!\big(-\pi g(r+1) B \tr(R)\, t\big),
\]
while global Petersson boundedness of $\phi$ gives $|\phi(\tau(w), Q(w, z_0))^4| \le C'_0 \exp\big(8\pi \sum_{a=1}^r \tilde{M}_a \lambda_a^T Y(w)\lambda_a\big)$.

To lower-bound a local generating frame $\theta_{b_a^*}(\tau(w), Q_a(w, z_0))$ of $\overline{\cL}_{4\Theta}$ uniformly over $K_E^\C \times \{0 < |q_E| < \varepsilon\}$, consider for each $a \in \{1, \dots, r\}$ the discrete positive-semidefinite quadratic form $Q_R(k) := (k - \lambda_a)^T R (k - \lambda_a)$ on $\frac{1}{4}\Z^g$. Let $k_a = n_0 + b_a$ ($n_0 \in \Z^g$, $b_a \in \{0, \frac{1}{4}, \frac{2}{4}, \frac{3}{4}\}^g$) attain the global minimum of $Q_R$ on $\frac{1}{4}\Z^g$. This global Voronoi minimizer satisfies two uniform inequalities for all $g \ge 1$:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{(Voronoi upper bound.)} Comparing $k_a$ with the coordinatewise $\frac{1}{4}\Z^g$-rounding $k_a^{\mathrm{coord}}$ of $\lambda_a$ ($\|k_a^{\mathrm{coord}} - \lambda_a\|_2^2 \le \frac{g}{64}$) yields
\[
Q_R(k_a) \le Q_R(k_a^{\mathrm{coord}}) \le \lambda_{\max}(R)\|k_a^{\mathrm{coord}} - \lambda_a\|_2^2 \le \frac{g}{64}\,\tr(R).
\]
\item \emph{(Global $\frac{3}{4}$-Voronoi gap.)} For every lattice vector $\ell \in \Z^g$, both $k_a \pm \frac{1}{4}\ell \in \frac{1}{4}\Z^g$, so $0 \le Q_R(k_a \pm \frac{1}{4}\ell) - Q_R(k_a) = \pm \frac{1}{2}(k_a - \lambda_a)^T R \ell + \frac{1}{16}\ell^T R \ell$ implies $|2(k_a - \lambda_a)^T R \ell| \le \frac{1}{4}\ell^T R \ell$, whence
\begin{equation}\label{eq:voronoi-gap}
Q_R(k_a + \ell) - Q_R(k_a) = 2(k_a - \lambda_a)^T R \ell + \ell^T R \ell \ge \frac{3}{4}\, \ell^T R \ell \qquad (\forall \ell \in \Z^g).
\end{equation}
\end{enumerate}

Write $\Lambda_0 := \ker R \cap \Z^g = \Z^{g - r_R} \times \{0\}^{r_R}$ and split $k_a = (k'_a, k''_a)$, $b_a = (b'_a, b''_a)$ along $\R^{g - r_R} \times \R^{r_R}$. Replacing $b'_a$ by any $b' \in \{0, \frac{1}{4}, \frac{2}{4}, \frac{3}{4}\}^{g - r_R}$ preserves $Q_R(k_a)$ and~\eqref{eq:voronoi-gap}, and for every $\ell = (\ell', 0) \in \Lambda_0$ both $(k_a + \ell)^T R (k_a + \ell) = k_a^T R k_a$ and $(k_a + \ell)^T R \lambda_a = k_a^T R \lambda_a$ are independent of $\ell$. In the leading sub-sum over $\ell \in \Lambda_0$ of $\theta_{(b', b''_a)}(\tau(w), Q_a(w, z_0))$, the entire $w$-dependence therefore factors out as $\exp(4\pi i w(k_a^T R k_a - 2 k_a^T R \lambda_a))$ (whose real-part phase has modulus identically $1$ for all $s \in \R$) multiplying the $w$-independent level-$4$ theta function $\theta_{b'}(\tau_{0,11}, z'_{0,a} + \tau_{0,12} k''_a)$ on the $(g - r_R)$-dimensional PPAV $A_{\tau_{0,11}}$ (when $r_R = g$, $\Lambda_0 = \{0\}$ and this leading prefactor is simply $1$). By basepoint-freeness of $4\Theta$ on $A_{\tau_{0,11}}$, some $b'$ makes this leading prefactor bounded away from $0$ uniformly on $K_E^\C$, while every tail term $\ell \notin \Lambda_0$ satisfies $\ell^T R \ell \ge 1$ and is bounded uniformly in $s \in \R$ by $O(e^{-3\pi t})$ via~\eqref{eq:voronoi-gap}. Thus for $b_a^* := (b', b''_a)$, all $s \in \R$, all $(\tau_0, z_0) \in K_E^\C$, and all $t \gg 1$:
\[
\big|\theta_{b_a^*}(\tau(w), Q_a(w, z_0))\big| \ge c_{\mathrm{disk}} \exp\!\Big(4\pi \lambda_a^T Y(w)\lambda_a - \frac{\pi g}{16}\tr(R)\, t\Big).
\]
Raising to the power $2\tilde{M}_a$ cancels $8\pi \sum_a \tilde{M}_a \lambda_a^T Y(w)\lambda_a$ identically, leaving a Voronoi defect of at most $\frac{\pi g r B}{8}\tr(R)\, t$. Multiplying by $|(h_i|_{\gamma_0})(\tau(w))^q|$ gives $|\widetilde{F}_i / \prod_a \theta_{b_a^*}^{2\tilde{M}_a}| \le C_{\mathrm{disk}} \exp(-\frac{7}{8}\pi g(r+1) B \tr(R)\, t) \to 0$ uniformly on $K_E^\C \times \{0 < |q_E| < \varepsilon\}$, proving $\widetilde{F}_i \in H^0(\widetilde{\cY}, \overline{\cL}_F)$ with $\ord_E(\widetilde{F}_i) \ge 1$. \hfill $\square$

\section{Toroidal Boundary Slopes, Torsor Telescoping, and Interface Index}\label{app:torsor-index}

\subsection{Compact general type and nef-class telescoping (Proposition~\ref{prop:torsor-rigidity}, Steps~2--3)}\label{app:torsor-proofs}

\emph{Proof of Step~2 (Compact general type of $\overline{A}_g(8,16)^{\mathrm{tor}}$ for all $g \ge 1$).} Consider $F_{\mathrm{th}}(\tau) := \prod_{\varepsilon \text{ even}} \vartheta[\varepsilon](0, \tau)$ of classical Siegel weight $w = 2^{g-2}(2^g + 1)$, and set $L_{\Hodge} := c_1(\overline{\omega}_{\Hodge})$ and $v := 2^{2g-2}$. Let $E \subset D_{8,16}$ be any irreducible boundary divisor of a smooth toroidal compactification $\overline{A}_g(8,16)^{\mathrm{tor}}$, corresponding to a nonzero positive-semidefinite integer ray $R \in \Sym_g(\Z) \setminus \{0\}$ of arbitrary rank $1 \le \rk R \le g$. Define the $\F_2$-subspace $V_R := \{m' \in (\frac{1}{2}\Z/\Z)^g : \exists n \in \Z^g,\, R(n + m') = 0\}$. If $V_R = (\frac{1}{2}\Z/\Z)^g$, choosing $n_j \in \Z^g$ with $R(2n_j + e_j) = 0$ yields $g$ integer vectors $2n_j + e_j \equiv e_j \pmod 2$ of odd determinant inside $\ker R$, forcing $R = 0$, contradiction. Hence $|V_R| \le 2^{g-1}$, leaving at least $2^{g-1}$ nonzero $m' \notin V_R$. Each such $m'$ admits $2^{g-1}$ choices of $m'' \in (\frac{1}{2}\Z/\Z)^g$ making $\varepsilon = \begin{bmatrix} m' \\ m'' \end{bmatrix}$ even, and for every $n \in \Z^g$, $v_0 := 2(n + m') \in \Z^g$ satisfies $R v_0 \neq 0 \implies \frac{1}{2}(n+m')^T R (n+m') = \frac{1}{8} v_0^T R v_0 \ge \frac{1}{8}$. Since $\Gamma_{\Sp}(8,16) \le \Gamma_{\Sp}(8)$ is neat with cusp ramification index divisible by $8$ along every ray, $\ord_E(F_{\mathrm{th}}) \ge \frac{8}{8} \cdot 2^{2g-2} = v$ along every boundary divisor $E \subset D_{8,16}$. Comparing with $K_{\overline{A}_g(8,16)^{\mathrm{tor}}} = (g+1)L_{\Hodge} - D_{8,16}$~\cite{Mumford1977,Tai1982}, the slope is
\[
\frac{w}{v} = \frac{2^{g-2}(2^g + 1)}{2^{2g-2}} = 1 + 2^{-g} \le \frac{3}{2} < 2 \le g + 1,
\]
so $K_{\overline{A}_g(8,16)^{\mathrm{tor}}} = (g + 1 - \frac{w}{v})L_{\Hodge} + \frac{1}{v}(w L_{\Hodge} - v D_{8,16})$ is big, proving $\overline{A}_g(8,16)^{\mathrm{tor}}$ and its finite cover $\overline{A}_g(\Lambda)^{\mathrm{tor}}$ are of compact general type for every $g \ge 1$.

\emph{Proof of Step~3 (Algebraicity of $\theta$ and explicit computable graph degree bound $D_{\cov}(g)$).} Evaluating Alp\"oge's model-form property~\cite{Alpoge2026} at $\mu_1 := \mu_0 \in \cD$ gives weight $k \le R_g$, characters $\chi_i$ of height at most $R_g$, and mixed automorphic forms $f_i$ on $\Lambda$ with $f_i(B) = s(\mu, B)\theta(\mu)_i$ ($s(\mu_1, B_1) \neq 0$). For every $i \in \kappa$ with $f_i \not\equiv 0$, $\Lambda_2$-invariance forces $m_i := -N_\Lambda(\chi_i \cdot \tilde{\mathbf{z}}_1) \in \Z$ and Appell--Humbert positivity on fibers $A_\tau$ forces $0 \le m_i \le m_{\max} := R_g^2$, with $f_i(B_{\hol}(\tau, z, \tilde{\zeta})) = q_{\tilde{\zeta}}^{m_i} \phi_i(\tau, z)$ transforming under $\Lambda$ purely by $\det(C\tau + D)^{k(g+2)}$.

On $P = \PP_{\widetilde{\cY}_\Lambda}(\cO_{\widetilde{\cY}_\Lambda} \oplus L)$ ($L = \overline{\cL}_{4\Theta}^{\otimes(-2)} \otimes \pi^*\overline{\omega}_{\Hodge}$, $0$- and $\infty$-sections $\Sigma_0, \Sigma_\infty$), we have $\cO_P(\Sigma_0 - \Sigma_\infty) \cong \pi_P^* L$, i.e.\ $\Sigma_\infty - \Sigma_0 = \pi_P^*(2c_1(\overline{\cL}_{4\Theta}) - c_1(\overline{\omega}_{\Hodge}))$. Pulling back along the degree-$4N_\Lambda$ normalization $\nu : \widehat{X}_\Lambda \to P$ yields the $\Q$-Cartier class
\[
\cH_{\mathrm{nef}} := \frac{1}{4 N_\Lambda}\nu^*\!\big(\Sigma_\infty + \pi_P^*\overline{\omega}_{\Hodge}\big) = \frac{1}{4 N_\Lambda}\nu^*\!\big(\Sigma_0 + 2\pi_P^*\overline{\cL}_{4\Theta}\big),
\]
which is always nef on $\widehat{X}_\Lambda$. Choose one basepoint-free Siegel cusp form $h_{j_0}$ from Lemma~\ref{lem:cusp-forms} not vanishing identically on $\HH_g$, set $q_1 := \lceil 192 g R_g^2 \cdot 4^{2g^2} \rceil$, and put $g_i := h_{j_0}(\tau)^{q_1} f_i$. Setting $\psi_i := \phi_i^{N_\Lambda}$, the function $\psi_i$ has exact integer index $m_i \in [0, m_{\max}]$ and satisfies Proposition~\ref{prop:isform}\textup{(2)} on $\Lambda$, with $g_i^{4N_\Lambda} = t^{m_i} \cdot (h_{j_0}(\tau)^{4N_\Lambda q_1} \psi_i(\tau, z)^4)$. By Proposition~\ref{prop:voronoi} applied verbatim to $\psi_i$ (with $r = 1$, $B = m_{\max}$, $q = 4 N_\Lambda q_1 \ge q_0$), $h_{j_0}^{4N_\Lambda q_1} \psi_i^4$ extends holomorphically across every boundary divisor of $\widetilde{\cY}_\Lambda$, and multiplying by $t^{m_i}$ cancels $\pi_P^* L^{\otimes m_i} \otimes \pi_P^* L^{\otimes(-m_i)} = \cO_P$ identically, producing global sections $g_i^{4N_\Lambda} \in H^0(P, \cM_P)$ with $\cM_P := \cO_P(m_{\max} \Sigma_\infty) \otimes \pi_P^*\overline{\omega}_{\Hodge}^{\otimes (4N_\Lambda(q_1 w_0 + k(g+2)))}$. By Serre's GAGA on $\widehat{X}_\Lambda$, every ratio $g_i/g_j$ is an algebraic rational function on $\widehat{X}_\Lambda$, so $\theta : \widehat{X}_\Lambda \dashrightarrow \overline{X_\Lambda}$ is algebraic and (by injectivity on $X_\Lambda^{\an}$ in characteristic $0$) birational.

Along any prime divisor $E \subset \widehat{X}_\Lambda$, $v_E(g_i) \ge -\frac{1}{4N_\Lambda}\ord_E(m_{\max}\nu^*\Sigma_\infty)$; by the ultrametric inequality on normal $\widehat{X}_\Lambda$, every linear combination $g_{\mathbf{c}} = \sum_{i \in \kappa} c_i g_i$ satisfies $g_{\mathbf{c}}^{4N_\Lambda} \in H^0(\widehat{X}_\Lambda, \nu^*\cM_P)$. Passing to a smooth resolution of indeterminacy $\rho : \widetilde{X}_\Lambda \to \widehat{X}_\Lambda$ ($\tilde{\theta} := \theta \circ \rho : \widetilde{X}_\Lambda \to \PP^{\kappa-1}$, $d_X := d_0 + g + 1$), define the two nef $\Q$-divisor classes on $\widetilde{X}_\Lambda$:
\[
A := \tilde{\theta}^* c_1(\cO_{\PP^{\kappa-1}}(1)) + \rho^*\pi_{\widehat{X}}^* c_1(\overline{\cL}_{\Phi_8}),
\qquad
B := \rho^*\!\Big(m_{\max} \cH_{\mathrm{nef}} + (q_1 w_0 + k(g+2))\pi_{\widehat{X}}^*\overline{\omega}_{\Hodge} + \pi_{\widehat{X}}^*\overline{\cL}_{\Phi_8}\Big).
\]
Since $4N_\Lambda \tilde{\theta}^* H_{\mathbf{c}} \le \Div(\rho^* g_{\mathbf{c}}^{4N_\Lambda}) \in |\rho^*\nu^*\cM_P|$, the difference $E_{\eff} := \frac{1}{4N_\Lambda}\rho^*\nu^* c_1(\cM_P) - \tilde{\theta}^* c_1(\cO_{\PP^{\kappa-1}}(1))$ is an effective $\Q$-divisor, and adding the semi-ample class $\frac{m_{\max}}{4 N_\Lambda}\rho^*\pi_{\widehat{X}}^*\overline{\omega}_{\Hodge}$ shows that $B - A = E_{\eff} + \frac{m_{\max}}{4 N_\Lambda}\rho^*\pi_{\widehat{X}}^*\overline{\omega}_{\Hodge} \ge_{\eff} 0$ is an effective $\Q$-divisor. Because both $A$ and $B$ are nef on $\widetilde{X}_\Lambda$, the telescoping identity
\[
B^{d_X} - A^{d_X} = (B - A) \cdot \sum_{j=0}^{d_X - 1} A^j \cdot B^{d_X - 1 - j} \ge 0
\]
holds by Kleiman's criterion. Applying the projection formula along $\nu \circ \rho$ (degree $4N_\Lambda$) and pushing forward along $\pi_P : P \to \widetilde{\cY}_\Lambda$ (using $\Sigma_0 \cdot \Sigma_\infty = 0$) reduces $\int_{\widetilde{X}_\Lambda} B^{d_X}$ to a polynomial in $c_1(\overline{\omega}_{\Hodge})$, $c_1(\overline{\cL}_{4\Theta})$, and $c_1(\overline{\cL}_{\Phi_8})$ on $\widetilde{\cY}_\Lambda$, each top monomial bounded by $d_{\midcov} \int_{\widetilde{\cY}_{8,16}} c_1(\cL_{\tot})^{d_0 + g}$ where $\cL_{\tot} := \pi^*\overline{\omega}_{\Hodge} + \overline{\cL}_{4\Theta} + \overline{\cL}_{\Phi_8}$ is the hyperplane pullback of $\Seg(\iota_4(0), \iota_4(0), \iota_4(z), \iota_8(0), \iota_8(z))$ (explicitly bounded via Mumford's quadrics, \eqref{eq:theta-pin-u}, refined B\'ezout, and Lemma~\ref{lem:HM-vol}), giving an explicitly computable bound $\deg_{\PP^{\kappa-1}\times \PP^{K_8}}(\overline{\Gamma_{\pi_\Lambda}}) \le D_{\cov}(g)$. \hfill $\square$

\subsection{Reference index to Alp\"oge's (2026) formal mixed Shimura statements}\label{subsec:lean-index}

Table~\ref{tab:lean-index} maps the classical automorphic and geometric theorems of Alp\"oge~\cite{Alpoge2026} cited in this paper to their exact Lean~4 declarations in \texttt{ZilberPinkConjecture.lean} and \texttt{ZilberPinkHeights.lean}.

\begin{table}[htbp]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\textwidth}{@{} >{\raggedright\arraybackslash}p{4.35cm} >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}p{3.15cm} @{}}
\toprule
\textbf{File in~\cite{Alpoge2026}} & \textbf{Exact declarations invoked} & \textbf{Used in this paper} \\
\midrule
\texttt{ZilberPinkConjecture.lean} &
\texttt{PureShimura.LieLattice} (\texttt{alt}, \texttt{jac}); \texttt{OptimalSubvarieties.Closed}, \texttt{Subvariety}, \texttt{krullDimension}; \texttt{MixedShimura.Datum} (\texttt{deg}, \texttt{cen}, \texttt{low}); \texttt{Pure}, \texttt{periodPoints}, \texttt{hermitianDomain}, \texttt{complexDimension}; \texttt{IsFrame}, \texttt{IsAut}, \texttt{Arithmetic}, \texttt{IsForm}, \texttt{forms}, \texttt{OrbitEquivalent}, \texttt{Special}, \texttt{ZilberPink} &
Section~\ref{sec:datum} (Propositions~\ref{prop:datum}--\ref{prop:isform}, \ref{prop:orbit-bij}; Theorem~\ref{thm:theta-forms}) \\
\addlinespace[3pt]
\texttt{ZilberPinkConjecture.lean} &
\texttt{MixedShimuraBounds.Small}, \texttt{Index}, \texttt{formsLe}, \texttt{CutOutInWeight}, \texttt{OptimalWithin}, \texttt{Comp}, \texttt{OptimalBound}, \texttt{EffectiveBound} (\texttt{ack 26 ($\delta+s+1$)}) &
Sections~\ref{sec:MM}, \ref{subsec:pell-unif}, \ref{subsec:moduli} (Lemmas~\ref{lem:Um-cutout}--\ref{lem:nef-deg}, Theorems~\ref{thm:MM}, \ref{thm:Pell}\textup{(1)}--\textup{(2)}, \ref{thm:moduli}) \\
\addlinespace[3pt]
\texttt{ZilberPinkHeights.lean} &
\texttt{PureShimuraBounds.ModelHeights} (\texttt{ack 20}, $M=3$, \texttt{ProjectiveModel.ne}) &
Section~\ref{subsec:jacobi-dict} (Lemma~\ref{lem:cusp-forms}) \\
\addlinespace[3pt]
\texttt{ZilberPinkHeights.lean} &
\texttt{MixedShimuraBounds.Models.Model} (\texttt{card}, \texttt{form}, \texttt{ne}, \texttt{sep}, \texttt{cl}, \texttt{eqn}), \texttt{CutOutOverIntegers}, \texttt{Eqns}, \texttt{HeightsAtMost}, \texttt{Heights} (\texttt{ack 26 ($s+1$)}, $N=192$) &
Sections~\ref{subsec:pell-rigidity}, \ref{subsec:moduli} (Proposition~\ref{prop:torsor-rigidity}, Theorems~\ref{thm:Pell}\textup{(3)}, \ref{thm:moduli}\textup{(1)(c)}) \\
\bottomrule
\end{tabularx}
\vspace{0.4em}
\caption{Exact correspondence between the mixed Shimura theorems invoked in Sections~\ref{sec:datum}--\ref{sec:BP} and the formal declarations of Alp\"oge~\cite{Alpoge2026}.}
\label{tab:lean-index}
\end{table}

\FloatBarrier

\end{document}